\documentclass[11pt]{article}
\usepackage{amssymb,amsmath,amsthm,color}
\usepackage{longtable,array}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{microtype}
\usepackage[sort]{natbib}
\definecolor{webblue}{rgb}{0, 0, 0.5}
\usepackage[colorlinks=true,linkcolor=webblue,urlcolor=webblue,
citecolor=webblue,pdfauthor={John F. Rudge}]{hyperref}

\makeatletter
\newcommand*{\doi}{\begingroup\catcode`\_=12 \catcode`\%=12 \catcode`\&=12 \doi@link}
\newcommand*{\doi@link}[1]{\href{https://doi.org/#1}{doi:~\nolinkurl{#1}}\endgroup}
\makeatother

\usepackage{aliascnt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem*{theoremA}{Theorem A}
\newcommand{\sharedthm}[2]{%
  \newaliascnt{#1}{theorem}%
  \newtheorem{#1}[#1]{#2}%
  \aliascntresetthe{#1}%
  \expandafter\def\csname #1autorefname\endcsname{#2}}
\sharedthm{lemma}{Lemma}
\sharedthm{proposition}{Proposition}
\sharedthm{corollary}{Corollary}
\theoremstyle{definition}
\sharedthm{definition}{Definition}
\sharedthm{example}{Example}
\theoremstyle{remark}
\sharedthm{remark}{Remark}

\numberwithin{equation}{section}

\newcommand{\e}{\mathrm{e}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\A}{\mathbb{A}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Qbar}{\overline{\Q}}
\newcommand{\Ralg}{\R_{\mathrm{alg}}}
\newcommand{\Per}{\mathcal{P}}
\newcommand{\kk}{\mathbb{K}}
\newcommand{\EE}{\mathbf{E}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\dbar}{\bar\partial}
\newcommand{\dA}{\dd A}
\newcommand{\cone}{\operatorname{cone}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\lean}[1]{\texttt{#1}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\logp}{\log^{+}}
\newcommand{\V}{\mathcal{V}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\Bc}{\mathcal{S}}
\newcommand{\cB}{\overline{\mathcal{S}}}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\title{Semialgebraic functions with vanishing moments\\ and the number $\pi$}
\author{John F. Rudge\thanks{Bullard Laboratories, Department of Earth
Sciences, University of Cambridge, UK.\\e-mail: jfr23@cam.ac.uk}}
\date{22 December 2026}

\begin{document}
\maketitle

\begin{abstract}
On the unit disc all the powers $z^m$, $m\ge1$, of $z=x_1+\ii x_2$ have integral zero. On the unit square no
non-zero polynomial has this property. I show that there is an arithmetic reason, which can be seen from
the areas $\pi$ and $1$. Let $f$ be a complex function on a set $A$ of finite volume, bounded and
non-zero almost everywhere, and suppose that $A$ and $f$ are semialgebraic, that is, described by
polynomial equations and inequalities, with real algebraic coefficients. If
$\int_Af^m\,\dd x=0$ for all large $m$, then the volume of $A$ is $\pi$ times a period, where a period is
an absolutely convergent integral of data of the same kind. Since
$1/\pi$ is not a period, by a recent theorem, the volume cannot be a non-zero algebraic number.
The general theorem allows densities and other fields of coefficients, and it is sharp: every
$\pi$-multiple of a period occurs. It is a special case of a statement on rational generating
functions of moments, which has consequences also for real and positive data: the Catalan
numbers, for example, are not the moments of any function and density which are semialgebraic
with real algebraic coefficients. For polynomials on polytopes the
results hold with arbitrary complex coefficients, and they give a case of a conjecture of Zhao and a
short proof of the Factorial Conjecture of van den Essen, Wright and Zhao for homogeneous
polynomials. The main results have been formalised in the \textsc{Lean} proof assistant.
\end{abstract}

\noindent
\textbf{Disclaimer:} This manuscript, and the accompanying \textsc{Lean}
formalisation of the proofs, have been generated by AI. The validity of the
results has been extensively machine-checked, but the proofs are not fully
understood by the human author.

\section{Introduction}
\label{sec:intro}

\subsection{A question about integrals}

Can all the powers $f,f^2,f^3,\dots$ of a function have integral zero, although $f$ is non-zero almost everywhere on a set of positive measure? For a real function the
answer is no, because the integral of $f^2$ is positive. For a complex function it is yes. On the
unit disc the powers of $z=x_1+\ii x_2$ with positive exponents all have integral zero,
\begin{equation}
\int_{x_1^2+x_2^2<1}(x_1+\ii x_2)^m\,\dd x=\int_0^1r^{m+1}\,\dd r\int_0^{2\pi}\e^{\ii m\theta}\,\dd\theta=0
\qquad(m\ge1),
\label{eq:disc}
\end{equation}
because $z^m$ has mean zero on every circle about the origin. On the unit square, on the other
hand, no non-zero polynomial has this property. This is a special case of the main theorem of
\citet{Rudge2026}, which concerns the unit cube in any dimension.

What prevents this on the square, and permits it on the disc? This paper shows that there is an arithmetic
obstruction, which can be read off from the area. For a large class of sets and functions, the integrals can vanish only if
the area is of a special kind. The area $\pi$ of the disc is of this kind, and the area $1$ of the square is not.

To state this, call a set $A\subseteq\R^n$ \emph{semialgebraic} if it can be described by finitely many polynomial equations and
inequalities, combined by ``and'' and ``or'', and call a function semialgebraic if its graph is, or, for a complex function, if its real and
imaginary parts are semialgebraic. Polytopes and balls are semialgebraic sets, and polynomials,
$|x|$ and $\sqrt{1-x^2}$ are semialgebraic functions. Until \autoref{sec:masssub} the coefficients of the polynomials in these descriptions are
required to be real algebraic numbers, such as $\frac12$ or $\sqrt2$, but not $\pi$. So the vertices of the polytopes, the centres and
radii of the balls and the coefficients of the polynomials have to be algebraic as well. A
\emph{period} is a number which can be obtained as an absolutely convergent integral of a complex
semialgebraic function of this kind. For example, $\pi$ is the area of the unit disc, $\log2=\int_1^2\dd x/x$, and
$\zeta(3)=\int_{0<x<y<z<1}\frac{\dd x\,\dd y\,\dd z}{(1-x)yz}$. All algebraic numbers are periods, and sums and
products of periods are periods. The following is a special case of \autoref{thm:mass}.

\begin{theoremA}
Let $A\subset\R^n$ have finite volume, and let $f\colon A\to\C$ be bounded and non-zero almost
everywhere. Suppose that $A$ and $f$ are semialgebraic with real algebraic coefficients. If
$\int_Af^m\,\dd x=0$ for all large $m$, then the volume of $A$ is $\pi$ times a period.
\end{theoremA}

It has recently been proved that $1/\pi$ is not a period; I describe the sources in \autoref{sec:masssub}. So the volume of $A$ in
Theorem~A cannot be $1$, and it cannot be any other non-zero algebraic number $\alpha$, since if $\alpha=\pi p$ with a period $p$,
then $1/\pi=\alpha^{-1}p$ would be a period. In other words, if $A$ and $f$ are as in Theorem~A and $A$ has volume $1$, then
infinitely many powers of $f$ have a non-zero integral, whatever the shape and the dimension of $A$.

One might object that a disc can be scaled to have area $1$, and that the powers of $z$ still
have integral zero on it. But the radius of this disc is $1/\sqrt\pi$, which is not algebraic, so Theorem~A
does not apply to it. The scaling has moved the transcendental number from the area into the
description of the set.

\subsection{Why \texorpdfstring{$\pi$}{pi} appears}
\label{sec:whypi}

In \eqref{eq:disc} the integral vanishes because $z^m$ is integrated over full circles, and a full
circle contributes the factor $2\pi$ to the area. In general the factor comes from the residue
theorem. I sketch the reason, without proofs, for $f$ and $A$ as in Theorem~A, where $A$ has volume $v$ and
$\int_Af^m\,\dd x=0$ for all $m\ge1$. Consider the function
\begin{equation}
\Phi(s)=\int_A\frac{\dd x}{s-f(x)}\qquad(s\in\C),
\end{equation}
which is defined for almost every $s$. For large $|s|$ it can be expanded in powers of $1/s$. The coefficients are the integrals of the powers
of $f$, so only the first term is left, and $\Phi(s)=v/s$.

For smaller $s$, among the values of $f$, this need no longer be true. For $f=z$ on the unit disc one finds $\Phi(s)=\pi\bar s$ if $|s|<1$. The volume $v=\pi$ can be recovered from the difference between the
two expressions:
\begin{equation}
s\Bigl(\frac vs-\Phi(s)\Bigr)=\pi(1-|s|^2)\longrightarrow\pi=v\qquad(s\to0).
\label{eq:discPhi}
\end{equation}
In general $s\,\Phi(s)$ tends to $0$ as $s\to0$, if one takes the mean over small discs or sectors, because $f\ne0$ almost everywhere. So
$v$ is the limit of the mean of $s\,(v/s-\Phi(s))$.

It remains to understand the difference $v/s-\Phi(s)$. Here $v/s$ is the analytic continuation of $\Phi$ from large $|s|$, and the difference
between a continued integral and the integral itself is a residue. The simplest example is
$\int_0^1\frac{\dd x}{s-x}$. If $s$ moves from the upper half-plane down through the interval $(0,1)$, one obtains the continuation by pushing the path of
integration down in front of $s$. The pushed path and the interval together enclose the pole $x=s$, so the
two integrals differ by $\pm2\pi\ii$. For several variables, after $A$ has been cut into pieces on which $f$ is analytic, one deforms the
pieces in the space of complex variables in the same way. This suggests that the difference is $2\pi\ii$ times an integral
of lower dimension, and that $v$ is $\pi$ times a limit of integrals of semialgebraic functions.

This does not yet prove Theorem~A, since a limit of periods need not be a period; every
real number is a limit of rational numbers. The main difficulty is to show that this
particular limit is a period. \autoref{sec:why} describes how this is done.

\subsection{Three consequences}

\paragraph{Polynomials.} If $f$ is a polynomial and $A$ is a cube, or more generally a full-dimensional polytope, the
conditions on the coefficients are not needed: no non-zero polynomial with complex coefficients
has $\int_Af^m\,\dd x=0$ for all large $m$ (\autoref{cor:polytope}). The reason is the following. The polytope can be cut into simplices, and the integral becomes a sum of integrals of polynomials over cubes. These
are polynomials with rational coefficients in the coefficients of the integrands, and a system of polynomial equations and finitely many
inequations ($q\ne0$) in finitely many unknowns with rational coefficients which has a complex solution also has an algebraic one. The interest in
such questions comes from the Jacobian conjecture, which concerns the invertibility of polynomial maps:
\citet{Mathieu1997} showed that it would follow from a conjecture about functions on compact groups all of whose powers have
integral zero. Although counterexamples to both conjectures have recently been announced \citep{Gao2026,Long2026}, they led to
other questions on integrals of powers of polynomials, some of which are answered here (\autoref{sec:factorialsub}).

\paragraph{Combinatorial numbers.} The method also gives information about positive functions. The
Catalan numbers $1,1,2,5,14,\dots$ are the moments of a well-known density,
\begin{equation}
\frac1{m+1}\binom{2m}m=\frac1{2\pi}\int_0^4x^m\sqrt{\frac{4-x}x}\,\dd x .
\label{eq:catalan}
\end{equation}
Why is there a factor $1/\pi$ in a formula for integers? Some transcendental number is needed in the data: the Catalan
numbers are not of the form $\int_{\R^n}f^mg\,\dd x$ for any semialgebraic $f$ and $g$ with real algebraic
coefficients, in any dimension $n$. The same holds for every sequence $(s_m)$ of algebraic numbers whose ordinary generating function
$\sum_ms_mt^m$ is algebraic, unless it is a finite sum $\sum_\alpha c_\alpha\alpha^m$ (\autoref{cor:catalan}).

\paragraph{Simulation.} Suppose that a computer can draw independent random numbers which are uniformly distributed on $[0,1]$, and that it
can do exact arithmetic with real algebraic constants, find the real roots of polynomials and compare numbers. It cannot
produce, with a bounded number of such steps, a random number with the semicircle law of random matrix theory, whose
density is $\frac1{2\pi}\sqrt{4-x^2}$ on $[-2,2]$. The usual methods do something more: they evaluate a cosine, or they repeat a trial
until it succeeds, without a bound on the number of trials. For the semicircle law this can be seen
directly from the fact that $1/\pi$ is not a period, since the mean of $|X|$ is $8/(3\pi)$. The method of this paper excludes at once all laws which have algebraic moments with an algebraic generating function, apart from those with finitely many values (\autoref{cor:catalan}(ii)).

\medskip
The rest of this introduction states the results in full, for more general data and other fields of
coefficients. The later subsections can be read independently of each other. A reader who is
mainly interested in the proof of Theorem~A can read as far as \autoref{thm:rational} and then go to \autoref{sec:why}, and can take the field $\kk$ of
coefficients, which is introduced below, to be the field of real algebraic numbers.

\subsection{The mass theorem}
\label{sec:masssub}

Let $\Per\subset\C$ be the ring of periods of
\citet{KontsevichZagier2001}: the $\Qbar$-algebra generated by the absolutely convergent
integrals of rational functions over semialgebraic sets, all with real
algebraic coefficients. It contains $\Qbar$ and $\pi$. (Some authors use the
name for the larger ring $\Per[1/\pi]$, which contains $1/\pi$ by definition.) Kontsevich and Zagier expected that
\begin{equation}
1/\pi\notin\Per .
\label{eq:pi}
\end{equation}
This has recently been proved, in two forms: the \textsc{Lean} library of the
OpenAI mathematics repository \citep{OAIrepo} contains a formal proof,
and three preprints \citep{Stander2026,ZhangYang2026,Goel2026} deduce
the statement from a theorem on the Galois orbits of period matrices in
a preprint of OpenAI \citep{OAIMonodromy}. The preprints have not yet been
refereed. The statement is quoted as Theorem~1.2 in \citet{Rudge2026}, where
these sources are described in Appendix~B. I take \eqref{eq:pi} as given.
Theorems~\ref{thm:mass}, \ref{thm:rational}, \ref{thm:growth} and
\autoref{prop:sharp} below do not depend on it, and \autoref{thm:alg} has the corresponding statement for $\kk$ as a hypothesis. The results which
exclude vanishing moments or algebraic generating functions do, with a few exceptions which are indicated, because they
compare these theorems with \eqref{eq:pi}.

As the scaled disc shows, the field of definition matters, and it is useful to allow other fields than the real algebraic numbers. Let
$\kk\subseteq\R$ be a \emph{real closed} field, that is, a field in which every positive element has a square root and every
polynomial of odd degree has a root. It contains the field
$\Ralg=\Qbar\cap\R$ of real algebraic numbers, and $\kk(\ii)$ is algebraically
closed. I consider sets and functions which are semialgebraic \emph{over}
$\kk$, that is, defined by polynomial equations and inequalities with coefficients in
$\kk$. A complex function is semialgebraic if its real and imaginary parts
are. Let $\Per_\kk\subseteq\C$ be the $\kk(\ii)$-algebra generated by the
absolutely convergent integrals of rational functions with coefficients in
$\kk$ over sets which are semialgebraic over $\kk$. So $\Per_{\Ralg}=\Per$
and $\Per_\R=\C$. I write
$\pi\Per_\kk=\{\pi p:p\in\Per_\kk\}$. Since $\Per_\kk$ is a
$\kk(\ii)$-algebra, the conditions
\begin{equation}
1/\pi\notin\Per_\kk\qquad\text{and}\qquad\kk(\ii)\cap\pi\Per_\kk=\{0\}
\label{eq:kpi}
\end{equation}
are equivalent. By \eqref{eq:pi} they hold for $\kk=\Ralg$:
\begin{equation}
\Qbar\cap\pi\Per=\{0\}.
\label{eq:Qbarpi}
\end{equation}
They fail if $\pi\in\kk$.

\begin{definition}
\label{def:pair}
A \emph{semialgebraic pair} $(\mu,f)$ over $\kk$ consists of finitely many
functions $f_i,g_i\colon\R^{N_i}\to\C$, $N_i\ge0$, semialgebraic over $\kk$, such that
$f_i^mg_i$ is Lebesgue integrable for every $m\ge0$. Its \emph{value
distribution} is the complex measure $\nu=\sum_i(f_i)_*(g_i\,\dd x)$ on $\C$, that is,
$\nu(B)=\sum_i\int_{f_i^{-1}(B)}g_i\,\dd x$ for Borel sets $B\subseteq\C$,
and its \emph{moments} are
\begin{equation}
M_m=\sum_i\int_{\R^{N_i}}f_i^mg_i\,\dd x=\int_\C s^m\,\dd\nu(s),\qquad m\ge0 .
\end{equation}
Here $\R^0$ is a point of mass $1$ and $f_i^0=1$. I write
$\int f^m\,\dd\mu$ for $M_m$ and $\mu(\{f\in B\})$ for $\nu(B)$.
\end{definition}

The definition covers a function $f$ on a set $A\subseteq\R^n$ of any dimension $d$, with a density $h$ with respect to
$d$-dimensional Hausdorff measure, provided that $A$, $f$ and $h$ are semialgebraic over $\kk$ and that $f^mh$ is integrable for every $m\ge0$. The
set may be unbounded. But $f$ is bounded on $\{h\ne0\}$, up to a null set, since otherwise its high powers would not be integrable (\autoref{lem:cubes}).
The definition applies because $A$ is, up
to a null set, a finite disjoint union of pieces which are parametrised by open
cubes, with functions which are semialgebraic over $\kk$ and analytic, and the Jacobian of the parametrisation is absorbed in
the density.
It also covers atoms at points with coordinates in $\kk$ and with weights in
$\kk(\ii)$, and finite sums of such data. The function $f$ need not be continuous. The value distribution has
compact support (\autoref{lem:cubes}).

\begin{theorem}[mass theorem]
\label{thm:mass}
Let $(\mu,f)$ be a semialgebraic pair over $\kk$ with $\int f^m\,\dd\mu=0$
for all sufficiently large $m$. Then
\begin{equation}
\mu(\{f\ne0\})\in\pi\Per_\kk .
\label{eq:mass}
\end{equation}
Moreover $\mu(\{f=a\})\in\pi\Per_\kk$ for every $a\ne0$, and
$\int f^j\,\dd\mu\in\pi\Per_\kk$ for every $j\ge1$.
\end{theorem}

The mass of $\{f=0\}$ is invisible to the moments $M_m$ with $m\ge1$ and has to be
removed. Every real closed field over which
the disc of radius $\pi^{-1/2}$ is semialgebraic contains $1/\pi$, and for this disc the theorem says
nothing. If $\kk$ satisfies \eqref{eq:kpi} and $\mu(\{f\ne0\})$ is a non-zero element of
$\kk(\ii)$, then infinitely many moments are non-zero. For $\kk=\Ralg$ this
reads as follows.

\begin{corollary}
\label{cor:alg}
Let $(\mu,f)$ be a semialgebraic pair over $\Ralg$ such that $\mu(\{f\ne0\})$ is a
non-zero algebraic number. Then $\int f^m\,\dd\mu\ne0$ for infinitely many
$m$. In particular, if $A\subset\R^n$ is a set which is semialgebraic over $\Ralg$ and whose volume
is a non-zero algebraic number, and $f\colon A\to\C$ is a bounded function which is
semialgebraic over $\Ralg$ and non-zero almost everywhere, then
$\int_Af^m\,\dd x\ne0$ for infinitely many $m$.
\end{corollary}

\autoref{thm:mass} is a special case of a statement about rational
generating functions. For large $|s|$ the Cauchy transform of $\nu$ is holomorphic and has the expansion
\begin{equation}
H(s)=\int_\C\frac{\dd\nu(z)}{s-z}=\sum_{m\ge0}\frac{M_m}{s^{m+1}} .
\label{eq:H}
\end{equation}
I write $H$ for this function near $\infty$ and for its analytic continuations. The integral itself, which is defined for almost every $s\in\C$, is
denoted by $\Phi(s)$.

\begin{theorem}[principal parts]
\label{thm:rational}
Let $(\mu,f)$ be a semialgebraic pair over $\kk$, and suppose that $H$ is the
expansion at $\infty$ of a rational function $R$. Then the poles of $R$ lie in
$\kk(\ii)$. For $a\in\kk(\ii)$ and $k\ge1$ let $c_{a,k}$ be the coefficient of
$(s-a)^{-k}$ in the Laurent expansion of $R$ at $a$. Then
\begin{equation}
c_{a,1}-\mu(\{f=a\})\in\pi\Per_\kk,\qquad c_{a,k}\in\pi\Per_\kk\quad(k\ge2).
\label{eq:principal}
\end{equation}
\end{theorem}

If $M_m=0$ for $m>J$, then $R=\sum_{j\le J}M_js^{-j-1}$, and
\eqref{eq:principal} at $a=0$ and at $a\ne0$ gives \autoref{thm:mass}. The
theorems are sharp, and the use of \eqref{eq:pi} in \autoref{cor:alg}
cannot be avoided.

\begin{proposition}
\label{prop:sharp}
For every $c\in\pi\Per_\kk$ there is a semialgebraic pair over $\kk$ with
$\int f^m\,\dd\mu=0$ for all $m\ge1$, $\mu(\{f=0\})=0$ and total mass $M_0=c$.
Consequently the statement $1/\pi\notin\Per_\kk$ is equivalent to the statement
that no semialgebraic pair over $\kk$ has $\int f^m\,\dd\mu=0$ for all $m\ge1$ and
$\mu(\{f\ne0\})=1$.
\end{proposition}

\subsection{Algebraic generating functions}

If the moments lie in $\kk(\ii)$, then the same obstruction forbids algebraic generating functions which are not
rational.

\begin{theorem}
\label{thm:alg}
Suppose that $1/\pi\notin\Per_\kk$. Let $(\mu,f)$ be a semialgebraic pair over
$\kk$ all of whose moments $M_m$ lie in $\kk(\ii)$. If the power series
$\sum_mM_mt^m$ is algebraic over $\C(t)$, then there is a family
$(c_a)_{a\in\kk(\ii)}$ of elements of $\kk(\ii)$,
with $c_a=0$ for all but finitely many $a$, such that
\begin{equation}
M_m=\sum_{a\in\kk(\ii)}c_a\,a^m\qquad(m\ge0),
\end{equation}
where $0^0=1$, and $c_a-\mu(\{f=a\})\in\pi\Per_\kk$ for every $a\in\kk(\ii)$.
\end{theorem}

Unlike the statements on vanishing moments, which are trivial for real $f$
and positive measures (consider the even moments), this has content for real and positive data. It
explains the factors $1/\pi$ in classical integral representations of
combinatorial sequences.

\begin{corollary}
\label{cor:catalan}
\begin{itemize}
\item[(i)] Let $(s_m)_{m\ge0}$ be a sequence of algebraic numbers whose
generating function is algebraic over $\C(t)$. Then $(s_m)$ is the moment
sequence of a semialgebraic pair over $\Ralg$ if and only if it is a finite sum
$s_m=\sum_\alpha c_\alpha\,\alpha^m$ with $\alpha,c_\alpha\in\Qbar$, where $0^0=1$. In particular the Catalan numbers
$\frac1{m+1}\binom{2m}m$ and the central binomial coefficients $\binom{2m}m$
are not the moments of any semialgebraic pair over $\Ralg$, in any dimension.
\item[(ii)] Let $X=\varphi(U_1,\dots,U_N)$, where $\varphi\colon[0,1]^N\to\R$ is
semialgebraic over $\Ralg$ and the $U_i$ are independent and uniformly distributed on
$[0,1]$. If all the moments of $X$ are finite and algebraic and
$\sum_m\EE(X^m)t^m$ is algebraic over $\C(t)$, then $X$ takes only
finitely many values, up to an event of probability $0$.
\end{itemize}
\end{corollary}

Part (ii) applies to the semicircle and arcsine laws on
intervals with algebraic end points, and to the Marchenko--Pastur laws with
positive algebraic parameter: none of them is the law of a function of finitely
many independent uniform variables which is semialgebraic over $\Ralg$. So none of
them can be simulated exactly by a finite algebraic decision tree, that is, by a
procedure which uses independent uniform variables, real algebraic constants, field operations, comparisons and real roots of
polynomials whose coefficients have already been computed, and whose number of steps is bounded. Each step is semialgebraic over $\Ralg$, and
because of the bound there are only finitely many branches, so the output is a semialgebraic function of finitely many uniform variables. The
bound is essential, as is explained after the proof in \autoref{sec:arith}.

\subsection{Growth}

\begin{theorem}[growth dichotomy]
\label{thm:growth}
Let $(\mu,f)$ be a semialgebraic pair over $\kk$ and put
$\rho=\limsup_{m\to\infty}|M_m|^{1/m}$. Then $\rho=0$ if and only if
$M_m=0$ for all large $m$. In every case $\rho\in\kk$.
\end{theorem}

So the moments of a semialgebraic pair over $\kk$ cannot decay faster than
exponentially without vanishing. The case $\kk=\R$ of the first statement covers all
semialgebraic data, and the theorem does not use \eqref{eq:pi}. For $\kk=\Ralg$,
$\rho$ is algebraic, and \autoref{cor:alg} gives $\rho>0$ whenever
$\mu(\{f\ne0\})$ is a non-zero algebraic number. Statements of this kind can
also be deduced from the regularity of the Gauss--Manin connection
\citep[II, Th\'eor\`eme~7.9]{Deligne1970}, since $H$ is a period integral depending on the parameter $s$.
The proof given here is independent of that theory and uses only the
deformation which is needed for \autoref{thm:mass}.

\subsection{The method}
\label{sec:why}

In terms of \autoref{def:pair}, the function $\Phi$ of \autoref{sec:whypi} is the
Cauchy transform $\Phi(s)=\int\dd\nu(z)/(s-z)$. It agrees with $H(s)$ for large $|s|$, and the argument compares $\Phi$ with the
analytic continuation of $H$ to a sector with vertex $0$, or with vertex $a$ for the coefficients $c_{a,k}$ of \autoref{thm:rational}. One could try to write the difference as $2\pi\ii$ times an integral over a chain in the
level set $\{f=s\}$ of an analytic extension of $f$, but the topology of these level sets is difficult to control.

The proof does not use the level sets. Instead, as in \citet{Rudge2026},
the difference between the continuation and $\Phi$ on a sector is
represented as $\pi$ times the push-forward of a semialgebraic density by a
semialgebraic map (a \emph{thimble current}), obtained by deforming the
domain of integration of the analytic pieces. The behaviour at the vertex is then studied by means of a Mellin transform: to find the
coefficient $c_{a,k}$ one integrates against $|s-a|^{w-1}(s-a)^{k-1}$ over the part of the sector near its vertex $a$, and reads off the behaviour at $s=a$ from the poles in $w$. For semialgebraic data the integral can be brought to a form in which these poles are visible,
and the Laurent coefficients at $w=0$ are integrals of semialgebraic functions and logarithms of such functions. So they lie in $\Per_\kk$ by a theorem of \citet{Rudge2026}. The other side of the identity shows that the residue at $w=0$ is a non-zero algebraic multiple of
$(c_{a,1}-\mu(\{f=a\}))/\pi$ or of $c_{a,k}/\pi$ with $k\ge2$. This proves \autoref{thm:rational}. In \citet{Rudge2026} the function $f$
is a polynomial on $\C^n$ and the cube is deformed in $\C^n$. For
semialgebraic data I first reduce to cubes on which the data are analytic
up to the boundary (\autoref{sec:reduction}). The data then extend to a
smooth affine variety $Y$ which is \'etale over $\C^n$, so that the coordinates of $\C^n$ are local coordinates on $Y$, and the deformation
is carried out in $Y$ (\autoref{sec:thimble}). The sectors are allowed to be
bent by a M\"obius map. This is used in the proof of \autoref{thm:growth},
which needs a bound for $H$ in every direction at the origin, including the
directions of the rays through the finitely many exceptional values.

\subsection{Polynomials on polytopes}

If a system of polynomial equations and finitely many inequations in finitely many unknowns with rational coefficients has a complex solution, then it has a
solution in algebraic numbers (\autoref{lem:spec}). The moments of a polynomial on a cube are polynomials in its coefficients, so one can replace arbitrary
coefficients by algebraic ones without losing the vanishing of the moments. This gives statements without restriction on the coefficients.

\begin{theorem}
\label{thm:poly}
For $1\le i\le r$ let $n_i\ge0$ and $f_i,h_i\in\C[x_1,\dots,x_{n_i}]$ with
$f_i\ne0$. Put $M_m=\sum_i\int_{[0,1]^{n_i}}f_i^mh_i\,\dd x$.
\begin{itemize}
\item[(i)] If $M_m=0$ for all large $m$, then $M_m=0$ for all $m\ge0$.
\item[(ii)] If no $f_i$ is constant and $M_m\ne0$ for some $m\ge0$, then
$\sum_mM_mt^m$ is transcendental over $\C(t)$.
\item[(iii)] If $M_m\ne0$ for some $m\ge0$, then $\limsup_m|M_m|^{1/m}>0$. If
moreover all the coefficients of the $f_i$ and $h_i$ are algebraic, this
number is algebraic.
\end{itemize}
\end{theorem}

\begin{corollary}
\label{cor:polytope}
Let $A\subset\R^n$ be a non-empty finite union of bounded $n$-dimensional
polytopes with arbitrary real vertices, let $h\in\C[x_1,\dots,x_n]$, and let
$f\in\C[x_1,\dots,x_n]$ be non-zero. If $\int_Af^mh\,\dd x=0$ for all large
$m$, then this holds for all $m\ge0$; in particular $\int_Ah\,\dd x=0$. If
$f$ is not constant and $\int_Ah\,\dd x\ne0$, then
$\sum_m\bigl(\int_Af^mh\,\dd x\bigr)t^m$ is transcendental over $\C(t)$.
\end{corollary}

The case $h=1$ of the first statement extends the theorem of \citet{Rudge2026}
from the cube to polytopes. (There it is assumed that all moments with $m\ge1$ vanish. This is no restriction: if the moments of $f$ vanish for $m\ge m_0\ge1$, then
all moments of $f^{m_0}$ with $m\ge1$ vanish.) By the second statement, no quadrature formula
$\int_Af^m\,\dd x=\sum_jw_jf(p_j)^m$ with finitely many nodes can hold for
all large $m$ when $f$ is not constant, because its right-hand side has a
rational generating function. On the disc the generating function of
$f=x_1+\ii x_2$ is the constant $\pi$.

These statements have quantitative versions. The first is elementary and does
not use \eqref{eq:pi}; it is given in \autoref{thm:lower}: if the
coefficients of the $f_i$ and $h_i$ are algebraic, there is an explicit
constant $C$ such that, for every $m$, either $M_m=0$ or $|M_m|\ge C^{-m-1}$.
The others are uniform in $f$. They are proved in \autoref{sec:uniform}.
\emph{For all $n,k\ge1$ there is an $N$ such that for every non-zero
$f\in\C[x_1,\dots,x_n]$ with at most $k$ terms, of any degree,
$\int_{[0,1]^n}f^m\,\dd x\ne0$ for some $m$ with $1\le m\le N$}
(\autoref{prop:finite}); \emph{and for all $n,d\ge1$ there is a $c>0$
such that}
\begin{equation}
\limsup_{m\to\infty}\Bigl|\int_{[0,1]^n}f^m\,\dd x\Bigr|^{1/m}\ge
c\,\max_{[0,1]^n}|f|
\label{eq:uniform}
\end{equation}
\emph{for every $f\in\C[x_1,\dots,x_n]$ of degree at most $d$}
(\autoref{thm:uniform}).

\autoref{thm:mass} applies to algebraic functions as well as to polynomials,
for instance to the eigenvalues of a matrix of polynomials.

\begin{theorem}
\label{thm:matrix}
Let $A$ and $h$ be as in \autoref{cor:polytope}, with $\int_Ah\,\dd x\ne0$,
and let $F$ be a $k\times k$ matrix with entries in $\C[x_1,\dots,x_n]$. Put
$M_m=\int_A\tr(F^m)\,h\,\dd x$.
\begin{itemize}
\item[(i)] If $M_m=0$ for all large $m$, then $F$ is nilpotent.
\item[(ii)] If the characteristic polynomial of $F$ does not depend on $x$,
then $\sum_mM_mt^m$ is rational. Otherwise it is transcendental over
$\C(t)$.
\end{itemize}
\end{theorem}

\subsection{Factorial moments and Zhao's conjecture}
\label{sec:factorialsub}

Let $n\ge1$ and let $L\colon\C[x_1,\dots,x_n]\to\C$ be the linear map with
$L(x^\alpha)=\alpha_1!\cdots\alpha_n!$. The Factorial Conjecture of 
\citet[Section~4]{EssenWrightZhao2011} says that $f=0$ if $L(f^m)=0$
for all $m\ge1$. It is known in special cases \citep{EssenWrightZhao2011,EdoEssen2014}. For $n=2$,
\citet{LiuSun2020} proved it for homogeneous polynomials, and a proof for all polynomials is
given in a preprint of \citet{Long2026Two}. A proof of the full
conjecture has been announced in a recent preprint of \citet{Barez2026}. It reduces the
conjecture, by the theory of $G$-functions in several variables, to a statement on sums of
integrals of polynomials over cubes, which is contained in \autoref{thm:poly}(i) and is
proved in \citet{Barez2026} by the method of \citet{Rudge2026}. The homogeneous case, which
I treat here, follows directly from \autoref{cor:polytope}, and no $G$-functions
are needed. The results of this paper do not depend on \citet{Barez2026}.

\begin{theorem}
\label{thm:factorial}
Let $f,g\in\C[x_1,\dots,x_n]$ be homogeneous with $f\ne0$. If $L(gf^m)=0$
for all large $m$, then $L(gf^m)=0$ for all $m\ge0$. In particular
$L(f^m)\ne0$ for infinitely many $m$. The same holds if the variables are
divided into blocks and $f$ and $g$ are homogeneous in the variables of each
block separately.
\end{theorem}

So the Factorial Conjecture holds for homogeneous and block-homogeneous
polynomials in any number of variables. If terms of lower degree of a special form are added, then the
exponential growth rate of the moments, after division by the factorial of the homogeneous case, does not change. For
arbitrary terms of lower degree this is false, as an example after the proof shows.

\begin{theorem}
\label{thm:inhom}
Let $n=a+b$ with $a\ge1$ and $b\ge0$, with variables $x_1,\dots,x_a$ and
$y_1,\dots,y_b$. Let
\begin{equation}
f=p(x)+R(x_1+\dots+x_a,\,y),
\end{equation}
where $p\in\C[x_1,\dots,x_a]$ is non-zero and homogeneous of degree $d\ge1$
and $R\in\C[\sigma,y_1,\dots,y_b]$ has degree less than $d$. Then
$L(f^m)\ne0$ for infinitely many $m$. Moreover
\begin{equation}
\limsup_{m\to\infty}\Bigl|\frac{L(f^m)}{(dm+a-1)!}\Bigr|^{1/m}
=\limsup_{m\to\infty}\Bigl|\frac{L(p^m)}{(dm+a-1)!}\Bigr|^{1/m},
\label{eq:inhom}
\end{equation}
and this number is positive.
\end{theorem}

This covers the polynomials $p(x)+q(y)$ with $p$ homogeneous and
$\deg q<\deg p$. For $p=(x_1+\dots+x_a)^d$ and arbitrary terms of lower degree, 
\citet[Theorem~2.1]{LongLeBlanc2026} determine the limit of $L(f^m)/(dm+a-1)!$. The proof of
\autoref{thm:inhom} uses an estimate of the same kind.

A subspace $V$ of $\C[x_1,\dots,x_n]$ is a \emph{Mathieu subspace} if,
whenever $f^m\in V$ for all $m\ge1$, one has for every polynomial $g$ that
$gf^m\in V$ for all large $m$. \citet[Conjecture~3.2]{Zhao2010} conjectured that the
polynomials of integral zero with respect to a positive measure with finite
moments on an open subset of $\R^n$ form a Mathieu subspace. This is false in
general: \citet[Proposition~1.2]{DerksenEssenZhao2017} found a counterexample on a
half-disc. For polynomial densities with non-zero integral on polytopes the statement holds in a strong form.

\begin{corollary}
\label{cor:zhao}
Let $A$ and $h$ be as in \autoref{cor:polytope}, with $\int_Ah\,\dd x\ne0$,
and let $V=\{g\in\C[x_1,\dots,x_n]:\int_Agh\,\dd x=0\}$. If $f^m\in V$ for all
large $m$, then $f=0$. In particular $V$ is a Mathieu subspace.
\end{corollary}

This includes Lebesgue measure on a polytope and products of Jacobi weights
$\prod_i(1-x_i)^{\alpha_i}(1+x_i)^{\beta_i}$ on $[-1,1]^n$ with
$\alpha_i,\beta_i\in\N$. Other exponents are treated in \autoref{sec:weights}.

\subsection{Weights, families and limits of the method}

The reduction to algebraic coefficients only needs that the moments of the monomials are
algebraic up to a common factor. So the main statements of \autoref{thm:poly}, for one polynomial $f$ with a polynomial multiplier, extend to integrable weights $h$
which are semialgebraic over $\Ralg$, whose mass $M$ is not in $\pi\Per$ and whose normalised moments
$\frac1M\int x^\beta h\,\dd x$ exist and are algebraic (\autoref{thm:weights}). By elimination
one can pass from such weights to the Jacobi weights
$\prod_ix_i^{a_i-1}(1-x_i)^{b_i-1}$ on $[0,1]^n$ for almost all real exponents
$a_i,b_i>0$: a polynomial $f$ whose powers $f^m$ have integral zero for all large $m$ is
zero (\autoref{thm:generic}). \autoref{thm:gamma} is the corresponding statement for
homogeneous polynomials and Gamma weights with generic exponents.

For semialgebraic functions the coefficients cannot be specialised in this way, and the
restriction to data over $\Ralg$ in \autoref{cor:alg} is necessary: there is a
continuous function on $[0,1]^3$, of the form $\phi-\frac{96}\pi\psi$ with $\phi,\psi$
semialgebraic over $\Ralg$, which is non-zero almost everywhere and has vanishing moments
(\autoref{prop:transc}). Such parameters are exceptional. In a family of pairs
which is semialgebraic over $\Ralg$, and whose mass $\mu_t(\{f_t\ne0\})$ is a
semialgebraic function of $t$ over $\Ralg$ and non-zero for almost every $t$, infinitely many moments
are non-zero for almost every $t$ (\autoref{prop:families}). Finally,
some domains whose volume is not algebraic can be treated
(\autoref{thm:disc}). For example, no non-zero polynomial has vanishing moments on
$\{x_1^2+x_2^2\le4\}\setminus[0,1]^2$, although $x_1+\ii x_2$ has vanishing moments on the
disc itself.

\subsection{Earlier work}

The question whether a non-zero polynomial can have vanishing moments on
the cube is due to van den Essen and is Problem~26 in the list of
\citet{Gasull2021}; it was answered in \citet{Rudge2026}. For $n=1$ the answer was known
before \citep[Corollary~4.1]{FrancoisePakovichYomdinZhao2011}. The question belongs to a circle of
problems around the conjecture of \citet{Mathieu1997}, which includes
the theorem of \citet{DuistermaatKallen1998} on constant terms
of powers of Laurent polynomials. The relation between this circle of problems and
the vanishing of the moments of polynomials on compact domains is studied by
\citet{FrancoisePakovichYomdinZhao2011}. For polynomials in one
variable on an interval, \citet[Theorem~2.1]{MugerTuset2020} proved that
$\limsup_m|\int_0^1f^m\,\dd x|^{1/m}>0$ for $f\ne0$; the value of this
upper limit is discussed further by \citet{MarkowskyPhung2021}, and
\citet{Estrada2020} treats real-analytic functions on an interval. That a Cauchy
integral along a curve jumps by $\pm2\pi\ii$ times its density when the curve is crossed at a point where the density is analytic is classical.
\citet{PakovichRoytvarfYomdin2004} use this to compare the branches of the Cauchy-type
integral of an algebraic function, which, with the factor $1/(2\pi\ii)$ in front of the integral, differ by signed sums of branches
of that function, and to decide when such an integral is algebraic, rational or zero. What is added here is the case of several variables and
the arithmetic of the differences. I know of no earlier statement of
Theorems~\ref{thm:mass} and~\ref{thm:rational}. The preprint of \citet{Barez2026}, which appeared
while this paper was being completed, contains independently the case of
\autoref{thm:poly}(i) in which the moments with $m\ge1$ vanish and the conclusion is
$M_0=0$. The general case follows from it: if $M_m=0$ for $m\ge m_0\ge1$, one applies it, for each $j$, to $f_i^{m_0}$ and $f_i^jh_i$ in place of
$f_i$ and $h_i$. The preprint also shows that for polynomials of bounded
degree on cubes the gaps between non-zero moments are bounded, which is stronger than
\autoref{thm:polyfinite} for the cube with $h=1$.

\subsection{Organisation and formalisation}

Theorems~\ref{thm:rational} and \ref{thm:alg} are proved in
\autoref{sec:arith}. For \autoref{thm:alg} the values of two continuations
of $H$ at a point of $\kk(\ii)$ are shown to differ by an element of $\pi\Per_\kk$;
if they lie in $\kk(\ii)$ they agree by \eqref{eq:kpi}, so that an algebraic $H$ is single-valued.
\autoref{thm:growth} is proved in \autoref{sec:growth}, the results on
polynomials in \autoref{sec:poly}, and those on factorial moments in
\autoref{sec:factorial}. Weights are treated in \autoref{sec:weights}, and
transcendental data and families in \autoref{sec:limits}. In Sections~\ref{sec:prelim} to~\ref{sec:growth}
the real closed field $\kk\subseteq\R$ is arbitrary; from \autoref{sec:poly} on the field is
named in each statement, and it is mostly $\Ralg$.

The theorems, propositions and corollaries of this introduction and of
Sections~\ref{sec:poly}, \ref{sec:weights} and~\ref{sec:limits} have been formalised in
\textsc{Lean}~4 with the \textsc{Mathlib} library, and so have \eqref{eq:pi} and the facts from
\autoref{sec:prelim} which are used. Theorems~\ref{thm:mass}, \ref{thm:rational},
\ref{thm:alg} and~\ref{thm:growth} and \autoref{prop:sharp} are proved there for every real
closed field $\kk\subseteq\R$. Appendix~\ref{app:lean} describes the formalisation, and lists
what it does not contain and where it differs from this paper.

\section{Conventions and results from the cube paper}
\label{sec:prelim}

This section fixes the notation and collects seven facts, (Q1) to (Q7), which are used as tools. It can be read
quickly at first and consulted later. The most important symbols are the following.
{\renewcommand{\arraystretch}{1.15}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.17\textwidth}>{\raggedright\arraybackslash}p{0.77\textwidth}@{}}
\hline
Symbol & Meaning\\
\hline
\endhead
$\nu$, $M_m$ & the value distribution of $f$, a measure on $\C$, and its moments (\autoref{def:pair})\\
$\Phi$ & the Cauchy transform $\int\dd\nu(z)/(s-z)$, defined for almost every $s\in\C$\\
$H$ & the same function for large $|s|$, where it is holomorphic; it is then continued analytically\\
$u$, $b$ & the function and the density on a cube, after the reduction of \autoref{sec:reduction}\\
$Y$, $U$, $B$ & a complex manifold which contains the cube, and the holomorphic extensions of $u$ and $b$ to it\\
$E$ & the finite set of exceptional values, which a continuation has to avoid\\
$V$ & a sector in $\C$, or a bent sector, whose closure without the vertex does not meet $E$\\
$(F,g)$ & a thimble current on $V$: the data which describe $H_V-\Phi$ on $V$ (\autoref{def:thimble})\\
$H_V$ & the continuation of $H$ to $V$\\
\hline
\end{longtable}}

In this section and in Sections~\ref{sec:reduction} to~\ref{sec:growth} I fix
a real closed field $\kk\subseteq\R$, and semialgebraic means semialgebraic over
$\kk$.

The set $\N$ contains $0$. I use $s=x+\ii y$ for the coordinate of $\C$,
$\dA$ for Lebesgue measure on $\C$, and
$\dbar=\frac12(\partial_x+\ii\partial_y)$; a continuously differentiable function is holomorphic if and only if it is annihilated by $\dbar$. For an open set $V\subseteq\C$,
$C_c^\infty(V)$ is the space of the smooth complex
functions with compact support in $V$, extended by zero. For
$\alpha<\alpha'<\alpha+\pi$,
\begin{equation}
\cone(\alpha,\alpha')=\{r\e^{\ii\theta}:r>0,\ \alpha<\theta<\alpha'\},\qquad
S(\alpha,\alpha')=\{r\e^{\ii\theta}:0<r<1,\ \alpha<\theta<\alpha'\},
\end{equation}
and $\overline{\cone}(\alpha,\alpha')=\{r\e^{\ii\theta}:r>0,\
\alpha\le\theta\le\alpha'\}$, which does not contain $0$. If
$\alpha,\alpha'\in\pi\Q$ these sets are semialgebraic. I write $\logp t=\max(\log t,0)$.

I use the consequences
of the Tarski--Seidenberg theorem freely \citep[Propositions~2.2.4 and~5.2.3]{BochnakCosteRoy1998}: sets
defined by first-order formulas with parameters in $\kk$ are semialgebraic; a
non-empty semialgebraic set contains a point with coordinates in $\kk$; a
real semialgebraic function takes values in $\kk$ at points with coordinates
in $\kk$; and the
partial derivatives of a semialgebraic function, where they exist, are
semialgebraic, because their existence and their values are described by first-order formulas; compare \citet[Lemma~2.1]{Rudge2026}.

For $\kk=\Ralg$ the ring $\Per_\kk$ is the ring $\Per$ of
\citet[Definition~2.2]{Rudge2026}, which is the ring of Kontsevich and Zagier
\citep[Lemma~2.3(iii)]{Rudge2026}. I use the following results of \citet{Rudge2026},
which I refer to as the cube paper. They are stated there for $\kk=\Ralg$. I
explain after the list why they hold for all $\kk$.

Their roles are these. (Q1) says that integrals are periods. (Q2) brings functions into a simple form by a change of
variables, and it is used throughout. (Q3) is needed for the deformations in \autoref{sec:thimble}, and (Q7) to
compare integrals over deformed domains. (Q4), (Q5) and (Q6) control integrals near a vertex of a sector, and (Q6) contains the
arithmetic information.

\begin{itemize}
\item[(Q1)] \emph{Integrals are periods} \citep[Lemma~2.3 and
Proposition~2.4]{Rudge2026}. If $h\colon\R^N\to\C$ is semialgebraic and
integrable, then $\int h\,\dd x\in\Per_\kk$. Conversely every element of $\Per_\kk$
has the form $v_1-v_2+\ii(v_3-v_4)$, where the $v_i$ are volumes of
semialgebraic subsets of finite volume of one space $\R^N$.
\item[(Q2)] \emph{Rectilinearisation} \citep[Theorem~2.6 and
Lemma~2.7]{Rudge2026}. A function on $(0,1)^N$ is \emph{monomial} if it is zero
or of the form $y^du(y)$ with $d\in\Z^N$ and a \emph{unit} $u$, that is, the
restriction of a real-analytic function without zeros on a neighbourhood of
$[0,1]^N$. Given semialgebraic functions $F_1,\dots,F_r\colon(0,1)^N\to\R$
there are finitely many semialgebraic, real-analytic, injective maps
$\tau_k\colon(0,1)^N\to(0,1)^N$ (\emph{charts}) with open, pairwise disjoint
images whose union has a null complement, such that $\det\tau_k'$ has no
zeros and all the functions $\det\tau_k'$ and $F_i\circ\tau_k$ are monomial.
A bounded non-zero monomial function has exponents $d\in\N^N$, and an integrable one
has all $d_i>-1$, hence $d\in\N^N$. Functions on $\R^N$ are transported to
$(0,1)^N$ by the semialgebraic analytic diffeomorphism
$\Theta\colon(0,1)^N\to\R^N$ of \citet[(2.5)]{Rudge2026}, with Jacobian
$J_\Theta>0$.
For example, $\sqrt{x_1^2+x_2^2}$ is not monomial on $(0,1)^2$. But on the triangle $x_2<x_1$ the chart
$(y_1,y_2)\mapsto(y_1,y_1y_2)$ turns it into $y_1\sqrt{1+y_2^2}$, which is monomial, and on the other triangle one
exchanges the variables.
\item[(Q3)] \emph{Triangulation} \citep[Theorem~2.8]{Rudge2026}. A compact
semialgebraic set with finitely many semialgebraic subsets is
semialgebraically homeomorphic to the realisation of a finite simplicial
complex with vertices over $\kk$, such that each of the subsets is a
union of images of open simplices.
\item[(Q4)] \emph{The kernel bound} \citep[Lemma~4.5]{Rudge2026}. For
$z\in\C\setminus\{0\}$,
$\int_{|s|<1}|s|^{-1}|s-z|^{-1}\,\dA\le C_0+8\pi\logp(1/|z|)$ with an
absolute constant $C_0$.
\item[(Q5)] \emph{Tame mass} \citep[Lemma~6.3]{Rudge2026}. Let $N\ge1$, let
$F,g\colon\R^N\to\C$ be semialgebraic, let $S=S(\theta_1,\theta_2)$ with
$\theta_1,\theta_2\in\pi\Q$, and let $\Sigma=F^{-1}(S)$. If $g$ is integrable
on $\{\xi\in\Sigma:|F(\xi)|\ge r\}$ for every $r>0$, then there is $w_0>0$
such that $|F|^{w_0-1}|g|$ is integrable on $\Sigma$.
\item[(Q6)] \emph{Laurent coefficients of Mellin integrals}
\citep[Theorem~6.5]{Rudge2026}. Let $N\ge1$, let $\mathfrak{r}\colon\R^N\to[0,\infty)$ be
bounded and semialgebraic and let $\tilde g\colon\R^N\to\C$ be
semialgebraic, with $\mathfrak{r}^{w_0}\tilde g$ integrable for some
$w_0>0$, where $\mathfrak r^w=0$ on $\{\mathfrak r=0\}$. Put
$I(w)=\int\mathfrak{r}^w\tilde g\,\dd\xi$ for real $w\ge w_0$. Then there
are $\eps>0$, a polynomial $Q(w)=\prod_i(\kappa_iw+\lambda_i)$ with integers
$\kappa_i\ge1$ and $\lambda_i$, and a function $G$, holomorphic on
$\Re w>-\eps$, whose Taylor coefficients at $0$ lie in $\Per_\kk$, such that
$Q(w)I(w)=G(w)$ for $w\ge w_0$. In the simplest example
$I(w)=\int_0^1y^{w-1}\,\dd y=1/w$, and one can take $Q(w)=w$ and $G=1$.
\item[(Q7)] \emph{Stokes' theorem} \citep[Theorem~11.1]{Rudge2026}. Let $d\ge1$, let
$\Upsilon\colon[0,1]^d\to\R^N$ be continuous and semialgebraic and let
$\eta$ be a smooth $(d-1)$-form on $\R^N$ with complex coefficients. Then
$\Upsilon$ is differentiable almost everywhere, all its Jacobian minors of
order $d$, and those of order $d-1$ of its restrictions to the facets, are
integrable, and $\int_{[0,1]^d}\Upsilon^*\dd\eta$ equals the sum of the
integrals of $\Upsilon^*\eta$ over the facets, with the usual signs. Here
the pull-backs are formed pointwise where the maps are differentiable.
\end{itemize}

\begin{remark}[the field of coefficients]
\label{rem:field}
The results cannot be transferred from $\Ralg$ to $\kk$ by the
Tarski--Seidenberg principle alone, because they concern analytic functions and
integrals over $\R$. But the proofs in \citet{Rudge2026} are valid for every $\kk$. The only
property of $\Ralg$ which they use is that it is a real closed subfield of $\R$. In
detail:

(Q1) The integral of a real semialgebraic function is a difference of volumes of the
regions under its positive and negative parts, and for a complex function one takes the real and imaginary parts separately. Sums and products of volumes and their
multiples by positive elements of $\kk$ are volumes of semialgebraic sets, formed by
means of products with cubes, shifts and intervals $(0,c)$, $c\in\kk$.

(Q2) The proof in \citet[Appendix~A]{Rudge2026} is an induction on the dimension $N$. In
the step from $N$ to polynomials in $N+1$ variables, the charts are formed with the
ordered real roots of polynomials whose coefficients are polynomials over $\kk$,
with rational constants, and with monomial substitutions. So they are semialgebraic
over $\kk$. The step from polynomials to semialgebraic functions uses a polynomial
equation $p(x,h(x))=0$ with $p\in\kk[x][Y]$ for a semialgebraic function $h$, linear
algebra over the field $\kk(x)$, and finite semialgebraic partitions. The assertions
on units rest on the analytic implicit function theorem and on compactness of
$[0,1]^N$ in $\R^N$. These are statements about real-analytic functions in which the
coefficients may be arbitrary real numbers.

(Q3) The triangulation theorem \citep[Theorem~9.2.1]{BochnakCosteRoy1998} is proved for every real
closed field. One applies it over $\kk$ and transfers the assertions about the
resulting homeomorphism, which are first-order, to $\R$, as in
\citet[Theorem~2.8]{Rudge2026}.

(Q4) does not involve $\kk$. (Q5) follows from (Q2) by the integrability of
monomials.

(Q6) By (Q2) one is reduced to integrals of $y^{w\kappa+\lambda}u^wv$ over $(0,1)^N$,
with $u>0$ and $v$ analytic on a neighbourhood of $[0,1]^N$ and semialgebraic over
$\kk$ on the cube. The proof is an induction by partial integration, in which $u$ and
$v$ are only differentiated, multiplied, and divided by $u$, so that they remain
semialgebraic over $\kk$. The Taylor coefficients are integrals
$\int(\log\phi)^kh\,\dd y$ with $\phi>0$ and $h$ semialgebraic over $\kk$ and
$|\log\phi|^k|h|$ integrable. They lie in $\Per_\kk$ by (Q1), because $\log\phi$ is the
integral of $\pm1/r$ over the interval between $1$ and $\phi$. The exponent $w_0$ need
not lie in $\kk$.

(Q7) The map $\Upsilon$ is made analytic up to the boundary by (Q2). The smooth forms and
polynomials with which it is compared in the proof are not required to be
semialgebraic over $\kk$.

The angles $\theta\in\pi\Q$ which occur are harmless, since $\e^{\ii\theta}\in\Qbar$.
\end{remark}

I use (Q6) in the following form. It is the place where the difficulty described in \autoref{sec:whypi} is overcome.
The number $\ell$ of the lemma is defined as a limit, and a limit of periods need not be a period. But this limit is the
residue at $w=0$ of the meromorphic continuation of $I(w)$, and (Q6) shows that it lies in $\Per_\kk$.

\begin{lemma}
\label{lem:laurent}
In the situation of \textup{(Q6)}, let $\mathcal{M}$ be a meromorphic
function on the half-plane $\Re w>0$ with $\mathcal{M}(w)=I(w)$ for all
large real $w$, and suppose that $w\mathcal{M}(w)$ has a limit $\ell$ as
$w\to0$ along the positive reals. Then $\ell\in\Per_\kk$.
\end{lemma}

\begin{proof}
By the identity theorem $Q\mathcal{M}=G$ on $\Re w>0$. Write
$Q(w)=w^mQ_1(w)$ with $Q_1(0)\in\Z\setminus\{0\}$, and
$G(w)=\sum_ig_iw^i$ with $g_i\in\Per_\kk$. Then
$w\mathcal{M}(w)=w^{1-m}G(w)/Q_1(w)$. Since this has a finite limit,
$g_i=0$ for $i<m-1$, and $\ell=g_{m-1}/Q_1(0)$ if $m\ge1$, while $\ell=0$ if
$m=0$.
\end{proof}

\section{Reduction to cubes in smooth affine varieties}
\label{sec:reduction}

To follow the function $H$ to small $s$, one has to deform the domain of integration in a complex space. For this the
data have to be analytic, whereas a semialgebraic function may have jumps, kinks and poles. This section
prepares the data in two steps. \autoref{lem:cubes} writes the value distribution as a finite sum of contributions of cubes. On each cube the
function and the density, which includes the Jacobian of the parametrisation, are analytic up to the boundary; null sets and pieces with density zero are omitted. \autoref{prop:lift} extends them from the cube to
a complex manifold $Y\subseteq\C^N$ of dimension $n$ on which they are polynomials in the coordinates of $\C^N$.

A typical example is $u(x)=\sqrt{1+x}$ on $[0,1]$. It does not extend to a holomorphic function on $\C$. But it extends to
$Y=\{(z,\eta)\in\C^2:\eta^2=1+z,\ \eta\ne0\}$, where it is the coordinate $\eta$, and $z$ is a local coordinate at
every point of $Y$. The interval lies in $Y$ as the set of points $(x,\sqrt{1+x})$. The point $\eta=0$ is removed, because $z$ is not a local
coordinate there; if one adds the coordinate $1/\eta$, then $Y$ is a closed subset of $\C^3$. If the data are polynomials, then one can take $Y=\C^n$,
and the rest of the paper can be read with this case in mind.

\begin{lemma}
\label{lem:cubes}
The value distribution $\nu$ of a semialgebraic pair is a finite sum of
measures $u_*(b\,\dd x|_{[0,1]^n})$, $n\ge0$, where $u,b\colon[0,1]^n\to\C$
are semialgebraic and are restrictions of real-analytic functions on a
neighbourhood of $[0,1]^n$. In particular $\nu$ has compact support. It has
finitely many atoms, and they lie in $\kk(\ii)$.
\end{lemma}

\begin{proof}
Consider one term $(f_i,g_i)$ with $N=N_i\ge1$; for $N_i=0$ the values of $f_i$ and
$g_i$ lie in $\kk(\ii)$, and there is nothing else to prove. Apply (Q2) to the real and imaginary parts of
$f_i\circ\Theta$ and of $(g_i\circ\Theta)J_\Theta$. By the change of
variables formula the term is the sum over the charts $\tau$ of
$u_*(b\,\dd y|_{(0,1)^N})$, where $u=f_i\circ\Theta\circ\tau$ and
$b=(g_i\circ\Theta\circ\tau)(J_\Theta\circ\tau)\,|\!\det\tau'|$. The real and
imaginary parts of $u$ and $b$ are monomial. Discard the charts with $b=0$.
Since $b$ is integrable, a non-zero component $y^\lambda v$ of $b$ has
$\lambda\in\N^N$. If a component $y^\kappa w$ of $u$ had $\kappa_j<0$, then
$|u|^m|b|\ge c\,y^{m\kappa+\lambda}$ with $c>0$ would not be integrable for
large $m$. So the components of $u$ and $b$ are restrictions of analytic
functions on a neighbourhood of the closed cube. Their graphs over the
closed cube are the closures of their graphs over the open cube, so $u$ and
$b$ are semialgebraic on $[0,1]^N$. If $u$ is not constant, its level sets
are null sets, by analyticity. If $u$ is constant, its value is the value
of a semialgebraic function at a point of $\kk^N$ and lies in $\kk(\ii)$.
\end{proof}

I fix such a decomposition of $\nu$ and let $\rho_\nu\ge1$ be a bound for
$|u|$ on the cubes of all its terms. Then $H(s)=\int\dd\nu(z)/(s-z)$ is
holomorphic for $|s|>\rho_\nu$, with the expansion \eqref{eq:H}. The
Cauchy transform
\begin{equation}
\Phi(s)=\int_\C\frac{\dd\nu(z)}{s-z}
\end{equation}
is defined for almost every $s\in\C$ and is locally integrable, because
$\int_K|s-z|^{-1}\,\dA(s)$ is bounded uniformly in $z$ for compact $K$. By
Fubini's theorem and the Cauchy--Pompeiu formula
$\int\dbar X(s)\,(s-z)^{-1}\,\dA(s)=-\pi X(z)$ \citep[Theorem~1.2.1]{Hormander1990SCV},
\begin{equation}
\int_\C\Phi\,\dbar X\,\dA=-\pi\int_\C X\,\dd\nu\qquad(X\in C_c^\infty(\C)).
\label{eq:dbarPhi}
\end{equation}
Of course $\Phi=H$ on $|s|>\rho_\nu$.

The next lemma gives a weighted bound near a point $a$ for the Cauchy transform $\Phi'_a$ of the measure which is obtained from $\nu$ by removing the atom at $a$. It implies that the mean of
$|(s-a)\Phi'_a(s)|$ over the disc of radius $r$ about $a$ tends to $0$ as $r\to0$. This was used in the sketch of \autoref{sec:whypi}.

\begin{lemma}
\label{lem:bulk}
Let $a\in\kk(\ii)$, and let $\Phi_a'$ be the Cauchy transform of
$\nu-\nu(\{a\})\delta_a$. Then
$\int_{|s-a|<1}|\Phi'_a(s)|\,|s-a|^{-1}\,\dA<\infty$.
\end{lemma}

\begin{proof}
The measure $\nu-\nu(\{a\})\delta_a$ is the sum of the terms
$u_*(b\,\dd x)$ of \autoref{lem:cubes} with $u\not\equiv a$. By (Q4) and
Tonelli's theorem it is enough to show that
$\int_{[0,1]^n}\logp(1/|u-a|)\,|b|\,\dd x<\infty$ for such a term. For
$n=0$ this is clear. Let $n\ge1$ and apply (Q2) to the semialgebraic function $|u-a|$ on $(0,1)^n$. In
a chart $|u-a|\circ\tau=y^\kappa v$ with $\kappa\in\N^n$ and a unit $v$,
because $|u-a|$ is bounded and not identically zero on the image of the
chart; and $\det\tau'$ is monomial and integrable, hence bounded. Since $b$
is bounded, the claim follows from the integrability of $|\log y_j|$ on the
cube.
\end{proof}

The functions $u$ and $b$ of \autoref{lem:cubes} need not be polynomials,
but they are algebraic functions, and they extend to a variety which is \'etale over
affine space.

\begin{proposition}
\label{prop:lift}
Let $n\ge1$ and let $u,b$ be as in \autoref{lem:cubes}. There are $N\ge n$,
a Zariski closed smooth subvariety $Y\subseteq\C^N$ of pure dimension $n$
defined by polynomials with coefficients in $\kk$, polynomials
$U,B\in\kk(\ii)[Z_1,\dots,Z_N]$, and a continuous, semialgebraic, real-analytic
map $q\colon[0,1]^n\to Y$ such that
\begin{itemize}
\item[(a)] the projection $p\colon Y\to\C^n$ to the first $n$ coordinates
$z=(z_1,\dots,z_n)$ is a local biholomorphism;
\item[(b)] $p(q(x))=x$, $U(q(x))=u(x)$ and $B(q(x))=b(x)$ for
$x\in[0,1]^n$.
\end{itemize}
If $u$ and $b$ are polynomials with coefficients in $\kk(\ii)$ one may take
$Y=\C^n$ and $q(x)=x$.
\end{proposition}

The proof is the general form of the example with $\sqrt{1+x}$. One adjoins the functions $u$ and $b$ to the ring of polynomials
in $x$, passes to the integral closure, and removes the points at which the $x_j$ are not local coordinates. The main point is that none of the
removed points lies on the cube. This is shown by comparing the functions with their Taylor series.

\begin{proof}
Let $h_1,\dots,h_4$ be the real and imaginary parts of $u$
and $b$, analytic on a connected open neighbourhood $W$ of $[0,1]^n$. The
graph of $h_i$ over the cube is a semialgebraic set of dimension $n$ in
$\R^{n+1}$, so there is a non-zero $P_i\in \kk[x,T]$ which vanishes on it
\citep[Definition~2.8.1 and Proposition~2.8.7]{BochnakCosteRoy1998}; here the dimension theory is applied over the real
closed field $\kk$, and the vanishing of $P_i$ on the graph transfers to
$\R$. By the identity theorem $P_i(x,h_i(x))=0$ on
$W$, and $P_i$ has positive degree in $T$. So $h_i$ is algebraic over
$\kk(x)$. Let $\mathcal{A}=\kk[x_1,\dots,x_n,h_1,\dots,h_4]$, a subring of the
ring $C^\omega(W)$ of real-analytic functions on $W$. It is a domain,
finitely generated over $\kk$, of dimension $n$. Let $\mathcal{B}$ be its
integral closure in its fraction field; it is a finite
$\mathcal{A}$-module. An element of $\mathcal{B}$ is a quotient of analytic
functions on $W$ which is integral over the ring of analytic germs at each
point of $W$. These rings are factorial, hence integrally closed, so
$\mathcal{B}\subseteq C^\omega(W)$. Every element of $\mathcal{B}$ is
semialgebraic on $[0,1]^n$: it is continuous and equal to $P/Q$ with
$P,Q\in\mathcal{A}$ on the dense semialgebraic set $\{Q\ne0\}$, so its graph
is the closure of a semialgebraic set. Let $X=\Spec\mathcal{B}$, a normal
affine variety over $\kk$ of dimension $n$, with the morphism
$p\colon X\to\A^n_\kk$ given by $x_1,\dots,x_n$.

\emph{Claim: $p$ is \'etale at the $\kk$-point $\sigma(a)$ of $X$ given by
evaluation at $a$, for every $a\in[0,1]^n\cap \kk^n$.} Evaluation at $a$ maps
$\mathcal{B}$ to $\kk$, because the elements of $\mathcal{B}$ are
semialgebraic on the cube. Their partial derivatives of all orders are
again semialgebraic on the cube, as limits of difference quotients formed
with points of the cube, so the
Taylor coefficients at $a$ of an element of $\mathcal{B}$ lie in $\kk$.
To prove the claim one has to show that the functions $x_j-a_j$ are formal local coordinates at $\sigma(a)$, that is, that the
completed local ring there is the ring of power series in them. Taylor expansion gives a map in one direction, and the normality
of $X$ will show that it is injective.
Let $\OO$ be the local ring of $X$ at $\sigma(a)$. It is a normal local
domain of dimension $n$, essentially of finite type over a field. Hence its
completion $\widehat{\OO}$ is a normal domain of dimension $n$
\citep[Scholie~7.8.3(ii), (iii) and~(v)]{EGA42}. Taylor expansion at $a$ is a homomorphism
$\mathcal{B}\to \kk[[x-a]]$. It maps the maximal ideal of $\sigma(a)$ into
the maximal ideal of $\kk[[x-a]]$ and the other elements of $\mathcal{B}$ to
units. So it induces a local homomorphism $\OO\to \kk[[x-a]]$, which extends
to a homomorphism $T\colon\widehat{\OO}\to \kk[[x-a]]$. Its composition with
$p^*\colon \kk[[x-a]]\to\widehat{\OO}$ is the identity. So $T$ is surjective,
and its kernel is a prime ideal $\mathfrak q$ with
$\dim\widehat{\OO}/\mathfrak q=n=\dim\widehat{\OO}$. In a noetherian local
domain such a prime is zero. Hence $p^*$ is an isomorphism of the completed
local rings, and $p$ is \'etale at $\sigma(a)$
\citep[Proposition~17.6.3]{EGA44}.

The complement in $X$ of the open set where $p$ is \'etale is the zero set
of an ideal $(g_1,\dots,g_t)$ of $\mathcal{B}$. The set of common zeros of
the functions $g_i$ in $[0,1]^n$ is semialgebraic and, by the claim,
contains no point of $\kk^n$. So it is empty, and $g=\sum_ig_i^2$ is positive
on $[0,1]^n$. Shrinking $W$, one may assume that $g>0$ on $W$. Let
$X'=\Spec\mathcal{B}[1/g]$. Since $g$ lies in the ideal $(g_1,\dots,g_t)$, it vanishes at all points where $p$ is not \'etale, and these
points are not in $X'$. So $X'$ is affine and \'etale over $\A^n_\kk$, hence
smooth of pure dimension $n$. Choose generators of the $\kk$-algebra
$\mathcal{B}[1/g]\subseteq C^\omega(W)$, the first $n$ being
$x_1,\dots,x_n$. They embed $X'$ as a closed subvariety of $\A^N_\kk$. Let $Y$
be its set of complex points, and let $q(a)$ be the vector of the values of
the generators at $a\in[0,1]^n$. Then $q$ is real-analytic and
semialgebraic, $p\circ q$ is the identity, and (a) holds because an \'etale
morphism of smooth complex varieties is a local biholomorphism. Since
$h_1,\dots,h_4\in\mathcal{B}[1/g]$, there are polynomials $U$ and $B$ with
coefficients in $\kk(\ii)$ as required.
\end{proof}

Call the sets $\{Z\in Y:z_j=e\}$, $1\le j\le n$, $e\in\{0,1\}$, the
\emph{flats} of $Y$. The map $q$ sends each facet of the cube into a flat.
The holomorphic $n$-form
\begin{equation}
\omega=B\,\dd z_1\wedge\dots\wedge\dd z_n
\end{equation}
on $Y$ satisfies $q^*\omega=b\,\dd x$, and it restricts to zero on every
flat, because $z_j$ is constant there. So if the cube is deformed in $Y$ and its facets move within the flats, they
contribute nothing to the integrals.

\section{Thimble currents}
\label{sec:thimble}

This section contains the geometric part of the proof. Let $V$ be a sector with vertex $a$; for the mass theorem $a=0$. The aim is to continue $H$ from large $|s|$ to
the whole of $V$. The integral $\int b\,\dd x/(s-u)$ defines a holomorphic function of $s$ where the function $u$ does not take the
value $s$. So one deforms the cube in $Y$ in such a way that the values of $U$ on it finally avoid every given compact subset of $V$. This is done in two steps.
\begin{itemize}
\item The \emph{push} (\autoref{prop:push}) moves the points of the cube along a vector field on $Y$ which decreases $|U-a|$. In the
end all the values of $U$ in $V$ are close to the vertex $a$.
\item The \emph{contraction} (\autoref{prop:contract}) moves the points further, so that the remaining values in $V$ tend to the vertex.
\end{itemize}
The deformation depends on the $n$ coordinates of the cube and on the time. The difference between the
continuation and the original integral is given by an integral over these $n+1$ variables. The data of this integral form the \emph{thimble current}. The
deformations are constructed as semialgebraic maps, so that the results on periods in \autoref{sec:prelim} can be applied.

\subsection{Bent sectors and the main statement}

Ordinary sectors are sufficient for the mass theorem and for all the results of this paper except those on growth. A reader who is not interested in
\autoref{thm:growth} can take $c=0$ in what follows. Then $\varphi_c(s)=s$, the sets below are sectors with straight sides, and the
discussion of their shape can be skipped.

For $c\in\C$ let $\varphi_c(s)=s/(1-cs)$, so that
$1/\varphi_c(s)=1/s-c$ and $\varphi_c^{-1}(\sigma)=\sigma/(1+c\sigma)$. For
$\gamma_1<\gamma_2<\gamma_1+\pi$ let
\begin{align}
\Bc_c(\gamma_1,\gamma_2)&=\{s\in\C:s\ne0,\ cs\ne1,\
\varphi_c(s)\in\cone(\gamma_1,\gamma_2)\},\\
\cB_c(\gamma_1,\gamma_2)&=\{s\in\C\setminus\{0\}:\text{either }cs=1\text{ or }
\varphi_c(s)\in\overline{\cone}(\gamma_1,\gamma_2)\}.
\end{align}
For $c=0$ these are the cone and the closed sector without its vertex. In
general $\Bc_c$ is open and connected, being the image of a cone, or of a
cone with one point removed, under the M\"obius map $\varphi_c^{-1}$. In
the coordinate $\zeta=1/s$ the set $\cB_c(\gamma_1,\gamma_2)$ is the closed
sector with vertex $c$ and directions in $[-\gamma_2,-\gamma_1]$, vertex
included, with the point $\zeta=0$ removed. For $c\ne0$ consider the image of the cone under $\varphi_c^{-1}$ on the Riemann sphere, which is
$\Bc_c(\gamma_1,\gamma_2)$ with the point $\infty$ added if $-1/c$ lies in the cone. Its boundary consists of the images
of the two boundary rays of the cone. These are two
arcs of circles or lines from $0$ to $1/c$; I call
$\Bc_c(\gamma_1,\gamma_2)$ a \emph{bent sector} with vertex $0$ and tip
$1/c$. If $-1/c\notin\overline{\cone}(\gamma_1,\gamma_2)$, both arcs are
bounded, one of them may be the segment from $0$ to $1/c$, and the bent sector is the
bounded region between them. If $-1/c\in\cone(\gamma_1,\gamma_2)$, the bent sector is unbounded: it
contains the complement of a compact subset of $\C$, and $\infty$ becomes an interior
point if it is added. If $-1/c$ lies on a
boundary ray of the cone, one of the two arcs passes through $\infty$ and
is the line through $0$ and $1/c$ without the open segment between these
points. All three cases are allowed in what follows.

Near $0$ a bent sector is close to the cone. Let $|c|\le1$. Then
$\varphi_c^{-1}$ is holomorphic on the unit disc, so
$\varphi_c^{-1}(S(\gamma_1,\gamma_2))$ is a subset of $\C$, and it is
contained in $\Bc_c(\gamma_1,\gamma_2)$. Since $|\varphi_c(s)|\to0$ as $s\to0$, and since the
directions of $\varphi_c(s)$ and $s$ differ by the angle $\arg(1-cs)$, which tends to $0$,
\begin{equation}
\{r\e^{\ii\theta}:0<r<r_0,\ \theta_1\le\theta\le\theta_2\}\subset
\varphi_c^{-1}\bigl(S(\gamma_1,\gamma_2)\bigr)\subset\Bc_c(\gamma_1,\gamma_2)
\qquad(\gamma_1<\theta_1<\theta_2<\gamma_2)
\label{eq:bentnear}
\end{equation}
for some $r_0>0$ depending on $c$ and the angles. The restriction on $c$ ensures the second inclusion for all angles: if $|c|>1$, the pole $-1/c$ of
$\varphi_c^{-1}$ may lie in $S(\gamma_1,\gamma_2)$. In
\autoref{thm:thimble} and in all applications $|c|<\frac14$.

\begin{definition}
\label{def:thimble}
Let $\nu$ be a complex measure on $\C$ with compact support, let
$a,c\in\kk(\ii)$, let $\gamma_1<\gamma_2<\gamma_1+\pi$ be in $\pi\Q$, and let
$V=a+\Bc_c(\gamma_1,\gamma_2)$. A \emph{thimble current} for $\nu$ on $V$
consists of $N\ge1$ and semialgebraic functions $F,g\colon\R^N\to\C$ such
that
\begin{itemize}
\item[(T1)] $g$ is integrable on $F^{-1}(C)$ for every compact $C\subset V$;
\item[(T2)] $\displaystyle\int_{\R^N}\dbar X(F)\,g\,\dd\xi=\int_\C X\,\dd\nu$
for every $X\in C_c^\infty(V)$;
\item[(T3)] there is $R_F>0$ with $|c|R_F<1$ such that $|F-a|\le R_F$ on
$\{g\ne0\}$.
\end{itemize}
\end{definition}

In words: the push-forward $F_*(g\,\dd\xi)$ is a complex Radon measure on
$V$ whose $\dbar$, in the sense of distributions, is $-\nu$ there, and it
vanishes near the tip of $V$, or near $\infty$ if $c=0$. This is useful because the Cauchy transform satisfies
$\dbar\Phi=\pi\nu$, by \eqref{eq:dbarPhi}. So the sum $\Phi+\pi F_*(g\,\dd\xi)$ is annihilated by $\dbar$ and is given by a
holomorphic function on $V$, which is equal to $\Phi$ near the tip. In \autoref{thm:thimble} the tip is so far away that $\Phi=H$ there. Then the
sum is the continuation of $H$. The precise statement is
\autoref{prop:cont}. For the unit disc with $f=x_1+\ii x_2$ the push-forward is written down in \autoref{ex:disc}.

\begin{theorem}
\label{thm:thimble}
Let $\nu$ be the value distribution of a semialgebraic pair, with
$\rho_\nu$ as in \autoref{sec:reduction}. There is a finite set
$E\subset\kk(\ii)$ with the following property. Let $a,c\in\kk(\ii)$ with
$4|c|\,(\rho_\nu+|a|+1)<1$, and let $\gamma_1<\gamma_2<\gamma_1+\pi$ be in
$\pi\Q$ with
\begin{equation}
\bigl(a+\cB_c(\gamma_1,\gamma_2)\bigr)\cap E=\emptyset .
\label{eq:avoid}
\end{equation}
Then $\nu$ has a thimble current on $V=a+\Bc_c(\gamma_1,\gamma_2)$ with
$R_F=4(\rho_\nu+|a|)+3$.
\end{theorem}

For $c=0$ the condition is that the closed sector with vertex $a$, without
the vertex, does not meet $E$. The point $a$ itself may belong to $E$. The elements of $E$ are the values at which a
deformation can get stuck: the critical values of $U$, those of its restrictions to the flats and their intersections, and certain values which are
approached at infinity. For $f=x_1x_2$ on $[0,1]^2$, for example, the construction gives $E=\{0,1\}$. The rest of
\autoref{sec:thimble} is the proof of \autoref{thm:thimble}.

Thimble currents $(F_j,g_j)$, $1\le j\le J$, for measures $\nu_j$ on the
same $V$, given by the same $a$, $c$, $\gamma_1$ and $\gamma_2$, can be added. First extend them to a common dimension $N$, by
multiplying $g_j$ by the indicator function of a unit cube in the extra
variables. Then add one more variable $\xi_{N+1}$, and for
$j-1\le\xi_{N+1}<j$ let $F(\xi,\xi_{N+1})=F_j(\xi)$ and
$g(\xi,\xi_{N+1})=g_j(\xi)$; for the other values of $\xi_{N+1}$ let
$F=F_1(\xi)$ and $g=0$. Then $(F,g)$ is a thimble current for
$\sum_j\nu_j$ on $V$, with $R_F=\max_jR_{F_j}$. If $\nu=0$, one takes $E=\emptyset$ and $F=g=0$. By \autoref{lem:cubes} it is therefore enough to treat one term
$\nu=u_*(b\,\dd x|_{[0,1]^n})$ and to take the union of the finite sets
obtained. If $n=0$ or $u$ is constant, let $E$ consist of the one value of
$u$; then $F=g=0$ is a thimble current, because $X(u)=0$ for
$X\in C_c^\infty(V)$ by \eqref{eq:avoid}. So let $n\ge1$ and $u$ not
constant, and let $Y,p,q,U,B$ be as in \autoref{prop:lift}. Replacing $u$
and $U$ by $u-a$ and $U-a$ one may assume that $a=0$, provided that the set
$E$ constructed below from $(Y,U)$ satisfies $E(Y,U-a)=E(Y,U)-a$. This will
be clear from its definition. I fix a rational $R_1$ with
$\rho_\nu+|a|\le R_1\le\rho_\nu+|a|+\frac14$ and $4|c|(R_1+1)\le1$. Then
$R_1\ge1$, after the translation $|u|\le R_1$ on the cube, and
$4R_1+2\le4(\rho_\nu+|a|)+3$.

\subsection{The weighted gradient}

To make $|U|$ smaller one looks for a tangent vector field $\V$ with $\dd U(\V)=-U$ on the relevant part of $Y$. (For bent sectors this will be
replaced by $\dd U(\V)=-U(1-cU)$.) There are three
requirements. The flats have to be preserved. The points must not escape to infinity in finite time. And $\dd U$ must not
become too small, since otherwise $\V$ would be too large. The following definitions take care of the first two, by means of the weights $\Lambda$ and $G$. The
third one is the subject of \autoref{prop:E}.

For $Z\in Y$ let $J(Z)\colon\C^n\to T_ZY\subseteq\C^N$ be the inverse of the
derivative of $p$, and let
\begin{equation}
\Lambda(Z)=\operatorname{diag}_j\Bigl(\frac{z_j(z_j-1)}{\sqrt{1+|z_j|^2}}\Bigr),
\qquad
G=I+\frac{(J\Lambda)^*(J\Lambda)}{1+|Z|^2},\qquad
\ell=\dd U\circ J\Lambda ,
\end{equation}
where ${}^*$ is the conjugate transpose and $\ell$ is a row vector. With
$\|w\|_G^2=w^*Gw$ define
\begin{equation}
D(Z)=\bigl(\ell G^{-1}\ell^*\bigr)^{1/2}=\sup_{w\ne0}\frac{|\ell w|}{\|w\|_G}.
\label{eq:D}
\end{equation}
These are continuous semialgebraic functions on $Y$. The factor $\Lambda$
makes the vector fields $J\Lambda w$ tangent to the flats, and the metric $G$
limits their growth:
\begin{equation}
|J\Lambda w|\le\sqrt{1+|Z|^2}\;\|w\|_G .
\label{eq:Ggrowth}
\end{equation}
The function $D$ depends on $U$ only through $\dd U$, so it is the same for
$U$ and $U-a$.

\begin{proposition}
\label{prop:E}
Let $E$ be the set of $e\in\C$ for which there are $Z^{(i)}\in Y$ with
$D(Z^{(i)})\to0$ and $U(Z^{(i)})\to e$. Then $E$ is finite and
$E\subset\kk(\ii)$. If $C\subset\C$ is compact and disjoint from $E$, then $D$
is bounded below by a positive constant on $U^{-1}(C)$.
\end{proposition}

This is a theorem of the type of Sard's theorem, which also takes the behaviour at infinity into account. The idea of the proof is to
use coordinates in which all the functions are monomial. In these coordinates the bounded functions $D/(1+D)$ and $U/\sqrt{1+|U|^2}$ extend to the closed cube, and the derivative of $U$ with respect to a coordinate $y_i$ is
bounded by a multiple of $D$, as long as $y_i$ is not close to $0$. So at a point where the extension of $D/(1+D)$ is zero one can move along the coordinate directions to a vertex of the cube without changing the value of $U$,
and there are only finitely many vertices.

\begin{proof}
The second statement follows from the definition of $E$ and the
compactness of $C$. For the first, note that $Y$ is a semialgebraic
manifold of real dimension $2n$. It is a finite disjoint union of
semialgebraic sets, each semialgebraically homeomorphic to an open cube
\citep[Proposition~2.9.10]{BochnakCosteRoy1998}. Those of dimension $2n$ are open in $Y$,
and their union is dense. So $Y$ has an open dense subset which is a finite
union of images of semialgebraic homeomorphisms $\phi\colon(0,1)^{2n}\to Y$
onto open subsets. Let $\beta(s)=s/\sqrt{1+|s|^2}$, a semialgebraic
homeomorphism of $\C$ onto the unit disc which does not increase distances.
Apply (Q2) to the compositions with $\phi$ of the real and imaginary parts
of all the coordinates $Z_i$, of $\Re z_j-1$, of $\Re\beta(U)$ and
$\Im\beta(U)$, and of $D/(1+D)$. This gives finitely many maps
$\zeta=\phi\circ\tau\colon(0,1)^{2n}\to Y$, whose images are open with dense
union, such that all these functions become monomial on $(0,1)^{2n}$. In
particular $\zeta$ is real-analytic. Since $p$ is open, no $z_j\circ\zeta$ is
constant.

Fix $\zeta$ and $\eps>0$. A monomial function $h=y^dv$ satisfies
$|\partial_ih|\le C_\eps|h|$ on $\{y_i\ge\eps\}$. Hence on this set, writing
$z_j$ for $z_j\circ\zeta$,
\begin{equation}
|\partial_i\zeta|\le C|\zeta|,\qquad
|\partial_iz_j|\le C\min(|z_j|,|z_j-1|)
\end{equation}
with a constant $C$ depending on $\eps$. The modulus of the $j$th diagonal
entry of $\Lambda$ is bounded below by a positive multiple of
$\min(|z_j|,|z_j-1|)$, because $\max(|z_j|,|z_j-1|)/\sqrt{1+|z_j|^2}$ is
bounded below. So the vector $w=\Lambda^{-1}\partial_iz$, which is defined
on the dense open set where no $z_j$ is $0$ or $1$, is bounded. Since
$\zeta$ has values in $Y$, $J\Lambda w=J\partial_iz=\partial_i\zeta$. By the
first bound $\|w\|_G$ is bounded, and by \eqref{eq:D}
\begin{equation}
|\partial_i\beta(U\circ\zeta)|\le|\partial_i(U\circ\zeta)|=|\ell w|\le
C'\,D\circ\zeta\qquad(y_i\ge\eps).
\label{eq:dbeta}
\end{equation}
By continuity this holds at all points of the open cube with $y_i\ge\eps$.

The functions $D/(1+D)$ and $\beta(U)$, composed with $\zeta$, are bounded
with monomial components. So they extend to analytic functions
$\hat D=y^dv$ with $d\in\N^{2n}$, or $\hat D=0$, and $\hat\beta$ on the
closed cube. Let $y$ be a point of the closed cube with $\hat D(y)=0$. If
$y_i>0$, then $\hat D$ still vanishes on the segment on which $y_i$ is
increased to $1$. Since $D\circ\zeta=\hat D/(1-\hat D)$ on the open cube,
\eqref{eq:dbeta} gives $|\partial_i\hat\beta|\le C'\hat D/(1-\hat D)$ at the
points of the open cube with $y_i\ge\eps$, and by continuity at the points
of the closed cube with $y_i\ge\eps$ and $\hat D<1$. So
$\partial_i\hat\beta=0$ on this segment. Increasing all the positive
coordinates to $1$, one after the other, shows that $\hat\beta(y)$ is the
value of $\hat\beta$ at a vertex of $[0,1]^{2n}$.

Now let $e\in E$, with a sequence $Z^{(i)}$. By continuity of $D$ and $U$
the points may be moved into the dense union of the images of the maps
$\zeta$, and after passing to a subsequence $Z^{(i)}=\zeta(y^{(i)})$ for one
$\zeta$, with $y^{(i)}\to y\in[0,1]^{2n}$. Then $\hat D(y)=0$ and
$\beta(e)=\hat\beta(y)$. So $\beta(e)$ is one of finitely many vertex
values. These lie in $\kk(\ii)$, being values of semialgebraic functions at
points with coordinates in $\kk$, and then
$e=\beta(e)/\sqrt{1-|\beta(e)|^2}$ lies in $\kk(\ii)$.
\end{proof}

\subsection{The push}

The push follows a vector field along which $U$ moves towards the vertex. The flow of a semialgebraic vector field is in general not
semialgebraic; the flow of $\dot x=x$ contains the exponential function. So the flow is replaced by a finite number of
small steps, as in Euler's method for differential equations. The first lemma says that small steps in $Y$ are well defined.

\begin{lemma}[small steps in $Y$]
\label{lem:step}
Let $L\subset Y$ be compact and semialgebraic. There are rational
$r,\varrho>0$ and $C>0$ such that for $Z\in L$ and $h\in\C^n$ with
$|h|\le\varrho$ there is exactly one $Z'\in Y$ with $|Z'-Z|<r$ and
$p(Z')=p(Z)+h$. The map $(Z,h)\mapsto Z'$ is continuous and semialgebraic,
and $|Z'-Z-J(Z)h|\le C|h|^2$.
\end{lemma}

\begin{proof}
The map $p$ is a local biholomorphism and $Y$ is closed in $\C^N$. If there
were $Z_i\in L$ and distinct points $Z_i',Z_i''\in Y$ within $1/i$ of $Z_i$
with $p(Z_i')=p(Z_i'')$, a limit point of the $Z_i$ would contradict local
injectivity. So there is $r$ such that $p$ is injective on
$Y\cap\{|Z'-Z|<r\}$ for every $Z\in L$. By compactness the local inverses of
$p$ at the points of $L$ are defined on balls of a fixed radius
$\varrho_0$, on which their first two derivatives are bounded, say by
$C_1$ and $2C$. Choose a rational $\varrho<\varrho_0$ with
$C_1\varrho\le r/2$. For $Z\in L$ and $|h|\le\varrho$ the local inverse at
$Z$ then gives a point $Z'\in Y$ with $p(Z')=p(Z)+h$ and
\begin{equation}
|Z'-Z|\le C_1|h|\le r/2 ,
\label{eq:stephalf}
\end{equation}
and it is the only such point with $|Z'-Z|<r$. The estimate follows from
Taylor's formula, the first derivative of the local inverse at $p(Z)$ being
$J(Z)$. The graph of the map is defined by a first-order formula. For the
continuity let $(Z_i,h_i)\to(Z,h)$ in $L\times\{|h|\le\varrho\}$. The points
$Z_i'$ are bounded and $Y$ is closed, so it is enough to show that every
limit point $Z_*$ of the sequence $Z_i'$ is equal to $Z'$. Now $Z_*\in Y$,
$p(Z_*)=p(Z)+h$, and $|Z_*-Z|\le r/2<r$ by \eqref{eq:stephalf}. So $Z_*=Z'$
by uniqueness.
\end{proof}

\begin{proposition}[the push]
\label{prop:push}
Let $a=0$, and let $c$, $\gamma_1,\gamma_2$ and $R_1$ be as above, with
\eqref{eq:avoid}. For every $\delta>0$ there is a continuous semialgebraic
map $P_1\colon[0,1]\times[0,1]^n\to Y$ with $P_1(0,x)=q(x)$ such that
\begin{itemize}
\item[(a)] if $x_j=e\in\{0,1\}$, then $P_1(t,x)$ lies in the flat
$\{z_j=e\}$ for all $t$;
\item[(b)] if $U(P_1(1,x))\in\Bc_c(\gamma_1,\gamma_2)$, then
$|U(P_1(1,x))|<\delta$;
\item[(c)] $|U(P_1(t,x))|\le4R_1+2$ for all $t$ and $x$.
\end{itemize}
\end{proposition}

\begin{proof}
I work with the function $\sigma=\varphi_c(U)$ in place of $U$. On the cube
$|cu|\le\frac14$, so $\sigma\circ q$ is defined and
$|\sigma\circ q|\le2R_1$. One may assume that $\delta<1$ is rational, and I
put $\delta'=\delta/2$.

\emph{The cut-off.} Since $E$ is finite, there are $\alpha_1<\gamma_1$ and
$\alpha_2>\gamma_2$ in $\pi\Q$ with $\alpha_2-\alpha_1<\pi$ and
$\cB_c(\alpha_1,\alpha_2)\cap E=\emptyset$; this is clear in the coordinate
$\zeta=1/s$, where $\cB_c$ is a closed sector with vertex $c$. Let
$\Gamma=\{\e^{\ii\theta}:\gamma_1\le\theta\le\gamma_2\}$. As in
\citet[proof of Proposition~9.1]{Rudge2026}, with $2R_1$ and $\delta'$ in place of
$R_1$ and $\delta$, choose a rational $\eps_1>0$ and a continuous
semialgebraic function $\chi\colon\C\to[0,1]$ such that $\chi(\sigma)=1$ if
$\delta'/2\le|\sigma|\le2R_1+1$ and $\dist(\sigma/|\sigma|,\Gamma)\le\eps_1$,
and such that the support of $\chi$ lies in the compact set $A_0$ of all
$\sigma\in\overline{\cone}(\alpha_1,\alpha_2)$ with
$\delta'/4\le|\sigma|\le2R_1+2$. On $A_0$ one has $|c\sigma|\le\frac12$. So
$A_0'=\varphi_c^{-1}(A_0)$ is a compact subset of $\cB_c(\alpha_1,\alpha_2)$,
on which $|s|\le2|\sigma|\le4R_1+4$ and $\frac23\le|1-cs|\le2$, where
$\sigma=\varphi_c(s)$. By \autoref{prop:E} there is a rational $c_0>0$ with
$D\ge c_0$ on $U^{-1}(A_0')$. Let $\tilde\chi=\chi\circ\varphi_c$, extended by
$0$ to the point $1/c$ if $c\ne0$. It is a continuous semialgebraic function
on $\C$ with support in $A_0'$.

\emph{The vector field.} Let
\begin{equation}
w=-\tilde\chi(U)\,U\,(1-cU)\,\frac{G^{-1}\ell^*}{\max(D^2,c_0^2)},\qquad
\V=J\Lambda w .
\label{eq:field}
\end{equation}
Then $\V$ is a continuous semialgebraic tangent field on $Y$, with
\begin{equation}
\dd U(\V)=\ell w=-\tilde\chi(U)\,U\,(1-cU),\qquad
|\V|\le L_0\sqrt{1+|Z|^2},\quad L_0=8(R_1+1)/c_0 .
\label{eq:fieldprop}
\end{equation}
The first holds because $D\ge c_0$ where $\tilde\chi(U)\ne0$. The second
follows from \eqref{eq:Ggrowth}, from $\|G^{-1}\ell^*\|_G=D$ and from the
bounds for $|s|$ and $|1-cs|$ on $A_0'$. Moreover $\dd p(\V)=\Lambda w$ has
zero $j$th component on $\{z_j=0\}$ and on $\{z_j=1\}$. Since
$\varphi_c'(s)\,s\,(1-cs)=\varphi_c(s)$, the first formula says that along
$\V$ the function $\sigma$ changes at the rate $-\chi(\sigma)\sigma$.

\emph{The Euler scheme.} Choose an integer $m_0\ge1$ with
$2R_1\e^{-m_0}<\delta'/4$, and then a rational
$R_2>(1+\sup|q|)\,\e^{(L_0+1)m_0}$. Let $L=\{Z\in Y:|Z|\le R_2\}$, with
$r,\varrho$ as in \autoref{lem:step}. For an integer $M\ge2$ so large that
$M^{-1}|\Lambda w|\le\varrho$ on $L$, define on $L$ the map
$\mathcal{E}_\tau$, $0\le\tau\le1$, which takes $Z$ to the point $Z'$ of
\autoref{lem:step} with $h=\tau M^{-1}\Lambda w(Z)$. Uniformly on $L$,
\begin{equation}
Z'=Z+\tau M^{-1}\V+O(M^{-2}),\qquad
U(Z')=U(Z)-\tau M^{-1}\tilde\chi(U)\,U\,(1-cU)+O(M^{-2}).
\label{eq:euler}
\end{equation}
By the first formula and \eqref{eq:fieldprop},
$1+|Z'|\le(1+(L_0+1)M^{-1})(1+|Z|)$ for large $M$. Let $k_*=m_0M$. Starting
from $Z^{(0)}=q(x)$ and iterating $\mathcal{E}_1$, the first $k_*$ iterates
$Z^{(k)}$, and the intermediate points with $0\le\tau\le1$, remain in $L$,
by the choice of $R_2$, which was made before that of $M$. Let $P_1$ be the
concatenation of the $k_*$ homotopies $\mathcal{E}_\tau$, reparametrised to
$[0,1]$. It is continuous and semialgebraic, and (a) holds.

If $\tilde\chi(U(Z))=0$, then $\mathcal{E}_\tau(Z)=Z$. If
$\tilde\chi(U(Z))\ne0$, then $U(Z)\in A_0'$, and for large $M$ the point
$U(Z')$ lies in a fixed compact neighbourhood of $A_0'$ on which
$|1-cs|\ge\frac12$ and $\varphi_c$ is holomorphic. By \eqref{eq:euler} and
Taylor's formula for $\varphi_c$,
\begin{equation}
\sigma(Z')=\bigl(1-\tau M^{-1}\chi(\sigma(Z))\bigr)\,\sigma(Z)+O(M^{-2})
\label{eq:planar}
\end{equation}
uniformly in $\tau\in[0,1]$ and in the points $Z\in L$ with $cU(Z)\ne1$; if $\tilde\chi(U(Z))=0$, then the
error is zero. Now $|cU(Z^{(0)})|\le\frac14$, and each step either leaves $Z$ fixed or leads to a point with
$|1-cU|\ge\frac12$. By induction $cU(Z^{(k)})\ne1$ and $\sigma_k=\sigma(Z^{(k)})$ is defined for all $k\le k_*$, and
\begin{equation}
\sigma_{k+1}=\bigl(1-M^{-1}\chi(\sigma_k)\bigr)\sigma_k+e_k,\qquad
|e_k|\le\eta,\qquad k_*\eta=O(M^{-1}),
\end{equation}
where $\eta$ is a bound for the error in \eqref{eq:planar} for all $\tau$.
Take $M$ so large that $k_*\eta\le\min(\delta'/4,1,\eps_1\delta'/6)$. Then
$|\sigma_k|\le2R_1+1$ for all $k$, and the same bound holds at the
intermediate points. Since $|c\sigma|\le\frac12$ there, this gives
$|U|\le2|\sigma|\le4R_1+2$, which is (c). This is now exactly the
situation of the planar argument in \citet[proof of Proposition~9.1]{Rudge2026},
with $(\sigma_k,M,2R_1,\delta')$ in place of $(s_k,\nu,R_1,\delta)$. It
shows that if $\sigma_{k_*}\in\cone(\gamma_1,\gamma_2)$, then
$|\sigma_{k_*}|<\delta'$. In brief: if $|\sigma_{k_*}|\ge\delta'$, then
$\frac34\delta'\le|\sigma_k|\le2R_1+1$ for all $k$; a step changes
$\sigma_k/|\sigma_k|$ by at most $6\eta/\delta'$, so
$\dist(\sigma_k/|\sigma_k|,\Gamma)\le\eps_1$ and $\chi(\sigma_k)=1$ for all
$k$; hence $|\sigma_{k_*}|\le(1-M^{-1})^{k_*}2R_1+k_*\eta<\delta'/2$, a
contradiction. Finally $U(P_1(1,x))\in\Bc_c(\gamma_1,\gamma_2)$ means that
$\sigma_{k_*}\in\cone(\gamma_1,\gamma_2)$, and then
$|U(P_1(1,x))|\le2|\sigma_{k_*}|<\delta$. This is (b).
\end{proof}

\subsection{The contraction}

After the push the values of $U$ in $V$ have modulus less than $\delta$, but following the vector field further would never bring them to
$0$. The last step uses a different idea. One compactifies the graph of $U$ and triangulates the compact set. Near the part where the value of $U$ is $0$, the
points can be moved towards this part along straight lines in the simplices. If the triangulation is compatible with $V$
and the flats, then no point enters $V$ or leaves a flat during the motion. The end points of the motion may lie at infinity and need not belong to $Y$, and so the time $t=1$
has to be left out.

\begin{proposition}
\label{prop:contract}
Let $V\subseteq\C$ be semialgebraic. There are $\delta>0$ and a continuous
semialgebraic map $\Xi\colon[0,1)\times Y\to Y$ such that for all
$t\in[0,1)$ and $Z\in Y$:
\begin{itemize}
\item[(C1)] $\Xi(0,Z)=Z$;
\item[(C2)] $\Xi(t,\cdot)$ maps each flat into itself;
\item[(C3)] if $U(\Xi(t,Z))\in V$, then $U(Z)\in V$;
\item[(C4)] $|U(\Xi(t,Z))|\le\max(|U(Z)|,1)$;
\item[(C5)] $\sup\{|U(\Xi(t,Z))|:|U(Z)|<\delta\}\to0$ as $t\to1$,
where the supremum of the empty set is $0$.
\end{itemize}
\end{proposition}

\begin{proof}
This is \citet[Proposition~10.1]{Rudge2026} with $\C^n$, $f$ and a cone replaced
by $Y$, $U$ and $V$. The proof is the same, and I repeat it. As in the proof of \autoref{prop:E} let
$\beta(s)=s/\sqrt{1+|s|^2}$. Let
$\iota(Z)=(Z/\sqrt{1+|Z|^2},\beta(U(Z)))$ for $Z\in Y$, let $\mathcal{G}$ be
the closure of $\iota(Y)$ in $\C^N\times\C$, a compact semialgebraic set,
and let $\mathrm{pr}\colon\mathcal{G}\to\C$ be the last coordinate. Since
$Y$ is closed in $\C^N$, $\iota(Y)$ is the set of points of $\mathcal{G}$
whose first component has norm less than $1$, and $\iota$ is a
homeomorphism of $Y$ onto it. Apply (Q3) to $\mathcal{G}$ and its subsets
\begin{equation}
\mathrm{pr}^{-1}(0),\qquad\iota(Y),\qquad\iota(\{z_j=e\})\quad(1\le j\le n,\
e\in\{0,1\}),\qquad\mathrm{pr}^{-1}(\beta(V)).
\label{eq:family}
\end{equation}
This gives a complex $\mathcal{T}$ and a semialgebraic homeomorphism
$\varkappa\colon|\mathcal{T}|\to\mathcal{G}$. Let
$\tilde{\mathcal Z}=\varkappa^{-1}(\mathrm{pr}^{-1}(0))$, the realisation of
a subcomplex, and $\widetilde{\mathrm{pr}}=\mathrm{pr}\circ\varkappa$. After
a barycentric subdivision one may assume that a simplex of $\mathcal{T}$
whose vertices all lie in $\tilde{\mathcal Z}$ is contained in
$\tilde{\mathcal Z}$. For $\vartheta\in|\mathcal{T}|$ with barycentric
coordinates $\lambda_v(\vartheta)$ let
$\lambda_{\mathcal Z}(\vartheta)=\sum_{v\in\tilde{\mathcal Z}}\lambda_v(\vartheta)$, and on
the open set $\mathcal{U}=\{\lambda_{\mathcal Z}>0\}$ let
\begin{equation}
r(\vartheta)=\frac1{\lambda_{\mathcal Z}(\vartheta)}\sum_{v\in\tilde{\mathcal Z}}
\lambda_v(\vartheta)\,v,\qquad
h(t,\vartheta)=(1-t)\vartheta+t r(\vartheta)\quad(0\le t\le1).
\end{equation}
Then $r(\vartheta)\in\tilde{\mathcal Z}$, $h$ is continuous and semialgebraic,
$h(t,\vartheta)=\vartheta$ for $\vartheta\in\tilde{\mathcal Z}$, and
$|h(t,\vartheta)-r(\vartheta)|\le(1-t)\operatorname{diam}|\mathcal{T}|$. For
$t<1$ the point $h(t,\vartheta)$ lies in the same open simplex as
$\vartheta$. Hence its image under $\varkappa$ lies in a given set of the family
\eqref{eq:family} if and only if that of $\vartheta$ does.

Let $\mathcal{W}$ be the set of $\vartheta\in\mathcal{U}$ with
$|\widetilde{\mathrm{pr}}(h(t,\vartheta))|<\frac12$ for all
$t\in[0,1]$. It is open and contains $\tilde{\mathcal Z}$, so
$|\widetilde{\mathrm{pr}}|$ has a positive lower bound $m_*$ on the compact
set $|\mathcal{T}|\setminus\mathcal{W}$; put $m_*=1$ if this set is empty.
Choose a rational $\delta_1$ with $0<2\delta_1<m_*$, and let
$\mathfrak{b}(Z)=\min(1,\max(0,2-|\beta(U(Z))|/\delta_1))$. With
$\tilde\iota=\varkappa^{-1}\circ\iota$ define, for $0\le t<1$,
\begin{equation}
\Xi(t,Z)=
\begin{cases}
\tilde\iota^{-1}\bigl(h(t\,\mathfrak{b}(Z),\tilde\iota(Z))\bigr)&
\text{if }|\beta(U(Z))|\le2\delta_1,\\
Z&\text{if }|\beta(U(Z))|\ge2\delta_1 .
\end{cases}
\end{equation}
In the first case $\tilde\iota(Z)\in\mathcal{W}$, and
$h(t\mathfrak{b}(Z),\tilde\iota(Z))$ lies in
$\varkappa^{-1}(\iota(Y))$ because $\tilde\iota(Z)$ does and
$t\mathfrak{b}(Z)<1$. The two cases agree where both apply, and both
are defined on closed semialgebraic sets. So $\Xi$ is well defined,
continuous and semialgebraic. (C1) is clear. (C2) and (C3) follow from the
invariance of the sets \eqref{eq:family}, since $\beta$ is injective. In the
first case $|\beta(U(\Xi(t,Z)))|<\frac12$ by the definition of
$\mathcal{W}$, so $|U(\Xi(t,Z))|<1$; this gives (C4). For (C5) take
$\delta=\delta_1$. If $|U(Z)|<\delta_1$, then $\mathfrak{b}(Z)=1$ and
$\Xi(t,Z)=\tilde\iota^{-1}(h(t,\tilde\iota(Z)))$. Since
$\widetilde{\mathrm{pr}}(r(\vartheta))=0$, the modulus of continuity of
$\widetilde{\mathrm{pr}}$ on $|\mathcal{T}|$ gives
$\sup_{\vartheta\in\mathcal{U}}|\widetilde{\mathrm{pr}}(h(t,\vartheta))|\to0$
as $t\to1$, and $|U|\le2|\beta(U)|$ where $|\beta(U)|<\frac12$. If
$\tilde{\mathcal Z}$ is empty, then $|\beta(U)|\ge m_*>\delta_1$ on $Y$, no
point $Z$ has $|U(Z)|<\delta_1$, and (C5) is an empty statement.
\end{proof}

\subsection{Proof of \autoref{thm:thimble}}

Let $a=0$ and $V=\Bc_c(\gamma_1,\gamma_2)$. Take $\delta$ and $\Xi$ from
\autoref{prop:contract}, then $P_1$ from \autoref{prop:push} for this
$\delta$, and define $P\colon[0,2)\times[0,1]^n\to Y$ by $P(t,x)=P_1(t,x)$
for $t\le1$ and $P(t,x)=\Xi(t-1,P_1(1,x))$ for $t\ge1$. This map is
continuous and semialgebraic, $P(0,x)=q(x)$, it sends
$[0,2)\times\{x_j=e\}$ into the flat $\{z_j=e\}$, and $|U\circ P|\le4R_1+2$ by
\autoref{prop:push}(c) and (C4). For every compact $C\subset V$ there is
$T_C<2$ with
\begin{equation}
U(P(t,x))\notin C\qquad(T_C\le t<2,\ x\in[0,1]^n).
\label{eq:escape}
\end{equation}
Indeed let $r=\dist(0,C)>0$, and by (C5) let $t$ be so close to $2$ that
$|U(\Xi(t-1,Z))|<r$ whenever $|U(Z)|<\delta$. If $U(P(t,x))\in C\subset V$,
then $U(P_1(1,x))\in V$ by (C3), so $|U(P_1(1,x))|<\delta$ by
\autoref{prop:push}(b), and $|U(P(t,x))|<r$, a contradiction.

On the interior of $[0,2)\times[0,1]^n$ define
\begin{equation}
F=U\circ P,\qquad
g=-B(P)\,\det\frac{\partial\bigl(\overline{U\circ P},\,z_1\circ P,\dots,
z_n\circ P\bigr)}{\partial(t,x_1,\dots,x_n)}
\end{equation}
where $P$ is differentiable, and let $F=g=0$ elsewhere in $\R^{n+1}$. These
functions are semialgebraic, and $|F|\le4R_1+2$, so (T3) holds with the value of $R_F$
in the statement, for which $|c|R_F<1$. Let $X\in C_c^\infty(V)$ have support in the compact set
$C\subset V$, and let $T\in(T_C,2)$ be rational. Apply (Q7), after
rescaling $[0,T]$ to $[0,1]$, to the map
$\Upsilon=(U\circ P,P)\colon[0,T]\times[0,1]^n\to\C\times\C^N$ and to the
form $\eta=X(z_0)\,B(Z)\,\dd z_1\wedge\dots\wedge\dd z_n$, where $z_0$ is the
coordinate of the first factor. Where $\Upsilon$ is differentiable, its
derivative takes values in the tangent space of the graph of $U$ over $Y$,
a complex vector space of dimension $n$, on which every form of type
$(n+1,0)$ vanishes. So the only part of $\dd\eta$ that contributes is
$\dbar X(z_0)\,B\,\dd\bar z_0\wedge\dd z_1\wedge\dots\wedge\dd z_n$, whose
pull-back is $-\dbar X(F)\,g\,\dd t\wedge\dd x$. The facets $x_j=e$ contribute
nothing, because $z_j\circ P$ is constant there. The facet $t=T$
contributes nothing by \eqref{eq:escape}. On the facet $t=0$ the pull-back
of $\eta$ is $X(u)\,b\,\dd x$, and this facet enters with the sign $-1$. So
$-\int\dbar X(F)\,g=-\int X(u)\,b\,\dd x$, which is (T2). By (Q7) the
determinant is integrable on $[0,T]\times[0,1]^n$, where $B(P)$ is bounded;
with \eqref{eq:escape} this gives (T1). \qed

\section{Continuation and the arithmetic of the coefficients}
\label{sec:arith}

This section contains the arithmetic part of the proof. The thimble current is used in two ways. At the
vertex of a sector it gives information on the coefficients of a principal part, which proves \autoref{thm:rational} and with it the mass theorem. At a point which is
common to two sectors it gives information on the difference of two continuations, which proves \autoref{thm:alg}.

Throughout this section $\nu$ is the value distribution of a semialgebraic
pair, and $E$ and $\rho_\nu$ are as in \autoref{thm:thimble}. A set
$V=a+\Bc_c(\gamma_1,\gamma_2)$ as in that theorem, satisfying
\eqref{eq:avoid}, is called \emph{admissible}; for $c=0$ I speak of an
admissible sector. Every $s_0\in\C\setminus E$ lies in an admissible sector.
Indeed, choose $\theta\in\pi\Q$ such that the line $s_0+\R\e^{\ii\theta}$ does
not meet $E$, and let $\eps>0$. First let $\gamma_1<\theta<\gamma_2$ in $\pi\Q$ be close
enough to $\theta$, and then let $a\in\kk(\ii)$ be close enough to
$s_0-\eps\e^{\ii\theta}$, depending on $\gamma_1$ and $\gamma_2$. Then $s_0\in a+\cone(\gamma_1,\gamma_2)$ and the closed
sector does not meet the finite set $E$. Similarly, for every $a\in\kk(\ii)$ there are admissible
sectors with vertex $a$: choose $\theta$ such that the open ray
$a+\R_{>0}\e^{\ii\theta}$ does not meet $E$.

\subsection{Continuation into an admissible set}

\begin{proposition}
\label{prop:cont}
Let $V=a+\Bc_c(\gamma_1,\gamma_2)$ be admissible, with a thimble current
$(F,g)$ as in \autoref{thm:thimble}. The set
$V_\infty=\{s\in V:|s-a|>R_F\}$ is open, non-empty and contained in
$\{|s|>\rho_\nu\}$. There is a unique holomorphic function $H_V$ on $V$
with $H_V=H$ on $V_\infty$, and
\begin{equation}
\int_V\psi\,(H_V-\Phi)\,\dA=\pi\int_{\R^N}\psi(F)\,g\,\dd\xi
\label{eq:sector}
\end{equation}
for every bounded Borel function $\psi$ on $\C$ which vanishes outside a
compact subset of $V$.
\end{proposition}

\begin{proof}
If $c\ne0$, the points of $V$ near the tip $a+1/c$ have $|s-a|>R_F$, since
$|c|R_F<1$. So $V_\infty\ne\emptyset$. On $V_\infty$ one has
$|s|>R_F-|a|>\rho_\nu$.

For $X\in C_c^\infty(V)$ let
$\mathcal{L}(X)=\int X\,\Phi\,\dA+\pi\int X(F)\,g\,\dd\xi$. By (T1) and the local
integrability of $\Phi$ this is a distribution of order $0$ on $V$. By
\eqref{eq:dbarPhi} and (T2),
$\mathcal{L}(\dbar X)=-\pi\int X\,\dd\nu+\pi\int X\,\dd\nu=0$. A distribution
annihilated by $\dbar$ is a holomorphic function
\citep[Theorem~4.4.1, applied to the Cauchy--Riemann operator]{Hormander1990ALPDO}. So there is a holomorphic $H_V$ on $V$ with
$\mathcal{L}(X)=\int XH_V\,\dA$. This is \eqref{eq:sector} for smooth $\psi$.
Both sides of \eqref{eq:sector} are integrals of $\psi$ against complex
Radon measures on $V$, so the identity extends to the functions $\psi$
of the statement. If $\psi$ is supported in $V_\infty$, the right-hand
side vanishes by (T3). So $H_V=\Phi=H$ almost everywhere on $V_\infty$,
hence everywhere. Uniqueness holds because $V$ is connected.
\end{proof}

\begin{corollary}
\label{cor:nopole}
Let $\Omega\subseteq\C$ be open with $\{|s|>\rho_\nu\}\subseteq\Omega$, and
let $\tilde H$ be a holomorphic function on $\Omega$ with $\tilde H=H$ for
$|s|>\rho_\nu$. Let $V$ be admissible with $V\cap\Omega$ connected. Then
$\tilde H=H_V$ on $V\cap\Omega$. In particular, if $H$ is the expansion of
a rational function $R$, then $R$ has no poles in $V$ and $R=H_V$ on $V$,
and the poles of $R$ lie in $E$.
\end{corollary}

\begin{proof}
The first statement follows from the identity theorem, since
$V_\infty\subseteq V\cap\Omega$. For rational $R$ take for $\Omega$ the
complement of the poles. Then $R=H_V$ on $V\cap\Omega$, so $R$ is bounded
near every point of $V$ and has no pole there. Every point outside $E$ lies
in an admissible sector.
\end{proof}

\subsection{Coefficients at the vertex}

The idea is the following. Let $a=0$ and suppose that $H_V(s)=c_1/s$. Take $\psi(s)=|s|^{w-1}$ in \eqref{eq:sector}, on a smaller sector $S$ of radius $1$, where $w$ is a large real parameter; this
is allowed after a passage to the limit. In polar coordinates the term $c_1/s$ gives a non-zero algebraic constant times
$c_1\int_0^1\varrho^{w-1}\,\dd\varrho=c_1/w$. The atom of $\nu$ at $0$ contributes in the same way, with the opposite sign,
and the rest of $\Phi$ gives no pole at $w=0$, by \autoref{lem:bulk}. So $c_1-\nu(\{0\})$ is visible, up to a non-zero algebraic factor, as the residue at $w=0$ of the continuation in $w$. On the right-hand side of \eqref{eq:sector} one obtains $\pi$ times an integral of the type treated in (Q6), and
\autoref{lem:laurent} says that its residue lies in $\Per_\kk$. For the other coefficients $c_k$ one multiplies in addition by $s^{k-1}$.

\begin{proposition}
\label{prop:coeff}
Let $V=a+\cone(\gamma_1,\gamma_2)$ be an admissible sector. Suppose that
for some $r>0$ and $K\ge0$
\begin{equation}
H_V(s)=\sum_{k=1}^K\frac{c_k}{(s-a)^k}+R_0(s)\qquad(s\in V,\ |s-a|<r)
\end{equation}
with $c_k\in\C$ and a bounded function $R_0$, and put $c_k=0$ for $k>K$. Then
$c_1-\nu(\{a\})\in\pi\Per_\kk$ and $c_k\in\pi\Per_\kk$ for $k\ge2$.
\end{proposition}

\begin{proof}
Replacing $f$ by $f-a$ one may assume $a=0$; this replaces $E$ and the
thimble current by their translates. One may also assume that $r\le1$ is
rational. Fix an integer $j\ge0$, and write
$\nu_0=\nu(\{0\})$. Choose $\gamma_1<\theta_1<\theta_2<\gamma_2$ in $\pi\Q$
and let
\begin{equation}
S=\{\varrho\,\e^{\ii\theta}:0<\varrho<r,\ \theta_1<\theta<\theta_2\},\qquad
\Sigma=F^{-1}(S).
\end{equation}

\emph{The weighted identity.} For every $r'>0$ the set
$\{s\in\overline S:|s|\ge r'\}$ is a compact subset of $V$, so by (T1) and
(Q5), applied to $F/r$, there is $w_0>0$ such that $|F|^{w_0-1}g$ is
integrable on $\Sigma$. I claim that for all real $w\ge w_1=\max(w_0,K+1)$
\begin{equation}
\int_S|s|^{w-1}s^{j}\,(H_V-\Phi)\,\dA=\pi I(w),\qquad
I(w)=\int_\Sigma|F|^{w-1}F^{j}g\,\dd\xi ,
\label{eq:mellin}
\end{equation}
with absolutely convergent integrals. To see this, apply \eqref{eq:sector}
to $\psi=\mathbf{1}_{C_i}|s|^{w-1}s^j$ for an increasing sequence of
compact sets $C_i$ with union $S$, and let $i\to\infty$. On the left the
integrand is dominated by $|s|^{w-1}(|H_V|+|\Phi|)$, which is integrable on
$S$ because $H_V=O(|s|^{-K})$ there and $\Phi$ is locally integrable. On the
right it is dominated by $|F|^{w_0-1}|g|$ on $\Sigma$.

\emph{The left-hand side.} Write $\Phi=\nu_0/s+\Phi'_0$ as in
\autoref{lem:bulk}, and let $e_m=\int_{\theta_1}^{\theta_2}\e^{\ii
m\theta}\,\dd\theta$. In polar coordinates
\begin{equation}
\int_S|s|^{w-1}s^{j-k}\,\dA=\frac{e_{j-k}\,r^{w+j+1-k}}{w+j+1-k}.
\end{equation}
Hence, for $w\ge w_1$, the left-hand side of \eqref{eq:mellin} is
\begin{equation}
\mathcal{M}(w)=\sum_{k=1}^K\frac{c_k\,e_{j-k}\,r^{w+j+1-k}}{w+j+1-k}
-\frac{\nu_0\,e_{j-1}\,r^{w+j}}{w+j}
+\int_S|s|^{w-1}s^j\,(R_0-\Phi_0')\,\dA .
\end{equation}
By \autoref{lem:bulk} and the boundedness of $R_0$, the last integral
converges for $\Re w>0$, is holomorphic there, and is bounded for
$w\in(0,1]$. So $\mathcal{M}$ is a meromorphic function on $\Re w>0$, and
the only terms which can be unbounded as $w\to0^+$ are the term with
$k=j+1$ and, if $j=0$, the term with $\nu_0$. Therefore
\begin{equation}
\lim_{w\to0^+}w\,\mathcal{M}(w)=e_{-1}\,(c_{j+1}-\delta_{j,0}\,\nu_0),\qquad
e_{-1}=\ii\,(\e^{-\ii\theta_2}-\e^{-\ii\theta_1}),
\label{eq:limit}
\end{equation}
and $e_{-1}$ is a non-zero algebraic number.

\emph{The right-hand side.} Let $\mathfrak{r}=|F|$ and
$\tilde g=F^jg/|F|$ on $\Sigma$, and $\mathfrak{r}=\tilde g=0$ elsewhere.
These functions are semialgebraic, $\mathfrak{r}\le r$, and
$\mathfrak{r}^{w_0}\tilde g$ is integrable. Since
$\mathcal{M}/\pi=I$ on $[w_1,\infty)$, \autoref{lem:laurent} and
\eqref{eq:limit} give $e_{-1}(c_{j+1}-\delta_{j,0}\nu_0)/\pi\in\Per_\kk$. As
$\Per_\kk$ is a $\kk(\ii)$-algebra, $c_{j+1}-\delta_{j,0}\nu_0\in\pi\Per_\kk$.
\end{proof}

\begin{proof}[Proof of \autoref{thm:rational}]
The poles of $R$ lie in $E\subset\kk(\ii)$ by \autoref{cor:nopole}. Let
$a\in\kk(\ii)$ and let $V$ be an admissible sector with vertex $a$. By
\autoref{cor:nopole}, $H_V=R$ on $V$. Near $a$ the function $R$ is the sum
of its principal part $\sum_kc_{a,k}(s-a)^{-k}$ and a bounded function. So
\autoref{prop:coeff} applies and gives \eqref{eq:principal}.
\end{proof}

\begin{proof}[Proof of \autoref{thm:mass}]
If $M_m=0$ for $m>J$, then $H(s)=\sum_{j=0}^JM_js^{-j-1}$ is rational with
no pole outside $0$. \autoref{thm:rational} with $a=0$ gives
$M_0-\mu(\{f=0\})\in\pi\Per_\kk$ and $M_j\in\pi\Per_\kk$ for $j\ge1$, and
$M_0-\mu(\{f=0\})=\mu(\{f\ne0\})$. For $a\in\kk(\ii)\setminus\{0\}$ it gives
$\mu(\{f=a\})\in\pi\Per_\kk$, and for $a\notin\kk(\ii)$ one has $\mu(\{f=a\})=0$ by
\autoref{lem:cubes}.
\end{proof}

\begin{proof}[Proof of \autoref{cor:alg}]
Here $\kk=\Ralg$. If $\mu(\{f\ne0\})=\alpha\in\Qbar\setminus\{0\}$ and all but
finitely many moments vanished, then $\alpha\in\pi\Per$, contrary to
\eqref{eq:Qbarpi}. For the
second statement take $g=\mathbf{1}_A$, and $f=0$ off $A$.
\end{proof}

\begin{proof}[Proof of \autoref{prop:sharp}]
Let $c=\pi c'$ with $c'\in\Per_\kk$. By (Q1) there are $d\ge1$ and an integrable
semialgebraic function $h\colon\R^d\to\C$, a combination of four indicator
functions, with $c'=\int_{\R^d}h\,\dd y$. On $\R^2\times\R^d$ take the density
$\mathbf{1}_{\{x_1^2+x_2^2<1\}}\,h(y)$ and the function
$f(x,y)=x_1+\ii x_2$. By rotation invariance $\int f^m\,\dd\mu=0$ for
$m\ge1$. The total mass is $\pi c'$, and $\{f=0\}$ is a null set. If
$1/\pi\in\Per_\kk$, this construction with $c=1$ gives a pair with vanishing
moments and $\mu(\{f\ne0\})=1$. Conversely such a pair gives $1\in\pi\Per_\kk$
by \autoref{thm:mass}.
\end{proof}

\subsection{The difference of two continuations at a point of \texorpdfstring{$\kk(\ii)$}{K(i)}}

If $H$ is algebraic and not rational, then it is multivalued, and its continuations into two sectors may be different at a common
point. The next lemma says that at a point of $\kk(\ii)$ the difference lies in $\pi\Per_\kk$. The proof is similar to that of
\autoref{prop:coeff}, with a sector at the common point.

\begin{lemma}
\label{lem:jump}
Let $V$ and $V'$ be admissible sets and let $s_*\in V\cap V'\cap\kk(\ii)$.
Then $H_V(s_*)-H_{V'}(s_*)\in\pi\Per_\kk$.
\end{lemma}

\begin{proof}
Let $(F,g)$ and $(F',g')$ be the thimble currents. As after
\autoref{thm:thimble}, I extend them to a common dimension and add one
more variable, called $\xi_1$, multiplying $g$ by the indicator function of
$\{-1\le\xi_1<0\}$ and $g'$ by that of $\{0<\xi_1\le1\}$. So one may assume
that both are defined on the same $\R^N$, that $g=0$ on $\{\xi_1\ge0\}$ and
that $g'=0$ on $\{\xi_1\le0\}$. Choose a rational $r>0$ such that the closed disc of radius
$2r$ about $s_*$ lies in $V\cap V'$, and let
$S=\{s_*+\varrho\e^{\ii\theta}:0<\varrho<r,\ 0<\theta<\pi/2\}$. For real
$w\ge2$ the function
$\psi_w=\mathbf{1}_S\,|s-s_*|^{w-1}(s-s_*)^{-1}$ is bounded and vanishes
outside a compact subset of $V\cap V'$. Subtracting the identities
\eqref{eq:sector} for $V$ and $V'$ gives
\begin{equation}
\int_S\frac{|s-s_*|^{w-1}}{s-s_*}\,(H_V-H_{V'})\,\dA
=\pi\Bigl(\int_{F^{-1}(S)}\frac{|F-s_*|^{w-1}}{F-s_*}\,g\,\dd\xi
-\int_{F'^{-1}(S)}\frac{|F'-s_*|^{w-1}}{F'-s_*}\,g'\,\dd\xi\Bigr).
\label{eq:jump}
\end{equation}
The function $\Delta=H_V-H_{V'}$ is holomorphic on the disc of radius $2r$
about $s_*$, so $\Delta(s)=\Delta(s_*)+(s-s_*)\Delta_1(s)$ with $\Delta_1$
bounded on $S$. Hence the left-hand side of \eqref{eq:jump} equals
\begin{equation}
\mathcal{M}(w)=\frac{-\ii(1+\ii)\,r^w}{w}\,\Delta(s_*)
+\int_S|s-s_*|^{w-1}\Delta_1\,\dA ,
\end{equation}
which is meromorphic on $\Re w>-1$ with
$w\mathcal{M}(w)\to(1-\ii)\Delta(s_*)$ as $w\to0^+$. The right-hand side of
\eqref{eq:jump} is $\pi I(w)$ with $I(w)=\int_{\R^N}\mathfrak{r}^w\tilde g$
for the following data: on $F^{-1}(S)\cap\{\xi_1<0\}$ let
$\mathfrak{r}=|F-s_*|$ and $\tilde g=g\,|F-s_*|^{-1}(F-s_*)^{-1}$, on
$F'^{-1}(S)\cap\{\xi_1>0\}$ the same with $(F',-g')$, and
$\mathfrak{r}=\tilde g=0$ elsewhere. These functions are semialgebraic,
$\mathfrak{r}\le r$, and $\mathfrak{r}^2|\tilde g|$ is $|g|$ or $|g'|$, which
is integrable on $F^{-1}(S)$ and $F'^{-1}(S)$ by (T1). By \autoref{lem:laurent},
$(1-\ii)\Delta(s_*)/\pi\in\Per_\kk$.
\end{proof}

The proof of \autoref{thm:alg} is now short. If $H$ is algebraic with coefficients in $\kk(\ii)$, then all its continuations have values in
$\kk(\ii)$ at the points of $\kk(\ii)$. The difference of two such values lies both in $\kk(\ii)$ and in $\pi\Per_\kk$, so it is $0$. Hence $H$ is single-valued, and a
single-valued algebraic function is rational. The details are as follows.

\begin{proof}[Proof of \autoref{thm:alg}]
Since $\sum_mM_mt^m=sH(s)$ with $s=1/t$, the function $H$ is algebraic over
$\C(s)$. A polynomial relation $\sum_{\alpha,\beta}q_{\alpha\beta}
s^{-\alpha}H^\beta=0$ of given degrees is a system of linear equations for
the $q_{\alpha\beta}$ whose coefficients are polynomials in the $M_m$ and so
lie in $\kk(\ii)$. Since it has a non-zero complex solution, it has a non-zero
solution in $\kk(\ii)$. So there is $0\ne Q\in\kk(\ii)[s,T]$ with $Q(s,H(s))=0$
for large $|s|$, and after division by the common factors in $\kk(\ii)[s]$ of
its coefficients, $Q(s_*,T)\ne0$ for every $s_*\in\C$.

Let $V$ be an admissible sector. By the identity theorem
$Q(s,H_V(s))=0$ on $V$. So $H_V(s_*)\in\kk(\ii)$ for $s_*\in V\cap\kk(\ii)$. If
$V'$ is another admissible sector and $s_*\in V\cap V'\cap\kk(\ii)$, then
$H_V(s_*)-H_{V'}(s_*)\in\kk(\ii)\cap\pi\Per_\kk=\{0\}$ by \autoref{lem:jump} and
\eqref{eq:kpi}. Since $\kk(\ii)$ is dense in $\C$, $H_V=H_{V'}$ on
$V\cap V'$. The admissible sectors cover $\C\setminus E$. So the functions
$H_V$ are the restrictions of one holomorphic function $\tilde H$ on
$\C\setminus E$. It coincides with $H$ on some $V_\infty$, hence on the
connected set $\{|s|>\rho_\nu\}\setminus E$, and it satisfies
$Q(s,\tilde H(s))=0$. A root of a polynomial is bounded in terms of the
quotients of its coefficients by the leading one, so $\tilde H$ is
$O(|s-e|^{-M})$ near each $e\in E$, for some $M$. Thus $\tilde H$ is
meromorphic on $\C$ and holomorphic at $\infty$, where it vanishes. So $H$
is the expansion of a rational function $R$.

A rational function whose Laurent coefficients at $\infty$ lie in $\kk(\ii)$
belongs to $\kk(\ii)(s)$. So the coefficients $c_{a,k}$ of
\autoref{thm:rational} lie in $\kk(\ii)$. For $k\ge2$ they lie in
$\kk(\ii)\cap\pi\Per_\kk=\{0\}$. Since $R$ vanishes at $\infty$, it is the sum of
its principal parts, $R=\sum_ac_a/(s-a)$ with $c_a=c_{a,1}$ for
$a\in\kk(\ii)$. Here $c_a=0$ unless $a$ is a pole of $R$, and
$c_a-\mu(\{f=a\})\in\pi\Per_\kk$ for every $a\in\kk(\ii)$ by
\autoref{thm:rational}. Expanding at $\infty$ gives
$M_m=\sum_ac_aa^m$.
\end{proof}

\begin{proof}[Proof of \autoref{cor:catalan}]
(i) If $(s_m)$ is the moment sequence of a semialgebraic pair over $\Ralg$, it has the stated form by
\autoref{thm:alg} and \eqref{eq:pi}. Conversely, a finite sum
$\sum_\alpha c_\alpha\alpha^m$ is the moment sequence of the pair with the atoms
$f_\alpha=\alpha$, $g_\alpha=c_\alpha$ on $\R^0$. The generating functions $(1-\sqrt{1-4t})/(2t)$ and $(1-4t)^{-1/2}$ of
the two examples are algebraic and not rational.

(ii) Extend $\varphi$ by $0$ to $\R^N$, and take the indicator function of
$[0,1]^N$ as density. This is a semialgebraic pair over $\Ralg$, and its value distribution
is the law $\nu$ of $X$, a probability measure with compact support in $\R$.
By \autoref{thm:alg}, $\int s^m\,\dd\nu=\sum_ac_aa^m$ for $m\ge0$, a finite
sum. So the Cauchy transform of $\nu$ and the rational function
$R=\sum_ac_a/(s-a)$ agree for large $|s|$, and hence on the connected set
$\C\setminus\supp\nu$, apart from the poles of $R$. The Cauchy transform has
no poles there, so the $a$ with $c_a\ne0$ lie in $\supp\nu\subset\R$. Then
$\nu$ and $\sum_ac_a\delta_a$ are complex measures with compact support in $\R$
and with the same moments, and by the theorem of Weierstrass they are equal.
\end{proof}

In the remark on simulation after \autoref{cor:catalan} it is essential that the
number of steps is bounded. If only the number of uniform variables is bounded, an
unbounded search is possible. For instance, one can approximate the semicircle density from below by an increasing sequence of
rational step functions, computed one after the other. This expresses the density as a countable sum of positive rational multiples of indicator functions of
intervals. A single uniform variable then selects one of these terms, with a probability equal to its integral, and a point in the corresponding
interval. The search ends with probability $1$, but there is no bound for the number of steps.

\begin{remark}
In \autoref{thm:alg} the numbers $c_a$ and $\mu(\{f=a\})$ may differ. Add
to Lebesgue measure on the unit disc with $f=x_1+\ii x_2$ a piece of mass
$1-\pi$ on which $f=0$, namely an atom of mass $1$ and the unit disc with density $-1$. The moments are $1,0,0,\dots$, and $c_0=1$. If the
moments are not required to be algebraic, the conclusion of
\autoref{thm:alg} fails: for $f=x$ on $[0,4]$ with the density
$\sqrt{(4-x)/x}$ the moments are $2\pi$ times the Catalan numbers.
\end{remark}

\section{Growth of the moments}
\label{sec:growth}

The number $\rho$ is the least $r\ge0$ such that $H$ extends to a holomorphic function on $|s|>r$. If $\rho=0$, then $H$ is holomorphic on $\C\setminus\{0\}$, and the
moments vanish eventually if and only if $H$ has at most a pole at $0$. To exclude an essential singularity one needs a bound for $H$ near $0$. The formula \eqref{eq:sector} gives such a bound, in the mean, on every admissible set with vertex $0$. These sets
have to cover all directions at $0$. But a straight sector with vertex $0$ which contains a point of $E$ is not admissible, and so the directions of
these points are not covered by straight sectors. This is why bent
sectors are used: by a small bend one can avoid the finitely many points of $E$.

\begin{proof}[Proof of \autoref{thm:growth}]
Let $E$ be the finite set of \autoref{thm:thimble}. Suppose first that
$\rho=0$. Then the series \eqref{eq:H} converges for all $s\ne0$ and
defines a holomorphic function $\tilde H$ on $\C\setminus\{0\}$. I show
that $0$ is not an essential singularity.

\emph{Step 1: bent sectors at $0$ in every direction.} Let $\theta\in\R$.
I claim that there are $c\in\kk(\ii)$ with $4|c|(\rho_\nu+1)<1$ and
$\gamma_1,\gamma_2\in\pi\Q$ with $\gamma_1<\theta<\gamma_2$ and
$\cB_c(\gamma_1,\gamma_2)\cap E=\emptyset$. In the coordinate $\zeta=1/s$
the condition is that the closed sector with vertex $c$ and directions in
$[-\gamma_2,-\gamma_1]$ does not meet the finite set
$E^{-1}=\{1/e:e\in E\setminus\{0\}\}$. Choose $c\in\Q(\ii)$, as small as
required, outside $E^{-1}$ and outside the finitely many lines
$\zeta_0+\R\e^{-\ii\theta}$ with $\zeta_0\in E^{-1}$. Then the closed ray from
$c$ in the direction $\e^{-\ii\theta}$ does not meet $E^{-1}$, and the same
holds for a thin closed sector around it.

\emph{Step 2: an integral bound.} Let $c$, $\gamma_1$, $\gamma_2$ be as in
Step~1, let $V=\Bc_c(\gamma_1,\gamma_2)$, and let $(F,g)$ be a thimble
current on $V$. By \autoref{cor:nopole} with $\Omega=\C\setminus\{0\}$,
$H_V=\tilde H$ on $V$. Choose $\theta_1,\theta_2\in\pi\Q$ with $\gamma_1<\theta_1<\theta<\theta_2<\gamma_2$,
and let $S'=\varphi_c^{-1}(S(\theta_1,\theta_2))\subset V$. Let
$\tilde F=\varphi_c\circ F$ on $\{g\ne0\}$, where $|cF|<1$ by (T3), and
$\tilde F=0$ elsewhere. This is a semialgebraic function, and
$F^{-1}(S')\cap\{g\ne0\}=\tilde\Sigma\cap\{g\ne0\}$ with
$\tilde\Sigma=\tilde F^{-1}(S(\theta_1,\theta_2))$. For $r>0$ the set
$\{\xi\in\tilde\Sigma:|\tilde F(\xi)|\ge r,\ g(\xi)\ne0\}$ lies in
$F^{-1}(C)$ for the compact set
$C=\varphi_c^{-1}(\{\varrho\e^{\ii\vartheta}:r\le\varrho\le1,\ \theta_1\le\vartheta\le\theta_2\})
\subset V$. So by (T1) and (Q5) there is $w_0>0$ such that
$|\tilde F|^{w_0-1}g$ is integrable on $\tilde\Sigma$. On $S'$ one has
$|s|\le\frac43|\varphi_c(s)|$, because $|c\,\varphi_c(s)|\le\frac14$. Apply
\eqref{eq:sector} to
$\psi=\mathbf{1}_{C_i}|s|^{w}\,\overline{\tilde H}/|\tilde H|$, with the value $0$ where
$\tilde H=0$, for compact
sets $C_i$ increasing to $S'$ and an integer $w\ge w_0$, and let
$i\to\infty$; the last integral is finite because $|\tilde F|<1$ on $\tilde\Sigma$:
\begin{equation}
\int_{S'}|s|^w\,|\tilde H|\,\dA\le\int_{S'}|s|^w\,|\Phi|\,\dA
+\pi\bigl(\tfrac43\bigr)^w\int_{\tilde\Sigma}|\tilde F|^{w}\,|g|\,\dd\xi<\infty .
\label{eq:growthbound}
\end{equation}

\emph{Step 3: conclusion.} By \eqref{eq:bentnear}, which applies because
$|c|<\frac14$, the set $S'$ of Step~2
contains all $r\e^{\ii\theta'}$ with $0<r<r_0$ and $|\theta'-\theta|<\eps$,
for some $r_0,\eps>0$. By compactness of the circle finitely many such
sets cover a punctured disc $0<|s|<r_1$. The bound \eqref{eq:growthbound}
holds for every integer $w\ge w_0$, so one $w$ serves for all these sets, and
$\int_{0<|s|<r_1}|s^w\tilde H|\,\dA<\infty$. A function $G$ which is holomorphic
and integrable on a punctured disc has at most a simple pole at the centre,
as one sees by integrating the Cauchy estimates
$|a_{-k}|\,\varrho^{1-k}\le\frac1{2\pi}\int_0^{2\pi}|G(\varrho\e^{\ii\vartheta})|
\,\varrho\,\dd\vartheta$ for its Laurent coefficients over
$\varrho\in(0,r_1)$. So $\tilde H$ has at most a pole at $0$, the Laurent series
\eqref{eq:H} is finite, and $M_m=0$ for large $m$. The converse is clear.

Now suppose that $\rho>0$. Then $H$ extends to a holomorphic function on
$|s|>\rho$, and it has a singular point $s_0$ with $|s_0|=\rho$, by the formula
for the radius of convergence of a power series in $1/s$. Suppose that
$s_0\notin E$. As at the beginning of \autoref{sec:arith} there is an
admissible sector $V$ containing $s_0$, and its vertex can be chosen in the
disc $|s|<\rho$: take the direction $\theta$ there with
$\Re(\bar s_0\,\e^{\ii\theta})>0$, and $\eps$ small. Then $V\cap\{|s|>\rho\}$ is connected, because every ray
from the vertex leaves the disc exactly once. By \autoref{cor:nopole},
$H_V=H$ on this set, so $H$ extends holomorphically to a neighbourhood of
$s_0$, a contradiction. Hence $s_0\in E\subset\kk(\ii)$, and $\rho=|s_0|\in\kk$.
\end{proof}

\begin{example}
For $f=x_1x_2$ on $[0,1]^2$ the moments are $(m+1)^{-2}$, $\rho=1$, and
$H(s)=\sum_m(m+1)^{-2}s^{-m-1}$ is the dilogarithm of $1/s$. On the unit
disc with $f=x_1+\ii x_2$ one has $\rho=0$.
\end{example}

\section{Polynomials on polytopes}
\label{sec:poly}

In this section arbitrary complex coefficients are replaced by algebraic ones, for which the previous results and \eqref{eq:pi} can be applied. This is done by means of the following lemma.

\subsection{Specialisation}

\begin{lemma}
\label{lem:spec}
Let $\mathbb{F}\subseteq\C$ be an algebraically closed subfield, let
$(p_i)_{i\in I}$ be a family, possibly infinite, of polynomials in
$\mathbb{F}[c_1,\dots,c_M]$, and let $q\in\mathbb{F}[c_1,\dots,c_M]$. If there
is $c\in\C^M$ with $p_i(c)=0$ for all $i$ and $q(c)\ne0$, then there is such
a point in $\mathbb{F}^M$.
\end{lemma}

\begin{proof}
By Hilbert's basis theorem the ideal generated by the $p_i$ is generated by
finitely many of them, say $p_{i_1},\dots,p_{i_r}$. If these and $tq-1$ had
no common zero in $\mathbb{F}^{M+1}$, the Nullstellensatz would give an
identity $1=\sum_ja_jp_{i_j}+a_0(tq-1)$ in $\mathbb{F}[c,t]$, which is
contradicted by evaluation at $(c,1/q(c))$. A common zero in
$\mathbb{F}^{M+1}$ is a zero of all the $p_i$ at which $q\ne0$.
\end{proof}

\begin{proof}[Proof of \autoref{thm:poly}]
The moments of monomials over cubes are rational. So if the degrees of the
$f_i$ and $h_i$ are bounded by $d$, each $M_m$ is a polynomial with rational
coefficients in the vector $c$ of the coefficients of all the $f_i$ and
$h_i$, regarded as polynomials of degree at most $d$.

(i) Suppose that $M_m=0$ for $m\ge m_0$ and that $M_j\ne0$ for some $j\ge0$.
For each $i$ choose a non-zero coefficient of $f_i$. By \autoref{lem:spec},
applied to the polynomials $M_m$, $m\ge m_0$, and to the product $q$ of
$M_j$ and the chosen coefficients, one may assume that all the coefficients
are algebraic. Then the $f_i$ and $h_i$ on the cubes form a semialgebraic
pair over $\Ralg$, and \autoref{thm:mass} applies. If $j\ge1$ it gives $M_j\in\pi\Per$.
If $j=0$ it gives the same, because the zero set of $f_i\ne0$ is a null set
and so $\mu(\{f\ne0\})=M_0$. Since $M_j\in\Qbar\setminus\{0\}$, this
contradicts \eqref{eq:Qbarpi}.

(ii) Suppose first that the coefficients are algebraic. Then the moments
are algebraic, and $\mu(\{f=a\})=0$ for all $a$, because the level sets of
the non-constant polynomials $f_i$ are null sets. If the generating
function were algebraic, \autoref{thm:alg} would give $M_m=\sum_ac_aa^m$
with $c_a\in\Qbar\cap\pi\Per=\{0\}$, so $M_m=0$ for all $m$.

In general suppose that $M_j\ne0$ and that $\mathcal{G}=\sum_mM_mt^m$
satisfies $\sum_{\alpha,\beta}q_{\alpha\beta}t^\alpha\mathcal{G}^\beta=0$, a
finite sum with some $q_{\alpha_0\beta_0}\ne0$. The coefficient of each power
of $t$ in this relation is a polynomial with rational coefficients in the
$q_{\alpha\beta}$ and $c$. Apply \autoref{lem:spec} to these polynomials and
to the product of $M_j$, $q_{\alpha_0\beta_0}$ and, for each $i$, one
non-zero coefficient of $f_i$ at a non-constant monomial. This gives an
example with algebraic coefficients, which contradicts the case already
treated.

(iii) The $f_i$ and $h_i$ on the cubes form a semialgebraic pair over $\R$. By
(i), $M_m\ne0$ for infinitely many $m$. So the upper limit is positive by
\autoref{thm:growth} with $\kk=\R$. If the coefficients are algebraic, it is
algebraic by the same theorem with $\kk=\Ralg$.
\end{proof}

\begin{proof}[Proof of \autoref{cor:polytope}]
Cut $A$ into finitely many simplices with disjoint interiors. A simplex is
the image of $[0,1]^n$ under the composition $\phi$ of the polynomial map
$x\mapsto(x_1,\,x_2(1-x_1),\,x_3(1-x_1)(1-x_2),\dots)$, which maps the cube
onto the standard simplex, and an invertible affine map. The Jacobian
determinant of $\phi$ is a polynomial of constant sign on the cube, and
$\phi$ is injective on the open cube. So $\int_Af^mh\,\dd x$ has the form
considered in \autoref{thm:poly}, with $f_i=f\circ\phi_i$ and
$h_i=\pm(h\circ\phi_i)\det\phi_i'$. Since $\phi_i$ is dominant, $f_i\ne0$,
and $f_i$ is not constant if $f$ is not. The coefficients of the affine
maps may be any real numbers.
\end{proof}

Part~(iii) of \autoref{thm:poly} applies as well. If $\int_Ah\,\dd x\ne0$
and $f\ne0$, then
\begin{equation}
\limsup_{m\to\infty}\Bigl|\int_Af^mh\,\dd x\Bigr|^{1/m}>0 ,
\end{equation}
and this number is algebraic if the vertices of $A$ and the coefficients of $f$
and $h$ are algebraic.

\subsection{A lower bound for every non-zero moment}

If the coefficients are integers, then the moments are rational numbers whose denominators can be controlled, and a non-zero
rational number with denominator $q$ has modulus at least $1/q$. For $f\in\Z[x]$ of degree $d$ in one variable, for example,
$\int_0^1f^m\,\dd x$ is an integer divided by $\lcm(1,\dots,md+1)$. The following theorem is the general form of this remark.
For algebraic coefficients one has to take the conjugates into account.

If there are no terms, or if all $h_i=0$, then all moments vanish and there is nothing to say. I exclude these cases.
Let $K\subset\C$ be a number field of degree $D$, and in the situation of
\autoref{thm:poly} let all $f_i$ and $h_i$ have coefficients in $K$, and
degrees at most $d$ and $d'$ respectively in each single variable. Let
$A,B\ge1$ be integers such that the coefficients of all $Af_i$ and $Bh_i$ are
algebraic integers. For a polynomial $P$ let $|P|_1$ be the sum of the absolute
values of its coefficients, and put
\begin{equation}
\|f\|=\max_{\sigma,i}|\sigma(f_i)|_1,\qquad
\|h\|=\max_\sigma\sum_i|\sigma(h_i)|_1 ,
\end{equation}
where $\sigma$ runs through the embeddings $K\to\C$. Let $n=\max_in_i$ and
$q_m=\lcm(1,2,\dots,md+d'+1)^n$.

\begin{theorem}
\label{thm:lower}
For every $m\ge0$, either $M_m=0$ or
\begin{equation}
|M_m|\ge(A^mB\,q_m)^{-D}\,(\|f\|^m\|h\|)^{-(D-1)} .
\label{eq:lower}
\end{equation}
Consequently, if all $f_i\ne0$ and $M_m\ne0$ for some $m\ge0$, then
\begin{equation}
\limsup_{m\to\infty}|M_m|^{1/m}\ge A^{-D}\,4^{-ndD}\,\|f\|^{-(D-1)} .
\end{equation}
\end{theorem}

\begin{proof}
The coefficients of $A^mB\,f_i^mh_i$ are algebraic integers in $K$, and the
integral of a monomial which occurs is $\prod_j(\beta_j+1)^{-1}$ with
$\beta_j\le md+d'$. So $\gamma=A^mBq_mM_m$ is an algebraic integer in $K$. If
$M_m\ne0$, its norm is a non-zero integer, and
$1\le(A^mBq_m)^D\prod_\sigma|\sigma(M_m)|$. Here
$\sigma(M_m)=\sum_i\int\sigma(f_i)^m\sigma(h_i)\,\dd x$ is at most
$\|f\|^m\|h\|$ in absolute value. This is used for the $D-1$ embeddings other
than the given one. For the second statement note that $M_m\ne0$ for
infinitely many $m$ by \autoref{thm:poly}(i), and that
$\lcm(1,\dots,N)\le4^{N(1+o(1))}$ by Chebyshev's estimate.
\end{proof}

The bound \eqref{eq:lower} does not depend on \eqref{eq:pi}; the second statement does,
through \autoref{thm:poly}(i).

By the prime number theorem $\lcm(1,\dots,N)=\e^{N(1+o(1))}$, and so the
constant $4$ can be replaced by $\e$. Since $\lcm(1,\dots,N)<3^N$ \citep[Theorem~1]{Hanson1972}, the right-hand side of
\eqref{eq:lower} is at least $C^{-m-1}$, where $C$ is the largest of the numbers $1$, $A^D3^{ndD}\|f\|^{D-1}$ and
$B^D3^{n(d'+1)D}\|h\|^{D-1}$. For $f\in\Z[x]$
in one variable and $h=1$ this is the argument of Gelfond and Schnirelman in
prime number theory \citep[Chapter~10]{Montgomery1994}. By the proof of \autoref{cor:polytope} the theorem
applies to polytopes with algebraic vertices.

\subsection{Uniform statements}
\label{sec:uniform}

The results so far concern one polynomial at a time. The next two statements say that the index $m\ge1$ of the first non-zero moment has a bound which does not
depend on the coefficients. They follow from Hilbert's basis theorem: infinitely many polynomial equations for the coefficients are equivalent to finitely many of
them. The third statement, \autoref{thm:uniform}, is a uniform lower bound for the growth rate, and it follows by a compactness argument.

\begin{proposition}
\label{prop:finite}
For all $n,k,b\ge1$ there is an $N$ such that for every non-zero
$f\in\C[x_1,\dots,x_n]$ with at most $k$ terms, of any degree,
$\int_{[0,1]^n}f^m\,\dd x\ne0$ for some $m$ with $b\le m\le N$.
\end{proposition}

\begin{proof}
Let $f=\sum_{i=1}^kc_ix^{\alpha_i}$ with $c_i\in\C$ and
$\alpha_i=(\alpha_{i1},\dots,\alpha_{in})\in\N^n$. Then
\begin{equation}
\int_{[0,1]^n}f^m\,\dd x=\sum_{|\lambda|=m}\binom m\lambda c^\lambda
\prod_{j=1}^n\Bigl(1+\sum_{i=1}^k\lambda_i\alpha_{ij}\Bigr)^{-1},
\end{equation}
where $\lambda$ runs over $\N^k$. Multiplication by all the denominators which
occur gives a polynomial $p_m$ with rational coefficients in the $kn+k$
variables $\alpha_{ij}$ and $c_i$. By Hilbert's basis theorem the ideal
generated by the $p_m$ with $m\ge b$ is generated by $p_b,\dots,p_N$ for some
$N$. If the moments of $f$ vanish for $b\le m\le N$, then all $p_m$ with
$m\ge b$ vanish at $(\alpha,c)$. For $\alpha_{ij}\in\N$ no denominator is
zero. So the moments of $f$ vanish for all $m\ge b$, and $f=0$ by
\autoref{cor:polytope}.
\end{proof}

For $n=1$ and $b=1$ this answers the first part of Problem~27 of \citet{Gasull2021}, and the
argument is due to \citet[Theorem~1.3(a)]{Ferudun2026}. For
polytopes I bound the degree.

\begin{theorem}
\label{thm:polyfinite}
For all $n,d,d',r\ge1$ there is an $N$ with the following property. Let
$A\subset\R^n$ be a union of at most $r$ non-degenerate $n$-dimensional
simplices with disjoint interiors, let $h\in\C[x_1,\dots,x_n]$ have degree at
most $d'$ and $\int_Ah\,\dd x\ne0$, and let $f\in\C[x_1,\dots,x_n]$ be non-zero of
degree at most $d$. Then $\int_Af^mh\,\dd x\ne0$ for some $m$ with
$1\le m\le N$.
\end{theorem}

\begin{proof}
It is enough to treat unions of exactly $r$ simplices, for each $r$, and to take the
largest of the numbers $N$ obtained. The simplices are the images of
the standard simplex $\Delta_n$ under affine maps $T_1,\dots,T_r$, which can be
chosen with $\det T_i>0$ by exchanging two vertices if necessary, where $\det T_i$ is the
determinant of the linear part. Then
\begin{equation}
\int_Af^mh\,\dd x=\sum_{i=1}^r\det T_i\int_{\Delta_n}(f\circ T_i)^m(h\circ T_i)\,\dd x
\end{equation}
is a polynomial with rational coefficients in the coefficients of $f$, $h$ and
the $T_i$. Let $N$ be such that the first $N$ of these polynomials, $m\ge1$,
generate the ideal generated by all of them. If the integrals vanish for
$1\le m\le N$, they vanish for all $m\ge1$, and by
\autoref{cor:polytope} also for $m=0$, contrary to the assumption.
\end{proof}

The proofs give no bound for $N$. If $N(n,d)$ denotes the least $N$ in
\autoref{thm:polyfinite} for the cube, $h=1$ and polynomials of degree at
most $d$, then $N(n,d)\ge\binom{n+d}n$: fewer homogeneous polynomials of
positive degree in the $\binom{n+d}n$ coefficients of $f$ have a common zero
other than the origin. Equality holds for $n=1$ and $d\le5$, by a computation with Gr\"obner bases, but not in general: $N(2,1)=4$. Indeed let
$X=x_1-\frac12$ and $Y=x_2-\frac12$. A non-zero linear polynomial whose first two moments vanish is a multiple of $X\pm\ii Y$, because the first two moments of $aX+bY+c$ are
$c$ and $\frac1{12}(a^2+b^2)+c^2$. The third moment of $X\pm\ii Y$ is zero by symmetry, and the fourth is $\frac2{80}-\frac6{144}=-\frac1{60}$.

\begin{theorem}
\label{thm:uniform}
For all $n,d\ge1$ there is a $c>0$ such that \eqref{eq:uniform} holds for every
$f\in\C[x_1,\dots,x_n]$ of degree at most $d$.
\end{theorem}

Let $\mathcal{W}$ be the space of these polynomials, let $\|f\|$ now denote
the maximum of $|f|$ on $[0,1]^n$, let $H_f(s)=\int_{[0,1]^n}\dd x/(s-f)$ for
$|s|>\|f\|$, and let $\rho(f)$ be the left-hand side of \eqref{eq:uniform}. It
is the least $r\ge0$ such that $H_f$ extends to a holomorphic function on
$|s|>r$.

By homogeneity it is enough to consider $f$ with $\|f\|=1$. These form a compact set on which $\rho$ is positive, but $\rho$ might be
discontinuous. To obtain a positive minimum it is enough that $\rho$ is lower semicontinuous, that is, for every $r\ge0$: if $g_j\to f$ and
$\rho(g_j)\le r$ for all $j$, then $\rho(f)\le r$. The
following lemma gives the bounds which are needed. It continues $H_g$ along a path, simultaneously for all $g$ close to $f$, with the weighted gradient of
\autoref{sec:thimble}. Since no arithmetic is involved here, one can use the flow of a vector field.

\begin{lemma}
\label{lem:transport}
Let $f\in\mathcal{W}$. There is a finite set $E_f\subset\C$ with the following
property. Let $\gamma\colon[0,1]\to\C\setminus E_f$ be a piecewise smooth path
with $|\gamma(0)|>\|f\|$. There are $\eps,C>0$ and a neighbourhood $\mathcal{N}$
of $f$ in $\mathcal{W}$ such that for every $g\in\mathcal{N}$ the function $H_g$
continues analytically along $\gamma$, and the continuation is holomorphic and
bounded by $C$ on the disc of radius $\eps$ about $\gamma(1)$.
\end{lemma}

\begin{proof}
If $f$ is constant let $E_f$ consist of its value. Otherwise take $\kk=\R$,
$Y=\C^n$, $U=f$ and $J=I$ in \autoref{sec:thimble}, and let $E_f$ be the
finite set $E$ of \autoref{prop:E}. Choose $\eps>0$ such that
$|\gamma(0)|>\|f\|+2\eps$ and such that the points at distance at most $3\eps$
from $\gamma([0,1])$ do not lie in $E_f$.

\emph{Claim. There is a continuous, piecewise smooth map
$\psi\colon[0,1]\times[0,1]^n\to\C^n$, $\psi_t=\psi(t,\cdot)$, with
$\psi_0(x)=x$, such that $\psi_t$ maps each facet $\{x_j=e\}$ into the flat
$\{z_j=e\}$ and $|f(\psi_t(x))-\gamma(t)|\ge2\eps$ for all $t$ and $x$.} If $f$
is constant take $\psi_t(x)=x$. Otherwise let $\chi\colon\C\to[0,1]$ be smooth,
equal to $1$ at distance at most $2\eps$ from $\gamma([0,1])$ and to $0$ at
distance at least $3\eps$. By \autoref{prop:E}, $D$ has a positive lower
bound on $f^{-1}(\supp\chi)$. On each interval on which $\gamma$ is smooth
consider the time-dependent vector field
\begin{equation}
\V_t=\chi(f)\,\gamma'(t)\,\Lambda\,\frac{G^{-1}\ell^*}{D^2},
\end{equation}
extended by $0$ where $\chi(f)=0$. It is smooth, since $D^2=\ell G^{-1}\ell^*$
is smooth and is positive near $f^{-1}(\supp\chi)$ by \autoref{prop:E}, applied to
a larger compact set. By \eqref{eq:Ggrowth} and
$\|G^{-1}\ell^*\|_G=D$, $|\V_t|$ is at most a constant times $\sqrt{1+|z|^2}$. So
its flow exists for all times of the interval. The $j$th component of $\V_t$ is
a smooth function times $z_j(z_j-1)$, so the flats are invariant. Let
$\psi_t(x)$ be the result of the flows applied to $x$. Then
$\frac{\dd}{\dd t}f(\psi_t(x))=\chi(f(\psi_t(x)))\,\gamma'(t)$. So
$f(\psi_t(x))-\gamma(t)$ is constant on every interval on which its modulus is
less than $2\eps$. The modulus is larger than $2\eps$ at $t=0$, and by
continuity it is never less than $2\eps$. This proves the claim.

The set $\mathcal{K}=\psi([0,1]\times[0,1]^n)$ is compact and contains
$[0,1]^n$. Let $\mathcal{N}$ be the set of $g\in\mathcal{W}$ with $|g-f|<\eps/2$
on $\mathcal{K}$. For $g\in\mathcal{N}$ and $|s-\gamma(t)|<\eps$ one has
$|s-g(\psi_t(x))|>\eps/2$. Put
\begin{equation}
H_g^{(t)}(s)=\int_{[0,1]^n}\psi_t^*\Bigl(\frac{\dd z_1\wedge\dots\wedge\dd
z_n}{s-g}\Bigr),\qquad|s-\gamma(t)|<\eps .
\end{equation}
This is holomorphic in $s$. If $|s-\gamma(t)|<\eps$ for all $t$ in an interval,
then $H_g^{(t)}(s)$ is constant on the interval, by Stokes' theorem: the form is
closed on $\{g\ne s\}$ and vanishes on the flats. For $t=0$ and $s$ near
$\gamma(0)$ one has $|s|>\|g\|$ and $H_g^{(0)}(s)=H_g(s)$. So the functions
$H_g^{(t)}$ are the continuation of $H_g$ along $\gamma$, and
$|H_g^{(1)}|\le(2/\eps)\int_{[0,1]^n}|\!\det\psi_1'|\,\dd x$.
\end{proof}

\begin{proof}[Proof of \autoref{thm:uniform}]
I show first that $\rho$ is lower semicontinuous on $\mathcal{W}$. Let
$g_j\to f$ in $\mathcal{W}$ with $\rho(g_j)\le r$ for all $j$. The functions
$H_{g_j}$ are holomorphic on $\Omega_r=\{|s|>r\}$. Let
$s_0\in\Omega_r\setminus E_f$. Join a point of modulus greater than $\|f\|$ to
$s_0$ by a path $\gamma$ in $\Omega_r\setminus E_f$. The continuation of
$H_{g_j}$ along $\gamma$ is $H_{g_j}$ itself. So by \autoref{lem:transport}
the $H_{g_j}$ with large $j$ are uniformly bounded near $s_0$. For
$s_0\in\Omega_r\cap E_f$ they are uniformly bounded on a small circle about
$s_0$, and so on the disc which it bounds, by the maximum principle. By
Montel's theorem a subsequence converges locally uniformly on $\Omega_r$ to a
holomorphic function. For large $|s|$ the limit is $H_f(s)$. So
$\rho(f)\le r$.

The set $\{f\in\mathcal{W}:\|f\|=1\}$ is compact. So $\rho$ has a minimum $c$ on
it, and $c>0$ by \autoref{thm:poly}(iii). Since
$\rho(\lambda f)=|\lambda|\rho(f)$ for $\lambda\in\C$, the theorem follows.
\end{proof}

\subsection{Matrices}

The trace of $F(x)^m$ is the sum of the $m$th powers of the eigenvalues of $F(x)$. The eigenvalues are algebraic functions of $x$ and in general not
polynomials, so that here the mass theorem is needed for semialgebraic functions. The number of non-zero eigenvalues, counted with multiplicity, is the same for almost every $x$, and the mass
$\mu(\{f\ne0\})$ is this number times $\int_Ah\,\dd x$.

\begin{proof}[Proof of \autoref{thm:matrix}]
Let $\chi(\lambda;x)=\det(\lambda-F(x))=\lambda^k+c_1(x)\lambda^{k-1}+\dots
+c_k(x)$. As in the proof of \autoref{cor:polytope}, $A$ is the union of the
images of $[0,1]^n$ under maps $\phi_1,\dots,\phi_r$, where $\phi_i$ is a
fixed polynomial map with rational coefficients followed by an invertible
affine map $T_i$, and
\begin{equation}
M_m=\sum_i\int_{[0,1]^n}\tr\bigl(F(\phi_i(x))^m\bigr)\,h_i(x)\,\dd x,\qquad
h_i=\pm(h\circ\phi_i)\det\phi_i' .
\label{eq:trace}
\end{equation}
Let $M=\sum_i\int h_i\,\dd x=\int_Ah\,\dd x\ne0$. The numbers $M$ and $M_m$
are polynomials with rational coefficients in the coefficients of $F$, $h$
and the $T_i$. These coefficients will be specialised by
\autoref{lem:spec}. After that the $T_i$ may have complex coefficients,
so that $\phi_i$ maps the cube into $\C^n$; from then on $M_m$ and $M$ are
defined by \eqref{eq:trace} and by $M=\sum_i\int h_i\,\dd x$, and $A$ is not
used.

Suppose that the coefficients of $F$, $h$ and the $T_i$ are algebraic and
that $\det T_i\ne0$. Order the $k$ eigenvalues of $F(\phi_i(x))$, with
multiplicity, lexicographically by real and imaginary parts. This gives
bounded functions $\lambda_{i1},\dots,\lambda_{ik}$ on
$[0,1]^n$, semialgebraic over $\Ralg$, with $M_m=\sum_{i,j}\int\lambda_{ij}^mh_i\,\dd x$. So the $M_m$ are
the moments of a semialgebraic pair over $\Ralg$. For $a\in\Qbar$ let $m_a$ be the
largest integer such that $(\lambda-a)^{m_a}$ divides $\chi$ in
$\Qbar[x][\lambda]$. Then $\chi=(\lambda-a)^{m_a}\chi_1$ with
$\chi_1(a;x)\not\equiv0$. Since $\det\phi_i'\not\equiv0$, the map
$\phi_i\colon\C^n\to\C^n$ is dominant, so $\chi_1(a;\phi_i(x))$ is a
non-zero polynomial and is non-zero for almost every $x\in[0,1]^n$. So for almost every $x$
exactly $m_a$ of the numbers $\lambda_{i1}(x),\dots,\lambda_{ik}(x)$ are
equal to $a$, and
\begin{equation}
\mu(\{f=a\})=m_aM,\qquad\mu(\{f\ne0\})=(k-m_0)M .
\label{eq:mult}
\end{equation}

(i) Suppose that $M_m=0$ for $m\ge m_*$ and that $F$ is not nilpotent. Then
some $c_j$ is a non-zero polynomial. By \autoref{lem:spec} there is a choice
of algebraic coefficients for $F$, $h$ and the $T_i$ with $M_m=0$ for
$m\ge m_*$, $M\ne0$, $\det T_i\ne0$ for all $i$, and $c_j\ne0$. Then $m_0<k$,
and by \eqref{eq:mult} and \autoref{thm:mass} the non-zero algebraic number
$(k-m_0)M$ lies in $\pi\Per$. This contradicts \eqref{eq:Qbarpi}.

(ii) If $\chi$ does not depend on $x$, then $\tr(F^m)$ is a constant for
each $m$. So $\tr\bigl((1-tF(x))^{-1}\bigr)=\sum_m\tr(F(x)^m)t^m$ does not depend on
$x$, and $\sum_mM_mt^m=M\tr\bigl((1-tF(0))^{-1}\bigr)$ is rational. Otherwise some
$c_j$ has a non-zero coefficient at a non-constant monomial. Suppose that
the generating function is algebraic. As in the proof of
\autoref{thm:poly}(ii) there is then an example with algebraic
coefficients, again with $M\ne0$, $\det T_i\ne0$ and non-constant $c_j$. By
\autoref{thm:alg}, $M_m=\sum_ad_aa^m$ with $d_a\in\Qbar$ and
$d_a-m_aM\in\pi\Per$. Hence $d_a=m_aM$, by \eqref{eq:Qbarpi}. For $m=0$ this
gives $kM=M_0=\sum_am_aM$. So $\sum_am_a=k$ and
$\chi=\prod_a(\lambda-a)^{m_a}$, which does not depend on $x$, a
contradiction.
\end{proof}

\section{Factorial moments and Zhao's conjecture}
\label{sec:factorial}

For homogeneous polynomials the factorial moments are moments on a simplex, multiplied by a factorial which depends only on the
degree and the number of variables. This is seen by writing a factorial as an integral over $[0,\infty)$ and separating the radial variable. So \autoref{cor:polytope} can be
applied.

\begin{proof}[Proof of \autoref{thm:factorial}]
Since $\alpha!=\int_0^\infty x^\alpha\e^{-x}\,\dd x$, one has
$L(P)=\int_{[0,\infty)^n}P\,\e^{-(x_1+\dots+x_n)}\,\dd x$ for every polynomial
$P$. Let $\Delta$ be the simplex $\{\tau\in[0,\infty)^n:\sum\tau_i=1\}$ with
the measure $\dd\tau=\dd\tau_1\cdots\dd\tau_{n-1}$; it is a point of mass $1$
if $n=1$. If $P$ is homogeneous of degree $e$, the substitution $x=r\tau$,
with Jacobian $r^{n-1}$, gives
\begin{equation}
L(P)=\int_0^\infty r^{e+n-1}\e^{-r}\,\dd r\int_\Delta P\,\dd\tau
=(e+n-1)!\int_\Delta P\,\dd\tau .
\label{eq:radial}
\end{equation}
So $L(gf^m)=0$ if and only if $\int_\Delta gf^m\,\dd\tau=0$. In the
coordinates $\tau_1,\dots,\tau_{n-1}$ the simplex $\Delta$ is a polytope of
dimension $n-1$, and the restriction of $f$ to the hyperplane
$\sum\tau_i=1$ is a non-zero polynomial, since $f$ is homogeneous and
non-zero. The first assertion now follows from \autoref{cor:polytope}; for
$n=1$ it is trivial. Since $L(1)=1$, the case $g=1$ gives the second. For
several blocks apply \eqref{eq:radial} in each block. Then $\Delta$ is
replaced by a product of simplices, which is a polytope, and the factorial
by a product of factorials. The restriction of $f$ to the product of the
hyperplanes is non-zero, since $f$ can be recovered from it by scaling the
blocks. Blocks with one variable contribute a point to the product. If
every block has one variable, then $f$ and $g$ are constant multiples of
monomials and the assertion is trivial. Otherwise the product of the
simplices is a polytope of positive dimension in the coordinates of the
other blocks, and \autoref{cor:polytope} applies.
\end{proof}

With $g=x^\alpha$ the theorem covers the functionals
$x^\beta\mapsto\prod_i\Gamma(\beta_i+\alpha_i+1)$ with $\alpha\in\N^n$. If $f$
is not homogeneous, the parts of $f^m$ of different degrees acquire
different factorials in \eqref{eq:radial}, and the argument does not apply
directly.

The proof of \autoref{thm:inhom} is a comparison of $f=p+R$ with $p$. The terms of $R$ have lower degree, and so they come with smaller factorials. After
division by the factorial of $p^m$, only the powers of the term of $R$ with $\sigma^{d-1}$, where $\sigma=x_1+\dots+x_a$, have factors which do not tend to $0$ as $m\to\infty$. For a single $m$ they
may cancel the contribution of $p^m$. The proof shows, by considering many consecutive moments together, that they cannot reduce the exponential growth rate. For
$p=cx^d$ in one variable there is a more precise result, which is stated after the proof.

\begin{proof}[Proof of \autoref{thm:inhom}]
Let $a_m=\int_\Delta p^m\,\dd\tau$, where $\Delta$ is the simplex above in the
variables $\tau_1,\dots,\tau_a$. By \eqref{eq:radial},
$L(p^m)=(dm+a-1)!\,a_m$. Let $\rho=\limsup_m|a_m|^{1/m}$. Put
$\sigma=x_1+\dots+x_a$ and
$R=\sum_{i=1}^Nr_i\sigma^{\eta_i}y^{\beta_i}$, where the monomials
$\sigma^{\eta_i}y^{\beta_i}$ are distinct and $\eta_i+|\beta_i|\le d-1$. The functional $L$ is multiplicative on products
of a polynomial in $x$ and a polynomial in $y$, and $\sigma=1$ on $\Delta$.
So \eqref{eq:radial} gives
\begin{equation}
L(p^j\sigma^\eta y^\beta)=(dj+\eta+a-1)!\;\beta!\;a_j .
\end{equation}
For $\kappa\in\N^N$ let $K=|\kappa|$, $\eta(\kappa)=\sum_i\kappa_i\eta_i$ and
$\beta(\kappa)=\sum_i\kappa_i\beta_i$. Expansion of $f^m=(p+R)^m$ gives
\begin{equation}
B_m:=\frac{L(f^m)}{(dm+a-1)!}=\sum_{|\kappa|\le m}\frac{r^\kappa}{\kappa!}\,
\theta_{m,\kappa}\,a_{m-K},\qquad
\theta_{m,\kappa}=\frac{m!}{(m-K)!}\cdot
\frac{(dm-T+a-1)!\;\beta(\kappa)!}{(dm+a-1)!},
\label{eq:Bm}
\end{equation}
where $T=dK-\eta(\kappa)\ge K+|\beta(\kappa)|$.

\emph{Claim: $0\le\theta_{m,\kappa}\le1$. For fixed $\kappa$ and
$m\to\infty$, $\theta_{m,\kappa}$ tends to $d^{-K}$ if $T=K$, and to $0$
otherwise.} The quotient $(dm+a-1)!/(dm+a-1-T)!$ is a product of $T$
consecutive positive integers. The $K$ largest are $dm+a-1-i$, $0\le i<K$,
and $dm+a-1-i\ge m-i$, so their product is at least $m!/(m-K)!$. The product
of the other $T-K$ is at least $(T-K)!\ge|\beta(\kappa)|!\ge\beta(\kappa)!$.
This proves the first statement. For fixed $\kappa$, $\theta_{m,\kappa}$ is
asymptotic to $\beta(\kappa)!\,m^K/(dm)^T$, and if $T=K$ then
$\beta(\kappa)=0$. This proves the second.

If $T=K$, then $\kappa_i=0$ for all $i$ except the index with
$\sigma^{\eta_i}y^{\beta_i}=\sigma^{d-1}$, if there is one. Let $r_*$ be the coefficient of
$\sigma^{d-1}$ in $R$, and let $|r|=\sum_i|r_i|$.

\emph{Upper bound.} If $s>\rho$, then $|a_j|\le Cs^j$ for all $j$, and by
\eqref{eq:Bm} and the claim $|B_m|\le Cs^m\e^{|r|/s}$. So
$\rho':=\limsup_m|B_m|^{1/m}\le\rho$.

\emph{Lower bound.} Suppose that $\rho'<\rho$, and choose $s',s$ with
$\rho'<s'<s<\rho$. The sequence $|a_m|s^{-m}$ is unbounded. So there are
infinitely many $m$ with $|a_m|s^{-m}\ge1$ and
\begin{equation}
|a_{m-j}|\le s^{-j}|a_m|\qquad(0\le j\le m).
\label{eq:record}
\end{equation}
Pass to a subsequence of these $m$ for which $w_j=\lim a_{m-j}/a_m$ exists
for every $j\ge0$. Then $w_0=1$ and $|w_j|\le s^{-j}$. Fix $j$. Since
$|B_{m-j}|\le C's'^{\,m-j}$ and $|a_m|\ge s^m$, one has $B_{m-j}/a_m\to0$. On
the other hand, divide \eqref{eq:Bm}, with $m-j$ in place of $m$, by $a_m$.
By \eqref{eq:record} and the claim the terms are bounded by
$|r^\kappa|s^{-j-K}/\kappa!$, which is summable over $\kappa$. So one can pass
to the limit in each term, and
\begin{equation}
\sum_{K\ge0}\frac1{K!}\Bigl(\frac{r_*}d\Bigr)^Kw_{j+K}=0\qquad(j\ge0).
\end{equation}
Multiply by $(-r_*/d)^j/j!$ and sum over $j$. The double series converges
absolutely, and the coefficient of $w_l$ is $(r_*/d-r_*/d)^l/l!$. So the sum
is $w_0=1$, a contradiction. Hence $\rho'=\rho$, which is \eqref{eq:inhom}.

Finally $\rho>0$: for $a=1$ this is clear, since $a_m=c^m$ with $c\ne0$, and for
$a\ge2$ it follows from the remark after the proof of
\autoref{cor:polytope}, applied to the restriction of $p$ to $\Delta$ and
$h=1$. So $\rho'>0$, and $L(f^m)\ne0$ for infinitely many $m$.
\end{proof}

For $a=1$ the proof gives more. Let $f=cx^d+R(x,y)$ with $c\ne0$ and
$\deg R<d$, and let $r_*$ be the coefficient of $x^{d-1}$ in $R$. Then
$a_m=c^m$, one can pass to the limit in \eqref{eq:Bm} after division by
$c^m$, and
\begin{equation}
\lim_{m\to\infty}\frac{L(f^m)}{c^m\,(dm)!}
=\sum_{K\ge0}\frac1{K!}\Bigl(\frac{r_*}{dc}\Bigr)^K=\e^{r_*/(dc)}\ne0 .
\end{equation}
So $L(f^m)\ne0$ for all sufficiently large $m$. This does not use
\eqref{eq:pi}.

The condition in \autoref{thm:inhom} that $R$ depends on $x$ only through $x_1+\dots+x_a$ cannot be omitted. For two variables $x,y$ let $p=(x+y)^2$ and
$f=(x+y)^2+2\pi\ii(x-y)-\pi^2$. Then $L(p^m)=(2m+1)!$, and
\begin{equation}
\frac{L(f^m)}{(2m+1)!}=\sum_{k=0}^m\frac{(-1)^k\pi^{2k}}{(2k+1)!} .
\label{eq:noinhom}
\end{equation}
The right-hand side is a partial sum of the series for $\sin(\pi)/\pi=0$. So its modulus is at most $\pi^{2m+2}/(2m+3)!$, and the left-hand side of
\eqref{eq:inhom} is $0$, whereas the right-hand side is $1$. To prove \eqref{eq:noinhom}, note that integration by parts gives
\begin{equation}
L\bigl((\partial_x-\partial_y)Q\bigr)=\int_0^\infty\bigl(Q(r,0)-Q(0,r)\bigr)\e^{-r}\,\dd r
\end{equation}
for every polynomial $Q$. Take $Q=f^{m+1}$. Then $(\partial_x-\partial_y)Q=4\pi\ii(m+1)f^m$, and $f(r,0)=(r+\pi\ii)^2$, $f(0,r)=(r-\pi\ii)^2$. The formula
follows by expanding $(r\pm\pi\ii)^{2m+2}$.

\begin{proof}[Proof of \autoref{cor:zhao}]
If $f\ne0$ and $\int_Af^mh\,\dd x=0$ for all large $m$, then
$\int_Ah\,\dd x=0$ by \autoref{cor:polytope}. This is excluded. If $f=0$,
then $gf^m=0\in V$ for all $g$ and all $m\ge1$.
\end{proof}

If $h\ge0$ on $A$ and $h\ne0$, then $\int_Ah\,\dd x>0$, and $h\,\dd x$ is a
positive measure on the interior of $A$, as in Zhao's conjecture. If $h$ is
a non-zero polynomial with $\int_Ah\,\dd x=0$, then $1\in V$ but
$V\ne\C[x_1,\dots,x_n]$, and $V$ is not a Mathieu subspace. So the condition
$\int_Ah\,\dd x\ne0$ cannot be omitted.

\section{Weights}
\label{sec:weights}

In this section $n\ge1$.

\subsection{Algebraic normalised moments}

In \autoref{sec:poly} it was used that the integrals of the monomials over a cube are rational numbers. The argument needs less: it is enough
that the moments of the monomials are algebraic up to a common factor $M$, and that $M$ is not itself $\pi$ times a period.

\begin{theorem}
\label{thm:weights}
Let $h\colon\R^n\to\C$ be semialgebraic over $\Ralg$ with $\int|x^\beta h|\,\dd x<\infty$ for
all $\beta\in\N^n$, let $M=\int h\,\dd x$, and suppose that
\begin{equation}
M\notin\pi\Per\qquad\text{and}\qquad
\frac1M\int x^\beta h\,\dd x\in\Qbar\quad(\beta\in\N^n).
\label{eq:normal}
\end{equation}
Let $f,g\in\C[x_1,\dots,x_n]$ with $f\ne0$, and put $M_m=\int f^mgh\,\dd x$. Then
the statements \textup{(i)}, \textup{(ii)}, for non-constant $f$, and the first statement of
\textup{(iii)} of \autoref{thm:poly} hold for the sequence $(M_m)$. In
particular, if a polynomial $P$ satisfies $\int P^mh\,\dd x=0$ for all large $m$, then $P=0$, and
$\{P:\int Ph\,\dd x=0\}$ is a Mathieu subspace of $\C[x_1,\dots,x_n]$.
\end{theorem}

The first condition holds if $M$ is a non-zero algebraic number. Examples are given in
\autoref{cor:jacobi}.

\begin{proof}[Proof of \autoref{thm:weights}]
Since $0\in\pi\Per$, $M\ne0$. For $P\in\C[x_1,\dots,x_n]$ put
$L(P)=\frac1M\int Ph\,\dd x$, so that $M_m=M\,L(f^mg)$.
By \eqref{eq:normal}, $L(f^mg)$ is a polynomial with coefficients in $\Qbar$
in the coefficients of $f$ and $g$. If the latter are algebraic, then
$(gh\,\dd x,f)$ is a semialgebraic pair over $\Ralg$ with moments $M\,L(f^mg)\in M\Qbar$.
I note that
\begin{equation}
M\Qbar\cap\pi\Per=\{0\},
\label{eq:MQ}
\end{equation}
since $\pi\Per$ is a $\Qbar$-vector space which does not contain $M$.

(i) Suppose that $L(f^mg)=0$ for $m\ge m_0$ and $L(f^jg)\ne0$ for some
$j\ge0$. By \autoref{lem:spec} with $\mathbb{F}=\Qbar$ one may assume that $f$
and $g$ have algebraic coefficients, with $f\ne0$. The zero set of $f$ is a
null set. So by \autoref{thm:mass} the number $M\,L(f^jg)$ lies in
$\pi\Per$, also for $j=0$. This contradicts \eqref{eq:MQ}.

(ii) Let $f$ be non-constant, and let $\mathcal{G}_0=\sum_mL(f^mg)t^m$ be the normalised
generating function. Since $\sum_mM_mt^m=M\mathcal{G}_0$ and $M\ne0$, one of the two series
is algebraic over $\C(t)$ if and only if the other is. Suppose first that the
coefficients of $f$ and $g$ are algebraic and that $\mathcal{G}_0$ is algebraic over
$\C(t)$. Let $H$ be the Cauchy
transform of the pair, and $H_0=H/M=\sum_mL(f^mg)s^{-m-1}$ for large $|s|$. As in
the proof of \autoref{thm:alg}, $H_0$ is algebraic over $\Qbar(s)$,
and its continuation $H_V/M$ to an admissible sector $V$ takes algebraic
values at algebraic points. If $V,V'$ are admissible sectors and
$s_*\in V\cap V'\cap\Qbar$, then $H_V(s_*)-H_{V'}(s_*)$ lies in $M\Qbar$, and
in $\pi\Per$ by \autoref{lem:jump}. So it is $0$. The rest of the
proof of \autoref{thm:alg} shows that $H_0$ is the expansion of a rational function
in $\Qbar(s)$. The coefficients of the principal parts of the corresponding
function for $H$ lie in $M\Qbar$, and in $\pi\Per$ by
\autoref{thm:rational}, because the level sets of $f$ are null sets. By \eqref{eq:MQ}
they vanish. So $H=0$ and all $L(f^mg)$ are zero.

For general coefficients suppose that $L(f^jg)\ne0$ and that $\mathcal{G}_0$
satisfies a polynomial equation with coefficients
$q_{\alpha\beta}$, not all zero. The coefficients of the powers of $t$ in this equation are
polynomials over $\Qbar$ in the $q_{\alpha\beta}$ and the coefficients of $f$ and $g$, because $M$ does not enter. By
\autoref{lem:spec} there is an example with algebraic coefficients in which
$L(f^jg)$, one $q_{\alpha\beta}$ and one coefficient of $f$ at a non-constant
monomial do not vanish. This was excluded.

(iii) If some $M_m\ne0$, then $M_m\ne0$ for infinitely many $m$ by (i). Apply
\autoref{thm:growth} with $\kk=\R$.

For the last statements take $f=P$ and $g=1$, where $L(1)=1$, in (i). If $P^m$ lies in the given
subspace for all large $m$, then $P=0$.
\end{proof}

I write $(a)_k=a(a+1)\cdots(a+k-1)$. For $a,b\in\R_{>0}^n$ let $\EE_{a,b}$ be
the mean with respect to the product of Beta distributions with density
proportional to $\prod_ix_i^{a_i-1}(1-x_i)^{b_i-1}$ on $[0,1]^n$. Then
\begin{equation}
\EE_{a,b}(x^k)=\prod_{i=1}^n\frac{(a_i)_{k_i}}{(a_i+b_i)_{k_i}}\qquad(k\in\N^n).
\label{eq:beta}
\end{equation}

\begin{corollary}
\label{cor:jacobi}
Let $a,b\in\Q_{>0}^n$ be such that for each $i$ at least one of $a_i,b_i$ is an
integer. Then the conclusions of \autoref{thm:weights} hold for
$h=\prod_ix_i^{a_i-1}(1-x_i)^{b_i-1}$ on $(0,1)^n$, extended by $0$.
\end{corollary}

\begin{proof}
The weight is semialgebraic over $\Ralg$, the normalised moments \eqref{eq:beta} are
rational, and if $b_i$ is an integer then
$\int_0^1x^{a_i-1}(1-x)^{b_i-1}\,\dd x=(b_i-1)!/(a_i)_{b_i}\in\Q_{>0}$. The other
case is symmetric.
\end{proof}

\begin{corollary}
\label{cor:dirichlet}
Let $a\in\Q_{>0}^n$ have at most one coordinate which is not an integer, and
let $L_a$ be the linear functional on $\C[x_1,\dots,x_n]$ with
$L_a(x^\beta)=\prod_i(a_i)_{\beta_i}$. If $f\ne0$ is homogeneous, then
$L_a(f^m)\ne0$ for infinitely many $m$.
\end{corollary}

\begin{proof}
For $n=1$ this is clear. Let $n\ge2$, let $\Delta$ be the simplex
$\{\tau\in[0,\infty)^n:\sum\tau_i=1\}$, and put $|a|=\sum a_i$. The substitution
$x=r\tau$ in
$L_a(P)=\prod_i\Gamma(a_i)^{-1}\int_{[0,\infty)^n}P\,x^{a-1}\e^{-\sum x_i}\,\dd x$
gives, for $P$ homogeneous of degree $e$,
\begin{equation}
L_a(P)=(|a|)_e\,\EE_a(P),
\label{eq:dirichlet}
\end{equation}
where $\EE_a$ is the mean over $\Delta$ with density proportional to
$h=\prod\tau_i^{a_i-1}$. The mass of $h$ is $\prod\Gamma(a_i)/\Gamma(|a|)$. After
a permutation of the variables the $a_i$ with $i\ge2$ are positive integers, and this is
$\prod_{i\ge2}(a_i-1)!/(a_1)_{a_2+\dots+a_n}\in\Q_{>0}$. The moments of $\EE_a$
are rational by \eqref{eq:dirichlet}. Since $f$ is homogeneous and non-zero, its restriction to
$\sum\tau_i=1$ is a non-zero polynomial in $\tau_1,\dots,\tau_{n-1}$. Now apply
\autoref{thm:weights}.
\end{proof}

The hypothesis $M\notin\pi\Per$ in \autoref{thm:weights} cannot be omitted, as
the disc shows, where the normalised moments are rational.

\subsection{Generic exponents}

From the exponents of \autoref{cor:jacobi} one can pass to almost all real ones,
although the weight is then in general not semialgebraic over any field.

\begin{theorem}
\label{thm:generic}
Let $a,b\in\R_{>0}^n$, let $V_{a,b}$ be the space of polynomials
$g\in\C[x_1,\dots,x_n]$ with
\begin{equation}
\int_{[0,1]^n}g(x)\prod_{i=1}^nx_i^{a_i-1}(1-x_i)^{b_i-1}\,\dd x=0,
\end{equation}
and consider the statement: if $f^m\in V_{a,b}$ for all large $m$, then
$f=0$.
\begin{itemize}
\item[(i)] There are countably many non-zero polynomials
$Q_j\in\Q[a_1,\dots,a_n,b_1,\dots,b_n]$ such that the statement holds for all
$(a,b)\in\R_{>0}^{2n}$ with $Q_j(a,b)\ne0$ for all $j$. So it holds for almost
all $(a,b)$, and whenever the $2n$ numbers $a_i,b_i$ are algebraically
independent over $\Q$.
\item[(ii)] It holds for $a_i=b_i=\lambda$, $1\le i\le n$, if $\lambda>0$ is
transcendental.
\end{itemize}
\end{theorem}

In particular $V_{a,b}$ is a Mathieu subspace for these exponents.

The idea of the proof is the following. Consider the exponents for which there is a non-zero polynomial $f$ of bounded degree
such that the weighted integral of $f^m$ is zero for all $m\ge1$. They form an algebraic set,
defined by equations with rational coefficients. It is not the whole space, because it does not contain the exponents of
\autoref{cor:jacobi}. So it contains no point with algebraically independent coordinates. If only the moments with $m\ge m_0$ vanish, one replaces $f$
by $f^{m_0}$. This increases the degree, and so one has to exclude countably many such sets.

The \emph{partial degree} of a polynomial is the largest of its degrees in the
single variables.

For $d\ge1$ let $f_c=\sum_\beta c_\beta x^\beta$ be the general polynomial of
partial degree at most $d$ in $n$ variables. For $m\ge1$ put
\begin{equation}
\hat M_m(a,b,c)=\Bigl(\prod_{i=1}^n(a_i+b_i)_{md}\Bigr)\,\EE_{a,b}(f_c^m)
\in\Q[a,b,c].
\label{eq:hatM}
\end{equation}
This is a polynomial, homogeneous of degree $m$ in $c$, and for real
$a_i,b_i>0$ the first factor is positive. Let
\begin{equation}
X_d=\{(a,b)\in\C^{2n}:\text{there is }c\ne0\text{ with }
\hat M_m(a,b,c)=0\text{ for all }m\ge1\}.
\end{equation}

\begin{lemma}
\label{lem:Xd}
The set $X_d$ is a proper Zariski closed subset of $\C^{2n}$, defined by
polynomials over $\Q$. It contains no point $(a,b)$ as in
\autoref{cor:jacobi}. If $a,b\in\R_{>0}^n$ and
$(a,b)\notin\bigcup_dX_d$, then the statement in \autoref{thm:generic} holds
for $(a,b)$.
\end{lemma}

\begin{proof}
By Hilbert's basis theorem finitely many of the equations $\hat M_m=0$ define
the same set as all of them. They are homogeneous in $c$, so a non-zero solution $c$ can be regarded as a point of a projective space. So $X_d$ is the
image of a closed subset of $\A^{2n}\times\mathbb{P}^{(d+1)^n-1}$, defined
over $\Q$, under the projection to $\A^{2n}$, and by the main theorem of elimination
theory this projection is a closed map: the variables $c$ can be eliminated, and the result is a system of polynomial equations for $(a,b)$ whose
set of solutions is $X_d$. The elimination can be carried out over $\Q$. So $X_d$ is closed and defined over $\Q$.

If $(a,b)$ is as in \autoref{cor:jacobi} and $\hat M_m(a,b,c)=0$ for all
$m\ge1$, then $\EE_{a,b}(f_c^m)=0$ for all $m\ge1$, and $f_c=0$ by that
corollary. So $(a,b)\notin X_d$. In particular $X_d$ contains no point with
positive integral coordinates, and it is not all of $\C^{2n}$.

Let $f\ne0$ have vanishing moments for $m\ge m_0\ge1$, and let $d_1\ge1$ be a bound for its
partial degree. Then $f^{m_0}\ne0$ has partial degree at most $d_1m_0$, and
all its moments with $m\ge1$ vanish. So $(a,b)\in X_{d_1m_0}$.
\end{proof}

\begin{proof}[Proof of \autoref{thm:generic}]
(i) By the lemma each $X_d$ satisfies a non-trivial polynomial equation
$Q_d=0$ with coefficients in $\Q$. The real zeros of $Q_d$ form a null set, and
$Q_d$ does not vanish at a point with algebraically independent coordinates.

(ii) The set of $\lambda\in\C$ such that $X_d$ contains the point with
$a_i=b_i=\lambda$ for all $i$ is closed and defined over $\Q$. It contains no
positive integer. So it is a finite set of algebraic numbers.
\end{proof}

The proof of (ii) applies to every curve $\lambda\mapsto(a(\lambda),b(\lambda))$
given by polynomials over $\Q$ which passes through at least one of the points of
\autoref{cor:jacobi}: the statement holds at every transcendental
$\lambda$ for which all the exponents are positive. By Hilbert's basis theorem the ideal in
$\Q[a,b,c]$ generated by all $\hat M_m$ with $m\ge1$ is generated by $\hat M_1,\dots,\hat M_{N'}$ for some $N'=N'(n,d)$. So for all
$a,b\in\R_{>0}^n$ and all $f$ of partial degree at most $d$ the equations
$\EE_{a,b}(f^m)=0$ for $1\le m\le N'$ imply the same for all $m\ge1$.

\begin{remark}
\label{rem:cheb}
For the Chebyshev weight, $a_i=b_i=\frac12$, the mass is $\pi^n$, and
\autoref{thm:weights} does not apply. Its transcendence statement fails: for $n=1$
and $f=x$ the moments are $\pi4^{-m}\binom{2m}m$, with the generating function
$\pi(1-t)^{-1/2}$. But the statement in \autoref{thm:generic} is true for this
weight. With $x_i=\frac12+\frac14(z_i+z_i^{-1})$ the normalised moments
$\EE_{a,b}(f^m)$ are the constant terms of the powers of a Laurent polynomial $P(z)$ which
is invariant under $z_i\mapsto z_i^{-1}$, and $P\ne0$ if $f\ne0$, since the unit torus is
mapped onto $[0,1]^n$. If the constant terms vanish for $m\ge m_0$, then by the theorem of
\citet{DuistermaatKallen1998}, applied to $P^{m_0}$, the origin is not in
the Newton polytope of $P^{m_0}$. This polytope is symmetric about the origin, so it is
empty and $P=0$.
\end{remark}

\subsection{Gamma weights}

The functional $L_a$ of \autoref{cor:dirichlet} is defined for all
$a\in\C^n$, and $L_a(x^\beta)$ is a polynomial in $a$. For $a=(1,\dots,1)$ it is
the functional $L$ of the Factorial Conjecture. Let $W_d\subseteq\C^n$ be the
set of $a$ for which there is a homogeneous $f\ne0$ of degree $d\ge1$ with
$L_a(f^m)=0$ for all $m\ge1$.

\begin{theorem}
\label{thm:gamma}
The set $W_d$ is a proper Zariski closed subset of $\C^n$, defined over $\Q$,
which contains no point as in \autoref{cor:dirichlet}. If
$a\in\C^n\setminus\bigcup_dW_d$, then for every non-zero homogeneous $f$ one
has $L_a(f^m)\ne0$ for infinitely many $m$. In particular this holds for
$a=(\lambda,\dots,\lambda)$ with $\lambda\in\C$ transcendental.
\end{theorem}

\begin{proof}
The proof is that of \autoref{lem:Xd}, with \autoref{cor:dirichlet}
in place of \autoref{cor:jacobi}. If $f\ne0$ is homogeneous of degree
$d\ge1$ and $L_a(f^m)=0$ for $m\ge m_0\ge1$, then $a\in W_{dm_0}$. Constants $f$
are trivial since $L_a(1)=1$. The last statement follows as in
the proof of
\autoref{thm:generic}(ii).
\end{proof}

The restriction to homogeneous $f$ is needed only because \autoref{cor:dirichlet} is
used. Suppose that the theorem on weighted factorial moments announced in
\citet[Theorem~1.4]{Barez2026} holds: if $f\ne0$ and $L(qf^m)=0$ for all $m\ge1$, then
$L(q)=0$. For $a\in\Z_{>0}^n$ one has
$L_a(P)=L(x^{a-1}P)/\prod_i(a_i-1)!$, where $x^{a-1}=\prod_ix_i^{a_i-1}$. With $q=x^{a-1}$ it
follows that for every $f\ne0$ there is an $m\ge1$ with $L_a(f^m)\ne0$. Then the proof of
\autoref{thm:gamma}, with the polynomials of degree at most $d$ in place of the
homogeneous ones, shows that for all $a\in\C^n$ outside a countable union of proper closed
subsets defined over $\Q$, and in particular for $a=(\lambda,\dots,\lambda)$ with
$\lambda$ transcendental, the following holds: for \emph{every} non-zero $f$, homogeneous or
not, there are infinitely many $m$ with $L_a(f^m)\ne0$.

\begin{example}
\label{ex:Y1}
The exceptional sets are not empty. For $f=\sum c_ix_i$ one has
\begin{equation}
\sum_{m\ge0}L_a(f^m)\frac{t^m}{m!}=\prod_{i=1}^n(1-c_it)^{-a_i} .
\end{equation}
This is $1$ if and only if its logarithmic derivative
$\sum_ia_ic_i/(1-c_it)$ is $0$, that is, if for each $\kappa\ne0$ the sum of the
$a_i$ with $c_i=\kappa$ is $0$. So $W_1$ is the union of the hyperplanes
$\sum_{i\in I}a_i=0$, $\emptyset\ne I\subseteq\{1,\dots,n\}$. It has no point
in $\R_{>0}^n$.
\end{example}

\section{Limits of the method}
\label{sec:limits}

For semialgebraic functions the coefficients cannot be specialised as in
\autoref{sec:poly}. I show that the restriction to data over $\Ralg$ in
\autoref{cor:alg} is necessary, that it can be removed for almost all members of a
family, and that some domains whose volume is not algebraic can be treated.

\subsection{Transcendental coefficients}

\begin{proposition}
\label{prop:transc}
There are continuous functions $\phi,\psi\colon[0,1]^3\to\C$, semialgebraic
over $\Ralg$, such that $f=\phi-\frac{96}{\pi}\psi$ is non-zero almost
everywhere and $\int_{[0,1]^3}f^m\,\dd x=0$ for all $m\ge1$.
\end{proposition}

In the terms of \autoref{thm:mass}, a real closed field over which $f$ is
semialgebraic contains $1/\pi$, since $96/\pi=(\phi-f)/\psi$ at an algebraic point
where $\psi\ne0$.

The example is a family $f_t$ whose $m$th moment is $(1+t\pi/96)/(m+1)$ for $m\ge1$. The parameter $t$ enters all these moments through
the same factor, and this factor vanishes for one transcendental value of $t$.

\begin{proof}[Proof of \autoref{prop:transc}]
Let $x\in[0,1]$ and $(u,v)\in[-1,1]^2$, with the probability measure
$\frac14(1+\frac u2)\,\dd x\,\dd u\,\dd v$. Let $r^2=u^2+v^2$,
\begin{equation}
w=(u+\ii v)\max(1-r^2,0),\qquad f_t=x+t(1-x)w .
\end{equation}
Write $\EE$ for the mean over $(u,v)$. On the unit disc, outside which $w=0$, the
density has only the angular frequencies $0$ and $\pm1$, so $\EE w^j=0$ for
$j\ge2$, and
\begin{equation}
\EE w=\frac18\int_{r<1}u^2(1-r^2)\,\dd u\,\dd v
=\frac{\pi}{8}\int_0^1r^3(1-r^2)\,\dd r=\frac{\pi}{96}.
\end{equation}
Hence for $m\ge1$
\begin{equation}
\int f_t^m=\int_0^1x^m\,\dd x+mt\,\frac{\pi}{96}\int_0^1x^{m-1}(1-x)\,\dd x
=\frac{1+t\pi/96}{m+1},
\label{eq:transc}
\end{equation}
which vanishes for all $m\ge1$ if $t=-96/\pi$. For fixed $(u,v)$ the
function $f_t$ is affine in $x$ with value $1$ at $x=1$, so it is non-zero
almost everywhere. To pass to Lebesgue measure on $[0,1]^3$, put $v=2y_2-1$
and let $u$ be the solution in $[-1,1]$ of
$y_1=\frac12(u+1)+\frac18(u^2-1)$. The right-hand side increases from $0$ to
$1$, with derivative $\frac12(1+\frac u2)$. So $u$ is a continuous
function of $y_1\in[0,1]$, semialgebraic over $\Ralg$, and the measure becomes
$\dd x\,\dd y_1\,\dd y_2$. Take $\phi=x$ and $\psi=(1-x)w$.
\end{proof}

By \eqref{eq:transc}, the only parameter $t$ for which any moment with
$m\ge1$ vanishes is the transcendental number $-96/\pi$. This is consistent
with \autoref{cor:alg}. For the family $f_t$ the upper limit of
\autoref{thm:growth} is $1$ for $t\ne-96/\pi$ and $0$ for $t=-96/\pi$.

\subsection{Families}

Parameters like $t=-96/\pi$ in this example are exceptional.

\begin{proposition}
\label{prop:families}
Let $r\ge1$ and let $f_i,g_i\colon\R^r\times\R^{N_i}\to\C$ be finitely many
functions which are semialgebraic over $\Ralg$, such that
$x\mapsto f_i(t,x)^mg_i(t,x)$ is integrable for all $i$, all $m\ge0$ and every
$t\in\R^r$. Let $(\mu_t,f_t)$ be the pair formed by the functions
$f_i(t,\cdot),g_i(t,\cdot)$. Suppose that the function
$t\mapsto\mu_t(\{f_t\ne0\})$ is also semialgebraic over $\Ralg$, and that it is
non-zero for almost every $t$. Then for almost every $t\in\R^r$ infinitely many moments of
$(\mu_t,f_t)$ are non-zero.
\end{proposition}

Both conditions on the field are necessary, as one sees from constant families: the
function of \autoref{prop:transc}, and $x_1+\ii x_2$ on the unit disc, where
the mass is $\pi$. The condition on the mass holds for instance if $\mu_t$ is Lebesgue measure on a fixed domain whose volume is a
non-zero algebraic number and, for every $t$, $f_t$ is non-zero almost everywhere on this domain.

For $t\in\R^r$ let $\kk_t\subset\R$ be the field of real numbers which are
algebraic over $\Q(t_1,\dots,t_r)$. It is real closed. The members of the family at $t$ are semialgebraic over $\kk_t$, so by
\autoref{thm:mass} it is enough to show that $1/\pi\notin\Per_{\kk_t}$ for almost every $t$. There are only countably many ways in which
$1/\pi$ could be a period with parameters. For each of them a theorem on volumes in families shows that the set of the possible $t$
is tame: it is either a null set or contains an open set. In the second case it would contain a point with
algebraic coordinates, and $1/\pi$ would be a period.

\begin{lemma}
\label{lem:generic}
For almost every $t\in\R^r$ one has $1/\pi\notin\Per_{\kk_t}$.
\end{lemma}

\begin{proof}
Suppose that $1/\pi\in\Per_{\kk_t}$. By (Q1) for the field $\kk_t$, $1/\pi$ is the
difference of the volumes of two sets of finite volume in one space $\R^N$,
semialgebraic over $\kk_t$. An element of $\kk_t$ is defined by a first-order
formula over $\Q$ with the parameter $t$. So the two sets are fibres $A_t$, $B_t$
of sets $A,B\subseteq\R^r\times\R^N$ which are semialgebraic over $\Q$. There are
countably many pairs $(A,B)$. Hence it is enough to show that for each pair the
set $Z$ of all $t$ such that $A_t$ and $B_t$ have finite volume and
$\operatorname{vol}A_t-\operatorname{vol}B_t=1/\pi$ is a null set. For
$R>0$ let $V_A(t,R)=\operatorname{vol}(A_t\cap[-R,R]^N)$, the volume of a bounded fibre of
a semialgebraic set with the parameters $(t,R)$. By a theorem of
\citet[Th\'eor\`eme~1$'$]{ComteLionRolin2000}, $V_A$ is a polynomial in finitely many globally
subanalytic functions and their logarithms. So it is definable in the structure $\R_{\mathrm{an},\exp}$, that is, it can be described by a first-order formula
in terms of polynomials, restricted analytic functions and the exponential function. This structure is o-minimal
\citep[Corollary~5.13]{DriesMacintyreMarker1994}. Since $\operatorname{vol}A_t=\sup_RV_A(t,R)$, and the same holds for $B$, the
set $Z$ is also described by such a formula, in which $1/\pi$ is a constant. In an o-minimal structure every definable subset of
$\R^r$ is a finite union of cells, which are submanifolds of a simple form. If the set has no interior points, then the cells have dimension less than $r$, and so
it is a null set. Hence it is enough to show that $Z$ has no interior point. If it had one, it
would contain a point $t$ with algebraic coordinates. For this $t$ the sets
$A_t$ and $B_t$ are semialgebraic over $\Ralg$, and $1/\pi\in\Per$, contrary to
\eqref{eq:pi}.
\end{proof}

\begin{proof}[Proof of \autoref{prop:families}]
Let $t$ be a point with $1/\pi\notin\Per_{\kk_t}$ at which
$M(t)=\mu_t(\{f_t\ne0\})$ is not zero. Almost every $t$ has these properties. The
pair $(\mu_t,f_t)$ is semialgebraic over $\kk_t$, and
$M(t)\in\kk_t(\ii)\setminus\{0\}$. If its moments vanished eventually, then
$M(t)\in\pi\Per_{\kk_t}$ by \autoref{thm:mass}, contrary to \eqref{eq:kpi}.
\end{proof}

If $t$ has algebraic coordinates, then $\kk_t=\Ralg$, and the last argument needs
only \eqref{eq:pi}: infinitely many moments at $t$ are non-zero if $M(t)\ne0$. Since $M$ is semialgebraic over $\Ralg$ and non-zero almost
everywhere, every non-empty open set contains such a point $t$. So
the exceptional set in \autoref{prop:families} contains no open set, and
this does not depend on the theorem of Comte, Lion and Rolin.

\subsection{Domains with a piece of mass divisible by
\texorpdfstring{$\pi$}{pi}}

For some domains whose volume is not algebraic one can still conclude.

\begin{theorem}
\label{thm:disc}
Let $\mu_0$ be given by a density $h\in\Qbar[x_1,\dots,x_n]$ on a finite union
of bounded $n$-dimensional polytopes with algebraic vertices, with
$\mu_0(\R^n)\ne0$. Let $\mu_1$ be a complex measure on $\R^n$ all of whose
moments $\int x^\beta\,\dd\mu_1$ converge absolutely and lie in
$\pi\Qbar[\pi]$.
If $f\in\C[x_1,\dots,x_n]$ and $\int f^m\,\dd(\mu_0+\mu_1)=0$ for all large
$m$, then $f=0$.
\end{theorem}

The condition on $\mu_1$ holds for Lebesgue measure on a ball or an
ellipsoid over $\Ralg$ in $\R^n$, $n\ge2$, whose moments lie in
$\pi^{\lfloor n/2\rfloor}\Qbar$. This gives the example of the disc with a square removed
in the introduction.

The idea of the proof is to treat $\pi$ as a variable, which is possible because $\pi$ is transcendental, and to put $\pi=0$. Then the
contribution of $\mu_1$ disappears, and \autoref{cor:polytope} can be applied to $\mu_0$. The difficulty is that the coefficients of $f$ may themselves depend
on $\pi$, and may have poles at $\pi=0$ or all vanish there. Since the equations for the coefficients are homogeneous, one can first multiply $f$ by a factor so that all the values
at $\pi=0$ are finite and one of them is not zero. A valuation makes this precise.

\begin{proof}[Proof of \autoref{thm:disc}]
Suppose that $f\ne0$, of degree at most $d$, with coefficient vector
$c=(c_\beta)_{|\beta|\le d}$. Then
$\int f^m\,\dd(\mu_0+\mu_1)=P_m(c)+\pi Q_m(c)$, where
$P_m(c)=\int f^m\,\dd\mu_0$ and $P_m\in\Qbar[c]$, $Q_m\in\Qbar[\pi][c]$ are
homogeneous of degree $m$. Let $\Omega\subset\C$ be the algebraic closure of
$\Qbar(\pi)$. The equations $P_m+\pi Q_m=0$, $m\ge m_0$, have a complex
solution with some coordinate $c_\beta\ne0$, so by \autoref{lem:spec} they
have such a solution with coordinates in $\Omega$. Since $\pi$ is transcendental,
$\Qbar(\pi)$ has the valuation given by the order of vanishing at $\pi=0$.
Extend it to a valuation $v$ of $\Omega$. The elements $x$ with $v(x)\ge0$ are called integral for $v$. They form a ring, in which the elements with $v(x)>0$ form the
maximal ideal. The quotient, the residue field, is algebraic
over $\Qbar$ and so equal to $\Qbar$. Divide $c$ by a coordinate of least
valuation. By homogeneity the equations still hold, all the coordinates are
now integral for $v$, and one of them is $1$. Reduction modulo the maximal
ideal gives a non-zero vector $\bar c$ with coordinates in $\Qbar$ and
$P_m(\bar c)=0$ for all $m\ge m_0$, because $Q_m(c)$ is integral and
$v(\pi)>0$. So the non-zero polynomial $\bar f$ with coefficients $\bar c$
has $\int\bar f^m\,\dd\mu_0=0$ for $m\ge m_0$. By \autoref{cor:polytope},
$\mu_0(\R^n)=0$, a contradiction.
\end{proof}

\subsection{Examples}

\begin{example}[the disc]
\label{ex:disc}
For Lebesgue measure on the unit disc and $f=x_1+\ii x_2$ the moments with
$m\ge1$ vanish, and the mass is $\pi$. The Cauchy transform is
$\Phi(s)=\pi\bar s$ for $|s|<1$ and $\pi/s$ for $|s|>1$. On an admissible set $V$ the measure $\pi F_*(g\,\dd\xi)$ in \eqref{eq:sector} is
$\pi(1/s-\bar s)\,\mathbf{1}_{|s|<1}\,\dA$. The disc of radius $\pi^{-1/2}$
has mass $1$; it is semialgebraic over $\kk$ if and only if $\pi\in\kk$, and then
$1/\pi\in\Per_\kk$.
\end{example}

\begin{example}[mass on $\{f=0\}$]
On $[-1,1]^2$ with Lebesgue measure the continuous function
$f=(x_1+\ii x_2)\max(0,1-x_1^2-x_2^2)$ has vanishing moments, and the total
mass is $4$. But $\mu(\{f\ne0\})=\pi$.
\end{example}

\begin{example}[rational functions and densities]
On $[0,1]$ let $f=\bigl(\frac{1+\ii x}{1-\ii x}\bigr)^4=\e^{8\ii\arctan x}$,
with the density $1/(1+x^2)$. All moments with $m\ge1$ vanish and the mass
is $\pi/4$. So \autoref{thm:poly}(i) does not extend to rational $f$ with
rational densities. With density $1$ and algebraic coefficients a bounded
rational function $f\ne0$ on a full-dimensional polytope with algebraic vertices is covered
by \autoref{cor:alg}.
\end{example}

\begin{example}[eventual vanishing]
On the unit disc with the positive density $1+x_1$ the function
$f=x_1+\ii x_2$ has $M_0=\pi$, $M_1=\pi/4$ and $M_m=0$ for $m\ge2$. So
\autoref{thm:poly}(i) fails for general domains which are semialgebraic over $\Ralg$, while
$M_1\in\pi\Per$ as predicted by \autoref{thm:mass}.
\end{example}

\begin{example}[mass zero]
If $\mu(\{f\ne0\})=0$, then \eqref{eq:mass} gives no obstruction. On $[0,1]$ the
polynomial $f=x(1-x)$ with the density $1-2x$ has $M_m=0$ for all $m\ge0$.
\end{example}

\section{Open questions}
\label{sec:questions}

\begin{enumerate}
\item Let $A\subset\R^n$ be a bounded domain which is semialgebraic over $\Ralg$ and whose volume is a
non-zero algebraic number. Is a polynomial with arbitrary complex
coefficients and vanishing moments on $A$ zero? For algebraic coefficients
this holds by \autoref{cor:alg}. In general the moments of monomials on $A$
are periods, and \autoref{lem:spec} does not give an algebraic solution. By
\autoref{thm:weights} the answer is yes if these moments are algebraic.
\autoref{prop:transc} shows that a proof must use more than the
semialgebraicity of $f$ over $\R$.
\item If $(\mu,f)$ is a semialgebraic pair over $\Ralg$ with $\mu(\{f\ne0\})\in\pi\Per$, the condition
\eqref{eq:mass} gives no information. Is there a finer invariant than the mass which excludes non-zero polynomials with vanishing moments on many
domains of area $\pi$ which are semialgebraic over $\Ralg$?
\item By the proof of \autoref{thm:growth} the upper limit $\rho$, if it is
positive, is the modulus of an element of the exceptional set $E$. Which one? How does the
best constant in \autoref{thm:uniform} depend on $n$ and $d$?
\item Let $f\in\C[x_1,\dots,x_n]$ have degree $d\ge1$ and leading form $p$. For which $f$ is
\eqref{eq:inhom} true, with $a=n$? \autoref{thm:inhom} gives a sufficient condition, and by \eqref{eq:noinhom} it is not true for all $f$.
\item For a homogeneous polynomial $f$ with $r$ non-zero terms, can $r$
consecutive integrals $\int_\Delta f^m\,\dd\tau$, $m\ge1$, all vanish? By
\eqref{eq:radial} this is a question about consecutive values of
$L(f^m)$; compare the Strong Factorial Conjecture of 
\citet[Conjecture~2.8]{EdoEssen2014}.
\item Does the statement in \autoref{thm:generic} hold for all
$a,b\in\R_{>0}^n$? Equivalently, do the exceptional sets $X_d$ of
\autoref{sec:weights} contain no points with positive real coordinates?
\item Let $N(n,d)$ be the number defined after \autoref{thm:polyfinite}. Is there an explicit upper bound for it? Is
$N(1,d)=d+1$ for all $d$?
\end{enumerate}

\section*{Acknowledgements}

The proofs, their formalisation and this manuscript were generated by AI with fairly
limited input from the human author. They were developed with Claude Opus 5.5, 
Claude Opus 5.6, Claude Fable 5.2, ChatGPT Astra 6.3, and Gemini 4 Neon. The 
formal proof relies on the \textsc{Lean} library of the OpenAI mathematics
repository for the theorem that $1/\pi$ is not a period and for the rectilinearisation and
triangulation theorems, and on \textsc{Mathlib}.

\appendix

\section{The formalisation}
\label{app:lean}

The results have been formalised in the \textsc{Lean}~4 proof assistant (version 4.35.0-rc2),
using the \textsc{Mathlib} library. The formalisation, with instructions for checking it, is at
\begin{center}
\url{https://github.com/johnrudge/mass_moments}.
\end{center}
The proofs depend on no axioms other than the three standard ones of \textsc{Lean}'s logic
(propositional extensionality, the axiom of choice and quotient soundness), and they contain no
\lean{sorry}. In the formal development \eqref{eq:pi} is a theorem and not a hypothesis.

\paragraph{The headline theorems.}
The file \lean{Challenge.lean} states eight theorems. It imports only \textsc{Mathlib}, and it
contains all the definitions which are needed: semialgebraic sets, functions and pairs over a field
$\kk$, their moments and masses, and the ring $\Per_\kk$. The file \lean{Solution.lean} proves the
same statements. They are the following, in the namespace \lean{MassMoments}. Some of them are special cases of results which are
proved in full in the rest of the development, as described below.
{\renewcommand{\arraystretch}{1.15}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.47\textwidth}>{\raggedright\arraybackslash}p{0.47\textwidth}@{}}
\hline
\textsc{Lean} & Paper\\
\hline
\endhead
\lean{mass\_theorem} & \autoref{thm:mass}\\
\lean{moments\_ne\_zero\_of\_algebraic\_mass} & \autoref{cor:alg}, first statement\\
\lean{principal\_parts} & \autoref{thm:rational}; stated for all $a\in\C$, where the additional cases are trivial\\
\lean{mass\_theorem\_sharp} & \autoref{prop:sharp}, first statement\\
\lean{algebraic\_generating\_function} & \autoref{thm:alg} for $\kk=\Ralg$\\
\lean{catalan\_not\_moments} & \autoref{cor:catalan}(i), the Catalan numbers\\
\lean{growth\_dichotomy} & \autoref{thm:growth}\\
\lean{polynomial\_moments} & \autoref{thm:poly}, without the last sentence of (iii)\\
\hline
\end{longtable}}
\noindent
For example, the mass theorem reads
\begin{quote}\ttfamily\small
theorem mass\_theorem (k : IntermediateField $\Q$ $\R$) [IsRealClosed k]\\
\hspace*{3em}(P : SemialgPair k) (h : $\exists$ m$_0$, $\forall$ m $\ge$ m$_0$, P.moment m = 0) :\\
\hspace*{2em}PiPeriod k (P.mass $\{0\}^{\mathsf{c}}$) $\wedge$ ($\forall$ a $\ne$ 0, PiPeriod k (P.mass $\{$a$\}$)) $\wedge$\\
\hspace*{3em}$\forall$ j $\ge$ 1, PiPeriod k (P.moment j)
\end{quote}
where \lean{PiPeriod k c} means that $c\in\pi\Per_\kk$.

\paragraph{The parts of the development.}
The directory \lean{SemialgMoments/} was written for this paper. The directories
\lean{Problem26/} and \lean{OAI/} are taken from the formalisation which accompanies
\citet{Rudge2026}. The second is a trimmed copy of part of the \textsc{Lean} library of the OpenAI
mathematics repository \citep{OAIrepo}. It supplies \eqref{eq:pi}, the theory of semialgebraic sets,
and the rectilinearisation and triangulation theorems. The subdirectory
\lean{SemialgMoments/K/} contains the results over a real closed field $\kk\subseteq\R$. For this
the facts (Q1)--(Q7) of \autoref{sec:prelim} are proved again with coefficients in $\kk$,
where the available formal proofs are restricted to $\Ralg$.

\paragraph{Correspondence.}
The file \lean{SemialgMoments/Paper.lean} is an index with the numbering of this paper: for example
\lean{SemialgMoments.Paper.thm\_1\_2} is \autoref{thm:mass}. It covers the theorems,
propositions and corollaries of Sections~\ref{sec:intro}, \ref{sec:poly}, \ref{sec:weights}
and~\ref{sec:limits}, and also \autoref{lem:Xd}, \autoref{ex:Y1} and \autoref{lem:generic}. The main intermediate statements of the other sections correspond to
the following declarations of \lean{SemialgMoments/K/}.
{\renewcommand{\arraystretch}{1.15}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.34\textwidth}>{\raggedright\arraybackslash}p{0.6\textwidth}@{}}
\hline
Paper & \textsc{Lean}\\
\hline
\endhead
\autoref{lem:cubes} and \autoref{prop:lift} & \lean{pieceDecomp} (\lean{Pieces}) \\
\autoref{prop:E} & \lean{etKDFinite} (\lean{EtS1}) \\
\autoref{prop:push} & \lean{etPush} (\lean{EtS2}) \\
\autoref{prop:contract} & \lean{etContract} (\lean{EtS3}) \\
\autoref{thm:thimble} & \lean{etStokes} (\lean{EtS4}), \lean{etThimble}, \lean{thimbleThm} (\lean{Geometry}) \\
(Q6) & \lean{ThmZ.ZRep} (\lean{ThmZStatement}), \lean{zRep} (\lean{Principal}) \\
\autoref{lem:jump} & \lean{jump} (\lean{Jump}) \\
\autoref{thm:mass}, \autoref{thm:rational} & \lean{mass\_nice}, \lean{rational\_nice} (\lean{Rational}) \\
\autoref{thm:growth} & \lean{growth\_nice} (\lean{Growth})\\
\hline
\end{longtable}}

\paragraph{What is not formalised.}
\begin{itemize}
\item \autoref{rem:cheb}, which uses the theorem of \citet{DuistermaatKallen1998}.
\item The constant $\e$ in the remark after \autoref{thm:lower}. It is verified under the
hypothesis of the prime number theorem, which is not in \textsc{Mathlib}. With the
constant $4$ the statement is proved without hypotheses.
\item The examples at the end of \autoref{sec:limits}, and other remarks in the text
which are not numbered, among them the remark after \autoref{thm:gamma} which depends on \citet{Barez2026}.
\item Some of the intermediate statements of Sections~\ref{sec:reduction} to~\ref{sec:growth}, which are formalised only in a
different form.
\end{itemize}

\paragraph{Relation to the formal proof.}
The formal proofs follow the same route as the proofs given here, with these main
differences.
\begin{itemize}
\item \emph{Volumes in families.} In the formal proof of \autoref{lem:generic} the theorem of
\citet{ComteLionRolin2000} is replaced by a direct argument, based on (Q2), which shows that the
volumes of the fibres are analytic functions near almost every parameter at which they are finite.
\item \emph{Uniform growth.} In the proof of \autoref{thm:uniform} one push and Cauchy's estimates
are used in place of flows and Montel's theorem. So \autoref{lem:transport} is not part of the
formal development.
\item \emph{Polytopes and simplices.} \autoref{cor:polytope} is proved with a cell decomposition
instead of a triangulation. For \autoref{thm:factorial} and \autoref{cor:dirichlet} solid
simplices are used in place of the face $\sum\tau_i=1$.
\item \emph{Elimination.} For \autoref{lem:Xd} and \autoref{thm:gamma} the exceptional sets are
shown to be closed by means of minors, without the closedness of projections.
\item \emph{Valuations.} The proof of \autoref{thm:disc} uses a valuation subring of $\C$ in place
of an algebraic closure of $\Qbar(\pi)$.
\end{itemize}

\bibliographystyle{plainnat}
\bibliography{refs}

\end{document}